\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Marked Geodesic Lengths Determine a Negatively Curved Metric up to Finitely Many Choices, Given Curvature Bounds},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{mainthm}{Theorem}

\newcommand{\vol}{\operatorname{vol}}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Finiteness for the marked length spectrum]{Marked Geodesic Lengths Determine a Negatively Curved Metric up to Finitely Many Choices, Given Curvature Bounds}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25810739}{December 30, 2026, 22:20 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/VRCHH.LDBNV}{mathpreprints.org/VRCHH.LDBNV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that only finitely many smooth closed connected Riemannian manifolds of a given dimension at least four with sectional curvature between $-\kappa$ and $-1$ can share one marked length spectrum, up to isometries that respect the marking. Burns and Katok conjectured in 1985 that there is only one. The number is bounded in terms of the dimension, $\kappa$ and the diameter of one of the manifolds. No bound on derivatives of curvature or on the injectivity radius is needed. The count follows from a uniform neighbourhood of rigidity. If two closed negatively curved manifolds of the same dimension have the same marked length spectrum, and their universal covers admit an equivariant quasi-isometric embedding whose errors are small in terms of the dimension and the curvature bounds of the target alone, then the marking comes from an isometry. When one of the two diameters is bounded as well, every marking that preserves lengths and does not come from an isometry has a uniform gap above one in the mean speed of every locally Lipschitz map into the target that realizes it. If in addition both sectional curvatures lie between $-\kappa$ and $-1$, then the mean logarithm of the smallest angular determinant between the first and the last focal time has a uniform positive lower bound. Under common sectional curvature bounds we also prove compactness in local measure for the differentials of the conjugacies between the geodesic flows. The full Burns--Katok conjecture remains open in dimension four and higher.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/VRCHH.LDBNV}{mathpreprints.org/VRCHH.LDBNV} and \href{https://github.com/david44hello/paper_marked_length_spectrum_finiteness/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 22:20 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25810739}{doi:10.5281/zenodo.25810739} (latest \href{https://doi.org/10.5281/zenodo.25810738}{25810738}) \textperiodcentered{} \href{https://github.com/david44hello/paper_marked_length_spectrum_finiteness/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_marked_length_spectrum_finiteness/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

On a closed manifold of negative curvature every nontrivial free homotopy class of loops contains exactly one closed geodesic. The \emph{marked length spectrum} assigns to each class the length of this geodesic. Burns and Katok \cite{BK} conjectured in 1985 that it determines the metric.

Let $M$ and $N$ be smooth closed connected Riemannian manifolds of the same dimension $n$ with strictly negative sectional curvature. We call $M$ the source and $N$ the target. A \emph{marking} is an isomorphism $\varphi:\pi_1(M)\to\pi_1(N)$, considered up to inner automorphisms. It \emph{preserves marked lengths} if corresponding closed geodesics have the same length in every nontrivial class. It is \emph{isometric} if an isometry $M\to N$ induces it. The conjecture says that every marking which preserves marked lengths is isometric.

This is known for surfaces, by Otal \cite{Ot} and Croke \cite{Cr}. D'Ambrosio \cite{D} proves it in dimension three. In every dimension it holds if one of the metrics is locally symmetric, by Hamenst\"adt \cite{Ha2} with the entropy theorem of Besson, Courtois and Gallot \cite{BCG}, and if the curvature of $N$ lies in $[-3/2,-1]$ after a common rescaling of the two metrics, by Wu and Peng \cite{WP}. Guillarmou and Lefeuvre \cite{GL} prove it for two metrics that are close to each other with sufficiently many derivatives. In dimension four and higher the general conjecture is open, and it remains open here.

\subsection*{Results}
We prove that for given curvature bounds the conjecture can fail only by a finite number. Write $X$ and $Y$ for the universal covers of $M$ and $N$. A map $f:X\to Y$ is \emph{equivariant} if $f(\gamma x)=\varphi(\gamma)f(x)$ for all $\gamma\in\pi_1(M)$, with $\varphi$ a representative of the marking. For $\epsilon>0$ it is a \emph{$(1+\epsilon,\epsilon)$-quasi-isometric embedding} if
\[
 (1+\epsilon)^{-1}d_X(p,q)-\epsilon\ \le\ d_Y(f(p),f(q))\ \le\ (1+\epsilon)\,d_X(p,q)+\epsilon
 \qquad(p,q\in X).
\]
Such a map need not be continuous.

\begin{mainthm}\label{main:finite}
Let $n\ge4$ and $\kappa\ge1$.
\begin{enumerate}
\item There is $\epsilon=\epsilon(n,\kappa)>0$ with the following property. Let $M$ and $N$ be smooth closed connected negatively curved manifolds of dimension $n$ with a marking that preserves marked lengths, and let the sectional curvature of $N$ lie in $[-\kappa,-1]$. If there is an equivariant $(1+\epsilon,\epsilon)$-quasi-isometric embedding $X\to Y$, then the marking is isometric. In particular a $(1+\epsilon)$-bilipschitz homeomorphism $M\to N$ that induces the marking suffices.
\item Let $\Gamma$ be a group and let $\ell$ be a function on its nontrivial conjugacy classes. Consider the smooth closed connected manifolds of dimension $n$ with sectional curvature in $[-\kappa,-1]$, with fundamental group identified with $\Gamma$ up to inner automorphisms, and with marked length spectrum $\ell$. Up to isometries that respect the identifications there are only finitely many. If one of them has diameter at most $D$, then their number is at most a constant that depends only on $n$, $\kappa$ and $D$.
\end{enumerate}
\end{mainthm}

In part (1) there is no numerical bound on the curvature of $M$. Part (2) needs no bound on derivatives of curvature or on injectivity radii, and only one diameter enters. Guillarmou and Lefeuvre \cite[Theorem 4 and Corollary 1.2]{GL} proved finiteness for metrics whose curvature is bounded together with its derivatives. Theorem~\ref{main:finite} is Theorem~\ref{finitecodes} below.

The next two results measure how far a counterexample to the conjecture would have to be from an isometry. Write $SM$ for the unit tangent bundle and $\mu_M$ for the Liouville probability measure on it.

\begin{mainthm}\label{main:speed}
Let $n\ge4$, $\kappa\ge1$ and $D>0$. Let $M$ and $N$ be smooth closed connected negatively curved manifolds of dimension $n$ with a marking that preserves marked lengths, and let the sectional curvature of $N$ lie in $[-\kappa,-1]$. Every locally Lipschitz map $f:M\to N$ that induces the marking satisfies
\[
 \int_{SM}|df(v)|\,d\mu_M(v)\ \ge\ 1 .
\]
If the marking is not isometric and the diameter of $M$ or of $N$ is at most $D$, then the integral is at least $1+c$, where $c>0$ depends only on $n$, $\kappa$ and $D$.
\end{mainthm}

This follows from Theorem~\ref{variablestretch}, which bounds the mean speed from below without a diameter.

For the third result write $\phi_t$ and $\psi_t$ for the geodesic flows of $M$ and $N$. Equality of the marked lengths gives a homeomorphism $h:SM\to SN$ that realizes the marking and satisfies $h\phi_t=\psi_t h$. By D'Ambrosio \cite[Theorem 1.2]{D} it is a \emph{strict contact} $C^1$ diffeomorphism, which means that it carries one contact form to the other, and by Wu and Peng \cite[Theorem 1.1]{WPSmooth} it is smooth; see also the independent proof in \cite{G}. After composition with $\psi_s$ for one constant $s$ it commutes with the reversal $v\mapsto-v$, see \cite[\S1.2]{WP}. We call this $h$ the \emph{normalized conjugacy}. Put $d=n-1$. For $v\in S_xM$ and real $t$ let $B_t(v)$ and $C_t(v)$ be the horizontal and the vertical part of the derivative at $v$ of the restriction of $\psi_th$ to the sphere $S_xM$. They are taken with the Levi-Civita connection of $N$. Both are linear maps between normal spaces of dimension $d$, and determinants refer to orthonormal frames of these spaces. The map $C_t(v)$ is always invertible. The map $B_t(v)$ is singular for exactly $d$ values $\tau_1(v)\le\dots\le\tau_d(v)$ of $t$, counted with multiplicity. They are called the \emph{focal times}. Put
\[
 m(v)=\min_{\tau_1(v)\le t\le\tau_d(v)}|\det C_t(v)| .
\]
If the marking is isometric, then all focal times vanish and $m=1$.

\begin{mainthm}\label{main:focal}
Let $n\ge4$, $\kappa\ge1$ and $D>0$. Let $M$ and $N$ be smooth closed connected manifolds of dimension $n$ with sectional curvatures in $[-\kappa,-1]$ and with a marking that preserves marked lengths. Suppose that the diameter of $M$ or of $N$ is at most $D$. If the marking is not isometric, then
\[
 \int_{SM}\log m\,d\mu_M\ \ge\ c,\qquad\text{hence}\qquad \int_{SM}m\,d\mu_M\ \ge\ e^{c}>1,
\]
where $c>0$ depends only on $n$, $\kappa$ and $D$.
\end{mainthm}

The upper bound $\int m\,d\mu_M\le1$ would prove the full conjecture, by Theorem~\ref{det}. In dimension three D'Ambrosio \cite[Lemma 7.2]{D} has it. We do not prove it in higher dimension. Theorem~\ref{main:focal} is contained in Theorem~\ref{localspread}, with $\kappa=k^2$ and $m=m_{\min}$. That theorem also gives a lower bound on every sufficiently large ball in the universal cover, but for a different quantity, namely the sum of the squared spread $\min(1,\tau_d-\tau_1)^2$ of the focal times and the squared error of the first crossing speed.

Behind Theorem~\ref{main:focal} stands a compactness result, Corollary~\ref{sourcemeasure}. Under common sectional curvature bounds, and after passing to pointed limits of a subsequence, the differentials of the lifted normalized conjugacies converge locally in measure. This needs no bound on a diameter.

All three theorems use a uniform criterion for the normalized conjugacy itself. We say that $h$ is \emph{induced by an isometry} $F:M\to N$ if $h(v)=dF(v)$ for all $v\in SM$. In that case $h$ maps each sphere $S_xM$ onto one sphere $S_yN$. In general the \emph{projected fibre} over $x$, which is the set of footpoints of $h(S_xM)$, can be larger than a point.

\begin{theorem}\label{unif}
For $d\ge3$ and $\kappa\ge1$ there is $\delta(d,\kappa)>0$ with the
following property. Let $M,N$ be smooth closed connected negatively
curved Riemannian manifolds of dimension $d+1$ with target sectional
curvature $-\kappa\le\sec_N\le-1$. Suppose $h:SM\to SN$ is a $C^1$
strict contact diffeomorphism intertwining the geodesic flows and
commuting with reversal. Lift $h$ to the sphere bundles of the
universal covers. If the footpoints of the images of all unit
directions at each fixed lifted source point have diameter at
most $\delta$, then $h$ is induced by an isometry.
\end{theorem}

The hypothesis does not depend on the choice of the lift, and it puts no numerical bound on the curvature of $M$. Wu and Peng \cite[Theorem B and (21)]{WPI} proved this criterion for each fixed target, with a uniform version that depends on a modulus of continuity of the curvature, and they gave the coercive estimate for one curvature tensor. We remove the modulus.

\subsection*{Earlier work that we use}
This paper builds on the work of D'Ambrosio \cite{D} and of Wu and Peng \cite{WPSmooth,WPI,WP}. The focal times, the first integral inequality for them and the reduction of the conjecture to an upper bound are due to D'Ambrosio \cite[\S\S5--8]{D}. We extend his determinant bound to every dimension and to repeated focal times (Theorem~\ref{det}) and complete the equality case (Theorem~\ref{main}). Wu and Peng gave the normalization by reversal, the identity for the two endpoints of a geodesic, the trace identity along orbits and the bound $\operatorname{arcosh}2$ for the diameter of a projected fibre. The triangle inequality for the exponential kernel at infinity is due to Nica and \v Spakula \cite{NS}. Harmonic coordinates and pointed limits follow Benoist and Hulin \cite{BHlimits}, and the averaging over velocities follows Golse, Lions, Perthame and Sentis \cite{GLPS}. The topological arguments for symmetric matrices go back to Szab\'o \cite{Sz}, Gilkey, Ivanova and Zhang \cite{GIZ}, Adams, Lax and Phillips \cite{ALP} and Causin and Pirola \cite{CP}, and the angular forms to Chern \cite{Chern} and Nie \cite{Nie}.

\section{Idea of the proof}\label{sec:idea}

Let $a(x)$ be the diameter of the projected fibre over $x$ in the universal cover $Y$. If the sectional curvature of $N$ is at most $-1$, then $a\le\operatorname{arcosh}2$. The marking is isometric exactly when $a$ vanishes everywhere.

\emph{Small fibres (Theorem~\ref{unif}).} Suppose that $a$ is small everywhere. A trace identity along orbits, integrated over $SM$, bounds a curvature integral of the slope $B_0C_0^{-1}$ from above by twice the mean logarithm of $|\det C_0|$. If one curvature tensor served for a whole round sphere, the estimate of Wu and Peng would then force the slope to vanish. The difficulty is that the curvature tensor changes from one point of the projected fibre to the next, and without a bound on its derivatives it can change fast. We therefore move the evaluation of the curvature to the base point in the target sphere bundle. We integrate over the whole bundle and change variables with the signed degree, so no intermediate map has to be invertible. The derivative that would fall on the curvature disappears, by the second Bianchi identity and because a vertical rotation field has divergence zero. After this move each round sphere of target directions carries one curvature tensor. The estimate for a fixed tensor applies on each of them, and weak compactness gives a constant that depends only on $n$ and $\kappa$.

\emph{Maps and counting (Theorem~\ref{main:finite}).} The endpoint identity compares the Gromov products of $X$ and $Y$ at infinity. At a fixed large radius the three finite distances in such a product change by little under a quasi-isometric embedding with small errors. The triangle inequality on the target gives a one-sided estimate for the exponential kernels at infinity. On each sphere of directions an odd continuous function has a zero, and at this zero the estimate shows that the projected fibre is small. For the count we record, for each manifold, the rounded distances in a finite net of one large ball, with labels from one reference manifold. Only finitely many records are possible. Two manifolds with the same record satisfy the same test at a finite radius directly, and Theorem~\ref{unif} makes them isometric.

\emph{Mean speed (Theorem~\ref{main:speed}).} For each direction $v$ at $x$ we compare the Busemann function of the matched endpoint at $f(x)$ and at the footpoint of $h(v)$. The divergence of the first angular moment of this difference is one minus the mean speed of $f$ at $x$ plus a nonnegative error. Let $b(x)$ be the largest difference over all $v$, truncated at one. The error is at least a constant times $b(x)^{(n+1)/2}$ times the mean speed of $f$ at $x$. We test the identity with $b$ itself. A numerical factor in the resulting estimate is strictly less than one, and this gives a lower bound for the mean speed in terms of the mean of $b$. If the marking is not isometric, then Theorem~\ref{unif} gives a point with $a(x)\ge\delta$, and the bounded diameter turns this into a lower bound for the mean of $b$.

\emph{Focal times (Theorem~\ref{main:focal}).} Suppose that the gap fails for a sequence of pairs. We take pointed limits of the covers and of the conjugacies, with only weak convergence of the curvature. Averaging over velocities and a determinant identity show that the tangent planes of the graphs of the conjugacies converge in measure where the limit projection has full rank. We use mixed charts, with the base point of one manifold and the direction of the other as coordinates. A product of two volume differences gives an open patch of such a chart on which the source projection has full rank almost everywhere. There the ordered focal times converge in measure to one common function, which has a H\"older continuous representative and is constant on a smaller patch. We shift the conjugacy by this constant and carry the patch along a cone of geodesics to arbitrarily large balls, on which the two limit metrics agree. But by Theorem~\ref{unif} a marking that is not isometric has $a(x)\ge\delta$ at some $x$, and the bounded diameter puts such a point into every large ball. This is a contradiction.

Sections~\ref{sec:criteria}--\ref{sec:patch4} contain the pointwise estimates for focal times and slopes, with rigidity under rank and sign conditions. Sections~\ref{sec:small}--\ref{sec:weak} prove Theorem~\ref{unif}. Section~\ref{sec:finite} proves Theorem~\ref{main:finite}. Section~\ref{sec:global} gives a test by the mean angular determinant. Sections~\ref{sec:angular} and~\ref{sec:speed} prove Theorem~\ref{main:speed}. Sections~\ref{sec:mass}--\ref{sec:alternative} prove the compactness in measure (Section~\ref{sec:measure}) and Theorem~\ref{main:focal}. The visual radius $r(x)$ in Section~\ref{sec:speed} may change from point to point, and we use no theorem that it is constant.

\section{The two integral criteria}\label{sec:criteria}
For the descent and earlier crossing criteria compare Wu and Peng
\cite[Propositions 6.1 and 6.2]{WPSmooth}.
Let $M,N$ be smooth closed connected Riemannian manifolds of dimension
$d+1\ge 2$ with strictly negative sectional curvature. Write
$\phi_t,\psi_t$ for their geodesic flows, $\iota$ for reversal of
velocity on either unit tangent bundle, and $\pi$ for either footpoint map.
Assume $h:SM\to SN$ is a $C^1$ strict contact diffeomorphism,
$h\phi_t=\psi_t h$ and $h\iota=\iota h$.

For $v\in S_xM$ a focal time is a number $t$ for which
\[
 B_t(v)=d_v(\pi\psi_t h|_{S_xM})
\]
has nonzero kernel, counted with multiplicity $\dim\ker B_t(v)$.
Write $\tau_1(v)\le\cdots\le\tau_d(v)$ for the focal times
as in \cite[\S5]{D}. We give an argument for this count below.

Use the Levi-Civita connection on $N$ to write
$d_v(\psi_t h|_{S_xM})=(B_t,C_t)$, with horizontal and covariant
vertical components. The determinant below uses orthonormal frames
of the two normal spaces. Write $\mu$ for normalized Liouville measure.
Define
\[
 m(v)=\min_{\tau_1(v)\le t\le\tau_d(v)}|\det C_t(v)|,\qquad
 D_i(v)=\left.\frac{d}{ds}\right|_{s=0}\bigl(s+\tau_i(\phi_s v)\bigr),
 \qquad c_i=D_i^{-1/2}.
\]
As in \cite[Lemma 5.2]{D}, the derivatives exist and are positive
almost everywhere. Fix $\alpha>0$ with $\sec_N\le-\alpha^2$.

\begin{theorem}\label{det}
For almost every $v$ and every real $t$,
\[
 |\det C_t(v)|\ge\prod_{i=1}^d\bigl[c_i(v)
           \cosh\bigl(\alpha(t-\tau_i(v))\bigr)\bigr].
\]
Moreover
\[
 \int_{SM}m\,d\mu\ \ge\ \int_{SM}\prod_{i=1}^d c_i\,d\mu\ \ge\ 1.
\]
More precisely, setting $\Delta_i=\tau_{d+1-i}-\tau_i$ for $2i\le d$,
\[
 \log\int m\,d\mu\ \ge\
 2\sum_{i=1}^{\lfloor d/2\rfloor}
       \int\log\cosh(\alpha\Delta_i/2)\,d\mu
 +\tfrac12\sum_{i=1}^d\int (D_i-1-\log D_i)\,d\mu .
\]
Equality in $\int\prod_i c_i\,d\mu\ge 1$ holds if and only if $h$ is induced
by an isometry. In that case $m\equiv 1$.
\end{theorem}

D'Ambrosio \cite[Lemma 5.2]{D} proved $\int\prod_i c_i\,d\mu\ge 1$
and showed that equality makes the ordered focal times constant.
The pointwise bound strengthens his Lemma 7.3 when $d=2$ and
extends it to arbitrary $d$. The following result supplies
the last step for constant times, including odd-dimensional fibres.
\begin{theorem}\label{main}
For every $x\in M$ and every $1\le k<d$ there exists $v\in S_xM$
such that $\tau_k(v)=\tau_{k+1}(v)$.
If $\operatorname{rank}B_0(v)$ is constant on each fibre, allowing
the constant to depend on $x$, then $h$ is induced by an isometry.
\end{theorem}

In the case of equal marked length spectra with a specified
isomorphism of fundamental groups, the equivariant lift in \cite[\S5]{D}
identifies the ordered ideal endpoints, and is strict contact and $C^1$
by that paper's Theorem 1.2. Its double reversal identifies the same
ordered endpoints, so the difference along the target geodesic is a
continuous deck-invariant time offset. It is flow invariant, hence
constant by transitivity. Indeed if the double reversal is
$\psi_b h$, replacing $h$ by $\psi_s h$ changes the offset to $b-2s$. Translating by half this offset, as in
\cite[\S1.2]{WP}, makes the conjugacy commute with reversal.
Translation shifts every focal time by the same constant, leaving
$m$ and $D_i$ unchanged. Thus either upper bound
$\int m\,d\mu\le1$ or $\int\prod_i c_i\,d\mu\le1$ suffices for marked
isometry in all dimensions. The latter bound is the one proposed in
\cite[\S8]{D}. The former is available in dimension three by
\cite[Lemma 7.2]{D}. No integral upper bound in greater generality
is asserted here without further hypotheses. The sign used in
\cite[Lemma 7.2]{D} is positive for the velocity determinant in that
orientation by his Lemma 7.3. In Theorem~\ref{lowrank} we obtain rigidity
under rank bounds that allow the rank to vary. The descended
isometry realizes the marking up to inner automorphism because the
base map obtained from the lifted conjugacy is equivariant.

\section{Ordered crossings and velocity reversal}
\begin{lemma}\label{even}
If $E$ is a continuous positive-rank subbundle of $TS^d$, then
$E(v)\cap E(-v)\ne 0$ for some $v$, identifying both tangent spaces
with $v^\perp$.
\end{lemma}

\begin{proof}
We use the argument for the Szab\'o operator in \cite[p.~396]{GIZ}
with its even-field obstruction due to Szab\'o \cite{Sz},
which only needs disjointness of the two spaces away from zero.
Choose a continuous unit section over the complement of one point,
which is contractible. Multiply it by the distance to that point and
extend by zero to get a section $s$ vanishing just there. If all the
intersections were zero, $s(v)+s(-v)$ would be a nowhere vanishing
even tangent field. After normalization it would give an even map
$S^d\to S^d$ homotopic to the identity by normalized straight-line
interpolation, by tangency. An even map factors through the double
cover of real projective space, hence has mod-two degree zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
In horizontal and covariant vertical coordinates the image of a vertical
vector $a\in v^\perp$ under $d(\psi_t h)$ is
$(J_a(t),J'_a(t))=(B_ta,C_ta)$, a normal Jacobi field and its derivative.
The space of these pairs is Lagrangian since the map is strict contact.
Indeed a $C^1$ pullback preserving the contact form also preserves
its exterior derivative, by smooth approximation in charts and
distributional differentiation. Compare the argument with the stable
and unstable spaces in \cite[p.~6]{D}.
In particular
\[
 Q_t(v)(a,b)=\langle J_a(t),J'_b(t)\rangle
\]
is symmetric. As quadratic forms
\[
 \partial_t Q_t(v)(a,a)
 =|J'_a(t)|^2-\langle R(J_a(t),\dot\gamma(t))\dot\gamma(t),J_a(t)\rangle>0
 \quad (a\ne0),
\]
where $\gamma$ has initial velocity $h(v)$. Indeed the pair cannot
vanish for nonzero $a$.

We check that $C_t$ is invertible, as in \cite[\S2]{WP}.
Use $\omega((p,u),(q,z))=\langle p,z\rangle-\langle u,q\rangle$.
Write a vector as the sum of a stable vector $(p,-Sp)$ and
an unstable vector $(q,Uq)$, where $S,U$ are positive definite
symmetric horosphere operators. The pairing of those summands in that
order is $\langle p,(U+S)q\rangle$. For a nonzero vertical vector
$q=-p$, so it is strictly negative. The derivative of the conjugacy
preserves both summands' bundles by uniform contraction in the
respective time directions on the compact bundles. The pairing thus
stays negative under $d(\psi_t h)$. But if $-Sp+Uq=0$ in the target,
the pairing equals $\langle p,Sp\rangle+\langle q,Uq\rangle\ge 0$.
This proves injectivity, hence invertibility. Consequently
$\ker Q_t=\ker B_t$.

The form $Q_t$ is eventually positive definite as $t\to+\infty$
and negative definite as $t\to-\infty$. Indeed both stable and unstable
projections are injective on the transported vertical space by the
strict pairing. On its unit sphere at time zero their norms have positive
lower bounds. In forward time the unstable component grows uniformly
and the stable one decays uniformly. On the unstable bundle the form
$\langle J,J'\rangle$ bounds a positive multiple of the squared pair
norm from below, by compactness. This gives the first sign, and reversed
time gives the other. The ordered eigenvalues of $Q_t$ therefore cross
zero exactly once each, from negative to positive. Strict monotonicity
and continuous dependence give continuity of the ordered crossing times,
including at multiple roots.

Since $\psi_t h\iota=\iota\psi_{-t}h$, the two Jacobi data at opposite
directions are identified by $(J,J')\mapsto(J,-J')$ on reversing time
and using the input $-a$. Thus on the common space $v^\perp$,
\[
 Q_t(-v)=-Q_{-t}(v),\qquad
 \tau_j(-v)=-\tau_{d+1-j}(v).
\]
Suppose a gap between $\tau_k$ and $\tau_{k+1}$ persists throughout
$S_xM$. Reversal would also give a gap at index $d-k$ everywhere, so we can take $k\le d/2$. Set
$s(v)=(\tau_k(v)+\tau_{k+1}(v))/2$. Then $s(v)\le -s(-v)$ by ordering, with equality if $2k=d$.
The positive spectral space $E(v)$ of $Q_{s(v)}(v)$ forms a continuous
rank-$k$ subbundle. On $E(-v)$ the form $Q_{-s(-v)}(v)$ is negative
definite, hence $Q_{s(v)}(v)$ is negative definite there as well.
This contradicts Lemma~\ref{even}.

Finally, under the rank hypothesis $Q_0$ has constant rank on each
sphere. Its positive and negative indices are constant there by
connectedness, and equal by reversal. If positive, its positive spectral
space violates Lemma~\ref{even} once more. Hence $B_0=0$. Connectedness
gives $\pi h=F\pi$ for a $C^1$ map $F:M\to N$. Differentiating along the
flows gives $h(v)=dF_xv$, so $F$ is a local isometry. It is onto by
surjectivity of $h$ and injective since each unit sphere maps onto the
whole target unit sphere and $h$ is injective. Compare also the
descent arguments in \cite[\S7.3]{D} and \cite[\S7]{WP}.
\end{proof}

\section{A bound from the focal subspaces}
For a linear map $L$ with linearly independent columns, put
$\vol(L)=\sqrt{\det(L^*L)}$. The empty volume is one.
Fix $v$. For each distinct focal time $u$ let $W_u$ be a matrix
whose columns are an orthonormal basis of $\ker B_u$.
Let $W$ be the concatenation in increasing order of $u$.
These bases separately are orthonormal. Their union need not be.

\begin{lemma}\label{bound}
The matrix $W$ is invertible and for every $t\in\mathbb R$,
\[
 |\det C_t|\,|\det W|\ \ge\ \prod_u\vol(C_u W_u)
           \prod_{i=1}^d\cosh\bigl(\alpha(t-\tau_i)\bigr).
\]
\end{lemma}

\begin{proof}
At each crossing the form $Q_u$ is positive definite on the span of
the earlier kernel blocks. Indeed this follows inductively from
$\partial_t Q_t>0$. Adding the kernel at $u$ is a direct sum and
leaves the form nonnegative on the enlarged span, becoming positive
immediately afterwards. This proves independence. There are $d$ columns
in all. The same reasoning in reverse order gives negative definiteness
on the span of later blocks.

For $t$ away from the crossings, let $P$ consist of the columns from
times less than $t$, and put $A=B_tP$, $L=C_tP$, $G=A^*A$ and
$H=A^*L=P^*Q_tP$. When the list is nonempty, $H$ is
positive definite and $A$ has full column rank. Between crossings, with
$K=-R(\,\cdot\,,\dot\gamma)\dot\gamma\ge\alpha^2 I$ on the normal space,
\[
 \dot A=L,\qquad \dot L=KA,\qquad
 \dot G=2H,\qquad \dot H=L^*L+A^*KA .
\]

At a crossing $u$ of multiplicity $r$, write $P_0$ for the old list and
$L_1=C_u W_u$. The matrix $L_1$ has full column rank, and
$(B_uP_0)^*L_1=0$ since $Q_u W_u=0$. For $\delta\downarrow0$ the
new columns of $B_{u+\delta}P$ are $\delta L_1+O(\delta^2)$. Thus
\[
 \vol(B_{u+\delta}P)
 =\delta^r\vol(B_uP_0)\vol(L_1)+o(\delta^r).
\]
In the form $P^*Q_{u+\delta}P$ the old block tends to
$P_0^*Q_u P_0>0$ when present, the off-diagonal block is $O(\delta)$,
and the new block is $\delta L_1^*L_1+O(\delta^2)$.

In a parallel frame put
$Y=AH^{-1}A^*$, with value zero for an empty list. This is a
positive semidefinite operator on the full normal space. Since
$\dot H=L^*L+A^*KA$, completing the square gives
\[
 \dot Y=I-(I-AH^{-1}L^*)(I-LH^{-1}A^*)-YKY
 \ \le\ I-\alpha^2Y^2 .
\]
Moreover $Y$ extends continuously through the addition of a block.
In fact, at $t=u+\delta$ the new columns of $A$ are $O(\delta)$.
By the block expansions above and Schur inversion, the old block of
$H^{-1}$ tends to the old inverse, the off-diagonal block is bounded
and the new block is $O(1/\delta)$. This gives the same limit for
$Y$ from both sides.

Order the eigenvalues of $Y$ decreasingly. The $i$th eigenvalue $y_i$
is zero up to $\tau_i$ and positive afterwards, by the rank of $A$.
Between crossings it is locally Lipschitz and
$\dot y_i\le 1-\alpha^2 y_i^2$ almost everywhere. This follows also
at a multiple eigenvalue wherever the derivative exists, by applying
the min-max principle to $Y(t+h)\le Y(t)+h(I-\alpha^2Y(t)^2)+o(h)I$
for $h>0$. The scalar polynomial on the right preserves eigenvalue
order for small $h$. Scalar comparison, continued through each
crossing by continuity, gives
\[
 0<y_i(t)\le \alpha^{-1}\tanh(\alpha(t-\tau_i))\qquad(t>\tau_i).
\]
For $G=A^*A$, the positive eigenvalues of $Y$ are those of
$H^{-1/2}GH^{-1/2}$. Thus between crossings
\[
 \frac{d}{dt}\log\vol(A)=\operatorname{tr}(G^{-1}H)
    =\sum_{\tau_i<t}\frac{1}{y_i}
    \ \ge\ \sum_{\tau_i<t}\alpha\coth(\alpha(t-\tau_i)).
\]
The quotient of $\vol(A)$ by
$\prod_{\tau_i<t} \alpha^{-1}\sinh(\alpha(t-\tau_i))$ is nondecreasing
on each such interval. At a crossing $u$ it is multiplied by
$\vol(C_uW_u)$ by the volume expansion above, since
$\alpha^{-1}\sinh(\alpha\delta)\sim\delta$. As
$\det H/\vol(A)=\vol(A)\prod_{\tau_i<t}y_i^{-1}$, we conclude
\[
 \frac{\det H}{\vol(A)}\ \ge\
 \prod_{u<t}\vol(C_uW_u)\prod_{\tau_i<t}\cosh(\alpha(t-\tau_i)).
\]
Reversing time, so the vertical derivative changes sign, gives the
same estimate with the later columns $P_{+}$ and $-Q_t$ in place of
$P$ and $Q_t$, and product over $u>t$.

In the basis $W=(P,P_{+})$, the nonempty diagonal blocks
of $Q_t$ are definite, positive on the earlier list and negative on
the later list. The Schur complement gives
\[
 |\det(W^*Q_t W)|\ge
 \det(P^*Q_t P)\det(-P_{+}^*Q_tP_{+}).
\]
Also $|\det(B_t W)|\le\vol(B_tP)\vol(B_tP_{+})$ by orthogonal projection.
Dividing proves the claim, since $Q_t=B_t^*C_t$. At a crossing pass
to the limit from a neighboring interval.
\end{proof}

\section{Speeds at multiple crossings}
We give the details of the crossing calculation to cover a repeated
time in a list containing other focal times as well.
\begin{lemma}\label{speed}
At almost every $v$, for each distinct time $u$ and all
$i$ with $\tau_i(v)=u$, the $D_i$ have a common value $D$ and
\[
 W_u^*C_u^*C_uW_u=D^{-1}I.
\]
\end{lemma}

\begin{proof}
Use parallel frames on the two fixed geodesics. Vary the source
vertical space from time zero to time $s$, and evaluate the transported
fields at absolute target time $t$. Denote the resulting symmetric
form by $Q(s,t)$. Its ordered zeros are
$T_i(s)=s+\tau_i(\phi_s v)$. The fields depend smoothly on $s,t$
even for $C^1$ conjugacies, since they are obtained by applying a fixed
linear symplectic isomorphism of Jacobi solution spaces to source
solutions having data $(0,a)$ at $s$. The ordered zeros are locally
Lipschitz by the min-max principle, since the $t$ derivative is positive
definite and the $s$ derivative is bounded locally. The constants can
be taken uniform for $|s|\le 1$ by compactness and continuity of the
zeros. Thus for almost every $v$ all derivatives $T_i'(0)$ exist by
Fubini and flow invariance. At a tie these derivatives must agree,
since the difference of the corresponding ordered functions has
a local extremum.

At $(0,u)$, on the kernel block, the partial derivatives in $t,s$
respectively are $L_1^*L_1$ and $-I$, with $L_1=C_uW_u$.
For the second identity write $Z_a^s$ for the original source field.
Differentiate $Z_a^{s}(s)=0$, $(Z_a^{s})'(s)=a$ at $s=0$. The variation has initial
position $-a$. Its symplectic pairing with the field of initial data
$(0,b)$ is $-\langle a,b\rangle$. In the target at time $u$ the
second field has zero position for $b\in\ker B_u$, so the same pairing
is the derivative of $Q(s,u)(a,b)$ when also $a\in\ker B_u$.

Split off the orthogonal complement of $\ker B_u$ in the source.
Its block stays invertible with unchanged inertia near $(0,u)$, so the Schur complement
on the kernel equals
\[
 -sI+(t-u)L_1^*L_1+o(|s|+|t-u|).
\]
At the first zero of the cluster it is negative semidefinite and at
the last it is positive semidefinite, by inertia and the ordered
crossings. At both, $t=u+Ds+o(s)$. Divide by $s>0$ and take limits.
The two signs imply $D L_1^*L_1=I$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{det}]
The pointwise statement follows from Lemmas~\ref{bound}
and~\ref{speed} since $|\det W|\le1$ by Hadamard's inequality.
The product of hyperbolic cosines is at least one, so minimizing
over the focal interval and integrating gives the first integral bound. The $D_i$ are bounded above
and away from zero by Lemma~\ref{speed}, compactness and invertibility
of $C_t$ over the bounded range of focal times. The uniform Lipschitz
bound permits integration of the difference quotients. By invariance
$\int D_i\,d\mu=1$. As in \cite[Lemma 5.2]{D},
\[
 \log\int\prod_i c_i\,d\mu\ \ge\
 -\tfrac12\sum_i\int\log D_i\,d\mu\ \ge\ 0.
\]
Equality forces every $D_i=1$ almost everywhere by strict concavity.
To see the quantitative estimate, pair factors $i$ and $d+1-i$,
$2i\le d$. For any two real numbers $b,e$,
\[
 \cosh b\cosh e=\tfrac12(\cosh(b+e)+\cosh(b-e))
                 \ge\cosh^2((b-e)/2).
\]
Each pair thus gives at least $\cosh^2(\alpha\Delta_i/2)$ at every
$t$, and any unpaired factor is at least one. Minimize, apply
$\log\int m\,d\mu\ge\int\log m\,d\mu$ and use
$\int(D_i-1)\,d\mu=0$.

In the equality case $D_i=1$ for all $i$ almost everywhere.
By Fubini and absolute continuity, each $\tau_i$ is then constant along
almost every orbit, hence invariant everywhere by continuity and full
support. Transitivity makes it constant on $SM$. In particular the
multiplicity of time zero is constant, so Theorem~\ref{main} applies.
Conversely a lifted isometry has just the focal time zero with
multiplicity $d$, and $C_0$ is orthogonal.
\end{proof}

\section{Rigidity under a rank bound}

\begin{theorem}\label{lowrank}
In the setting of Theorem~\ref{det}, suppose $d\ge2$ and either of the following holds.
\begin{enumerate}
\item $d$ is a power of two and $B_0(v)$ is singular for every $v$.
\item $\operatorname{rank} B_0(v)\le\min(3,d-1)$ for every $v$.
\end{enumerate}
Then the conjugacy is induced by an isometry. In particular, in
ambient dimension four it suffices that $B_0$ be singular everywhere.
\end{theorem}

\begin{proof}
Fix $x$ and lift the image of its unit sphere to the universal cover of
the target. Write this image as $(p(v),n(v))$, where $n(v)$ has unit
length. Put $B=dp$, $C=\nabla n$ and $T=BC^{-1}$ acting on
$n^\perp$. The contact condition gives $B(T_vS_xM)\subset n^\perp$,
and $T$ is symmetric. We use the invertibility of $C$ proved above.

\emph{Continuation around the normal sphere.}
On any open patch of constant rank $r<d$, the points $p$ locally
parametrize a local $C^1$ sheet $U$ of dimension $r$. In fact $U$ is $C^2$.
For a fixed point of the sheet the map from its local level set to
the normal unit sphere given by $n$ has invertible derivative, since
$C$ is injective and the dimensions agree. It therefore covers an
open subset of this sphere. Pick $d+1-r$ independent normals there,
and use $C^1$ local sections of $p$ through their preimages. This
gives a $C^1$ normal frame on the sheet. Its tangent planes are then
$C^1$, so a graph representing the sheet has $C^1$ first derivatives.
The map
$(p,n)$ is a local diffeomorphism onto the unit normal bundle of this
local sheet, by the contact condition, injectivity of its derivative
and equality of dimensions. At $p=y$ write $E=T_yU$. The tangential
part of $C$ is $-S_n B$ for the shape operator $S_n$ of the sheet.
Since $C$ maps onto $n^\perp$, $S_n$ is invertible and
\[
 T=-S_n^{-1}\operatorname{proj}_E \quad\text{on } n^\perp .
\]
Here we use the inclusion of $E$ into $n^\perp$ after inversion.

First take $r$ to be the maximum rank on the sphere. At a point
of this rank keep the germ of $U$ at $y$ fixed. The set of unit
normals to this germ attained at rank $r$ with the same germ is
open in its normal sphere by the local diffeomorphism. It is also
closed. Indeed take a sequence of these normals converging to
$\eta$ and pass to a convergent subsequence of their preimages.
Extend $T$ by zero on $n$ to an operator on $T_yN$ (in the cover).
It varies continuously, and on $E$ it is the negative inverse of
the shape operator of the fixed germ at those normals. The shape
operators converge to $S_\eta$. The product identity on $E$ shows
that $S_\eta$ is invertible and the limiting $T$ has rank at least
$r$. The rank is thus maximal at the limit and constant nearby.
That local sheet has the same germ since its rank chart contains
members of the sequence, all mapping to $y$. This proves closedness.

The normal sphere is connected. Since $S_{-\eta}=-S_\eta$, the
positive and negative indices must be equal. Thus a positive maximum
rank below $d$ is even.

\paragraph{Restriction on the maximum rank.}
Suppose on the fixed sphere of directions the maximum $r$ is positive
and less than $d$. Put $m=d-r$ and $k=r/2$. The symmetric pencil
$\eta\mapsto S_\eta$ on $E$ is linear on the $(m+1)$-dimensional
normal space and invertible for every $\eta\ne0$. Consequently
\[
                     m\le 2^{\nu_2(k)},
\]
where $\nu_2(k)$ denotes the exponent of two in $k$.
This is a weak form of the classical Adams--Lax--Phillips bound on
nonsingular spaces of symmetric matrices \cite{ALP}. We give the
short argument needed here, following the eigenbundle construction
of Causin and Pirola \cite[Lemmas 1.2--1.3 and (4)]{CP}.

On the unit normal sphere $S^m$ the positive spectral subspaces of
$S_\eta$ form a rank-$k$ bundle. At $-\eta$ the subspace is the
orthogonal complement of the one at $\eta$. On the equatorial
$S^{m-1}$ choose an orthonormal frame $e_1,\ldots,e_k$ of the
positive bundle, which extends over a hemisphere and hence is trivial
on that equator. The $r$ vectors
\[
                e_i(\eta)+e_i(-\eta),\qquad
                e_i(\eta)-e_i(-\eta),\qquad 1\le i\le k,
\]
form a basis of $E$. The first $k$ are even and the others are odd.
Thus the trivial $r$-plane over $\mathbb{RP}^{m-1}$ is the sum of
$k$ trivial lines and $k$ copies of the tautological line.
The Whitney product formula gives
$(1+x)^k=1$ in $\mathbb F_2[x]/(x^m)$, with $x$ the first
Stiefel--Whitney class of the tautological line. The first nonconstant
term before truncation has degree $2^{\nu_2(k)}$, proving the claim.

In particular if $d$ is a power of two then $0<r<d$ is impossible.
Indeed $\nu_2(d-r)=\nu_2(r)$, whereas the bound gives
$d-r\le 2^{\nu_2(r)-1}$. Thus in every ambient dimension $2^j+1$,
$j\ge1$, singularity of $B_0$ everywhere forces $B_0=0$ and hence
the conjugacy descends to an isometry.

\paragraph{The remaining rank-two possibility.}
Under the second hypothesis any positive maximum rank on a given
fibre must be two, and then $d-2\le 1$ by the bound just proved.
It remains to consider $d=3$. At rank two the two nonzero
eigenvalues of $T$ have opposite signs by continuation around
the normal sphere. When the rank drops below two, every order-two
minor vanishes.

\emph{The angular integral.}
We give the needed part of Chern's angular form calculation
\cite{Chern}, cf.\ \cite[\S4]{Nie}. The formulas and cancellation
we use are derived below with our sign convention.
On the unit tangent bundle of the oriented universal cover choose
a local positive orthonormal frame $e_0=n,e_1,\ldots,e_d$. Write
$\omega_{ij}=\langle\nabla e_j,e_i\rangle$ and
$\Omega_{ij}(X,Y)=\langle R(X,Y)e_j,e_i\rangle$, using base
projections in the latter expression. Write $\theta_i=\omega_{i0}$
for $i>0$. In an ordered wedge product a hat denotes omission. Put
\[
 V=\theta_1\wedge\cdots\wedge\theta_d,\qquad
 W=\sum_{1\le i<j\le d}(-1)^{i+j-3}
 \Omega_{ij}\wedge\theta_{\widehat i\widehat j},
 \qquad \Psi=V+\frac{W}{d-1}.
\]
Both forms $V,W$ are invariant under changes of oriented frame
fixing $n$, by alternating contraction. On a map whose base projection
has rank at most three, $d\Psi$ pulls back to zero. Indeed, in a
frame with the tangential connection zero at the point, the structure
equation and Bianchi identity give
\[
 d\theta_i=\Omega_{i0},\qquad
 d\Omega_{ij}=\theta_i\wedge\Omega_{j0}-\Omega_{i0}\wedge\theta_j .
\]
Terms with two curvature factors vanish on pulling back, since they
use four base directions. Each summand with indices $i,j$ contributes
the negatives of the $i$th and $j$th terms of $dV$ to $dW$.
Consequently $dW=-(d-1)dV$ after pullback.

Contract the base map $p$ along geodesics to a fixed point in the
cover, parallel transporting $n$. The homotopy has base rank at most
three since $p$ has rank at most two. Stokes' theorem applies
to this $C^1$ homotopy by smooth approximation in $C^1$, passing
to the limit in the boundary and interior integrals before using the
rank bound. Thus the integral of
$\Psi$ stays constant. At the end it is the integral of the round
volume form on a fibre pulled back by a map of degree $\pm1$.
Indeed the lifted conjugacy is a diffeomorphism between the two
universal covers of the unit tangent bundles, since $d\ge2$. Each
cover retracts onto any one fibre by the same contraction over the
contractible base. Hence the induced map between fibres is a homotopy
equivalence.

At the initial end diagonalize $T$ in the frame $e_1,\ldots,e_d$
with eigenvalues $r_i$. The pullback of $V$ has constant sign and
absolute density $|\det C|$ relative to round area $d\Omega_x$.
The pullback of $\Psi$ is that of $V$ multiplied by
\[
 1+\frac{1}{d-1}\sum_{i<j}\sec(e_i,e_j)r_i r_j .
\]
Indeed $dp=\sum_i r_i e_i\theta_i$ on the sphere. The factor is at
least one, and greater than one at rank two. We obtain
\[
 \int_{S_xM}|\det C_0|\,d\Omega_x\le |S^d|.
\]
Now integrate in $x$. By Theorem~\ref{det} at $t=0$ the normalized
Liouville average is at least $\int\prod_i c_i\,d\mu\ge1$. Equality
therefore holds and proves the assertion.
\end{proof}

\section{A pointwise comparison in terms of the slopes}
For fixed $v,t$ put $T_t=B_tC_t^{-1}$, which is symmetric.
Compare the earlier slope bound of Wu and Peng \cite[(2.1)]{WP}.
Write $r_1\ge\cdots\ge r_d$ for its eigenvalues.
For all $v$ and $t$,
\begin{equation}\label{eq:slope}
 \begin{cases}
 0\le r_i\le\alpha^{-1}\tanh(\alpha(t-\tau_i)),&\tau_i\le t,\\
 0\ge r_i\ge\alpha^{-1}\tanh(\alpha(t-\tau_i)),&\tau_i\ge t.
 \end{cases}
\end{equation}
Moreover $r_i=0$ exactly at $\tau_i=t$. In particular for almost
every $v$ and every $t$,
\begin{equation}\label{eq:gap}
 \prod_i c_i(v)\le
 |\det C_t|\sqrt{\det(I-\alpha^2 T_t^2)}.
\end{equation}

\begin{proof}
Since $Q_t=C_t^*T_t C_t$, the counts of positive, zero and negative
eigenvalues are the numbers of earlier, equal and later crossing
times, respectively. First suppose $t$ is not a crossing time.
Use the basis $W=(P,P_+)$ of Lemma~\ref{bound}, with the earlier
columns first, and write
\[
 W^*Q_t W=\begin{pmatrix} H & J\\ J^*& H_+\end{pmatrix},
 \qquad A=B_tP,\qquad A_+=B_tP_+ .
\]
The nonempty blocks satisfy $H>0$ and $H_+<0$.
Inverting by the Schur complement gives
\begin{align*}
 T_t&=B_tQ_t^{-1}B_t^*\\
    &=AH^{-1}A^*+
     (A_+-AH^{-1}J)(H_+-J^*H^{-1}J)^{-1}
                           (A_+-AH^{-1}J)^*\\
    &\le AH^{-1}A^* .
\end{align*}
The same formula holds with empty blocks omitted. The last operator
is precisely the full-normal-space $Y$ of Lemma~\ref{bound}.
The min-max principle gives the asserted upper bound on each
positive eigenvalue. Apply the same argument to $B_{-s},-C_{-s}$
at $s=-t$, with ordered times $-\tau_d,\ldots,-\tau_1$, to bound
the negative eigenvalues. Continuity gives the bounds at the
crossings, including simultaneous ones.

Thus $(1-\alpha^2 r_i^2)^{1/2}\ge
1/\cosh(\alpha(t-\tau_i))$ for each $i$. Multiplying and using
Theorem~\ref{det} gives \eqref{eq:gap}.
\end{proof}

For $d\ge2$ the arithmetic-geometric mean inequality yields
\[
 \sqrt{\det(I-\alpha^2T_t^2)}
 \le\left(1-\frac{\alpha^2}{d}\operatorname{tr}(T_t^2)\right)^{d/2}
 \le1-\frac{\alpha^2}{d}\operatorname{tr}(T_t^2).
\]
Consequently for any bounded measurable choice $t=t(v)$,
\begin{equation}\label{eq:weighted}
 \frac{\alpha^2}{d}\int_{SM}|\det C_t|\operatorname{tr}(T_t^2)\,d\mu
 \le \int_{SM}(|\det C_t|-1)\,d\mu .
\end{equation}
Indeed the exceptional set in \eqref{eq:gap} is independent of
$t$, and $\int\prod_i c_i\,d\mu\ge 1$.
If the rank is bounded above by $b\le d$, then for $d\ge2$ the
denominator $d$ on the left may be replaced by $\max(2,b)$
by applying the same argument to the nonzero entries padded with
zeros. For $t=0$ the weighted integral on the left vanishes only
when $B_0=0$ by continuity and invertibility of $C_0$.

\section{Two changes of time and a moment criterion}
The simultaneous evolution of the two ends in Wu and Peng
\cite[Proposition 7.1, (13)]{WPSmooth}, also proved at $C^1$
regularity in \cite[\S2, (3)]{WP}, gives the integrated trace bound
used below. Their earlier notation in \cite{WPSmooth} uses $A$
for our vertical footpoint block $B$.
We vary the two ends independently to obtain a positive kernel.
The first moment of its Liouville average will measure the sum
of the logarithmic determinant excesses in the two directions.

We work with the flip-normalized conjugacy $h$ and the notation of
Theorem~\ref{det}. Let $K_M(v)=-R_M(\cdot,v)v$ and write
$-S_M,U_M$ for the stable and unstable graph operators on the source,
so that $S_M,U_M$ are positive definite. Use analogous notation on
the target. All integrals over a single unit tangent bundle use
Liouville probability. For a fixed $v$ take parallel frames along
the two geodesics and let
\[
 P_v(s,t)=d_{h(v)}\psi_t\,d_vh\,d_{\phi_{-s}v}\phi_s
 =\begin{pmatrix} A&B\\ D&C\end{pmatrix}
\]
on the contact planes. Thus an increase in $s$ moves the input into
the past and an increase in $t$ moves the output into the future.
Put $\ell_v(s,t)=\log|\det C|$.

\begin{theorem}\label{mixed}
The function
\[
 k_v(s,t)=\partial_s\partial_t\ell_v(s,t)
   =\operatorname{tr}\big(K_N(\psi_t h(v))\,C^{-*}C^{-1}\big)>0
\]
has the following integrals along the two coordinate lines:
\begin{align*}
 \int_{\mathbb R}k_v(s,t)\,dt
   &=\operatorname{tr}(S_M+U_M)(\phi_{-s}v),\\
 \int_{\mathbb R}k_v(s,t)\,ds
   &=\operatorname{tr}\big(K_N(S_N^{-1}+U_N^{-1})\big)(\psi_t h(v)).
\end{align*}
For $F_h(r)=\int\ell_v(0,r)\,d\mu_M(v)$ we have
\[
       F_h''(s+t)=\int k_v(s,t)\,d\mu_M(v).
\]
In particular $F_h$ is even and strictly convex.
\end{theorem}

\begin{proof}
As in \cite[\S2]{WP}, the block $C$ is invertible by the stable and unstable pairing
argument for all shifts, since $P_v(s,t)$ is the differential of
$\psi_{s+t}h$ at $\phi_{-s}v$. The Jacobi equations multiply the
matrix on the right by $\left(\begin{smallmatrix}0&I\\K_M&0\end{smallmatrix}\right)$
when differentiating in $s$, and on the left by the target matrix of
the same type when differentiating in $t$. In particular
\[
 C_s=D,\quad C_t=K_N B,\quad D_t=K_N A,\qquad
 A-BC^{-1}D=C^{-*}.
\]
The last equality is symplectic inversion. Differentiating
$\partial_s\ell=\operatorname{tr}(C^{-1}D)$ in $t$ gives the formula.
No transverse second derivatives of $h$ are used.

For the endpoint limits write $J_s,J_u$ for the maps on base
components induced by $P_v(s,t)$ on stable and unstable graphs.
Symplectic pairing against the image of a vertical vector gives
\[
 J_s^*(C+S_NB)=I,\qquad J_u^*(C-U_NB)=I .
\]
Transport of stable and unstable graphs gives
\[
 D-C S_M=-S_N J_s,\qquad D+C U_M=U_N J_u .
\]
Here all graph operators are at the displayed input and output points.
As $s+t\to+\infty$, $J_s$ and $J_u^{-1}$ tend to zero exponentially
and uniformly. The maps $J_u,J_s^{-1}$ tend to zero exponentially as
$s+t\to-\infty$. This follows from uniform hyperbolicity and the
bounded differential and inverse differential of the conjugacy.
For clarity, writing $H_N=S_N+U_N$, we have
\[
 B=H_N^{-1}(J_s^{-*}-J_u^{-*}),\qquad
 C=U_N H_N^{-1} J_s^{-*}+ S_N H_N^{-1} J_u^{-*}.
\]
All the graph operators and their inverses are uniformly bounded.
Factoring off the dominant term on the right shows that $C^{-1}$
decays exponentially at both ends. Thus $C^{-1}D$ approaches $S_M$
at the positive end and $-U_M$ at the negative end. Similarly
$BC^{-1}$ approaches $U_N^{-1}$ and $-S_N^{-1}$, respectively.
These are estimates of differences at the moving points.
Integrating the mixed derivative first in $t$ gives the first marginal.
For the second use $\partial_t\ell=\operatorname{tr}(K_N BC^{-1})$.

Flow invariance gives $\int\ell_v(s,t)\,d\mu_M(v)=F_h(s+t)$.
Differentiation under the integral is justified on compact time
rectangles by continuity. Reversal gives evenness.
\end{proof}

For each of $h,h^{-1},\mathrm{id}_M,\mathrm{id}_N$ put
$k_h(r)=F_h''(r)$, with the respective map as subscript.
In the identity cases use $k_M,k_N$ for short.

\begin{theorem}\label{moment}
We have the identity
\[
 \int_0^\infty r\big(k_h(r)+k_{h^{-1}}(r)-k_M(r)-k_N(r)\big)\,dr
 = F_h(0)+F_{h^{-1}}(0)\ge0 .
\]
Equality holds precisely for isometries. In particular it would be
enough to bound the sum of these two first moments from above by the
identity sum.
\end{theorem}

\begin{proof}
Each second derivative is exponentially decaying by the previous proof.
We calculate the asymptotic intercept. Write $D_r^0,C_r^0$ for the
bottom blocks of $d\psi_r$ at $h(v)$ and use $B,C,J_s,J_u$ at
$s=t=0$. Factoring the lower right block of $d(\psi_r h)$ gives
\[
 F_h(r)-F_N(r)=
 \int\log|\det(C+(C_r^0)^{-1}D_r^0 B)|\,d\mu_M(v).
\]
Indeed the conjugacy preserves Liouville measure. At the two ends
$(C_r^0)^{-1}D_r^0$ converges uniformly to $S_N$ and $-U_N$ by
the preceding graph calculation for the identity. Thus the limiting
integrands are $-\log|\det J_s|$ and $-\log|\det J_u|$, respectively.
The limits of the two integrals agree by reversal. Symplectic pairing
of the two graph maps gives $J_s^*H_N J_u=H_M$ for $H_M=S_M+U_M$.
Consequently
\[
 \lim_{r\to+\infty}(F_h(r)-F_N(r))
 =\tfrac12\left(\int\log\det H_N\,d\mu_N
                   -\int\log\det H_M\,d\mu_M\right).
\]
The reverse formula cancels this constant. The function
$G=F_h+F_{h^{-1}}-F_M-F_N$ tends to zero at infinity. As $G''$ decays
exponentially, so does $G'$ there. Integration by parts gives the
identity since $F_M(0)=F_N(0)=0$.

Finally the orbit trace identity of Wu and Peng \cite[\S2, (3)]{WP},
gives $2F_h(0)\ge\int\operatorname{tr}(T^* K_N T)\,d\mu_M$,
and similarly for $h^{-1}$. For a direct proof, along the simultaneous
forward flow the differential satisfies the target Jacobi equation
on the left minus the source equation on the right. Hence
$XT=I-C^{-*}C^{-1}-T K_N T$ for $T=BC^{-1}$ by symplectic inversion.
In such formulas $X$ denotes differentiation along the simultaneous
flow, and not the universal cover.
Integrate the trace and use $x-1-\log x\ge0$ for each eigenvalue of
$C^{-*}C^{-1}$. Thus equality forces $B=0$ and descent, as in
Theorem~\ref{main}. The converse is immediate.
\end{proof}

\paragraph{What the marginal test misses.}
In the constant curvature $-1$ Jacobi system take independent shifts
$a,-a$ on two channels and zero on the rest. Then $k_h(r)$ is the
sum of translates of $\operatorname{sech}^2 r$ by those shifts and
$k_{h^{-1}}$ has the same sum. Both marginals agree with the unshifted
ones. The moment excess is $4\log\cosh a$ by direct integration.
As in the examples in \cite[Remark 6.3]{WPSmooth}
and \cite[\S9.4]{WP}, this is a test of the matrix identities
alone. No conjugacy is asserted for this linear example. It shows that positivity, reversal
symmetry of the averaged functions and the two prescribed marginals
cannot alone supply the missing upper bound.

\subsection{An exact remainder for the determinant estimate}
We refine the simultaneous-flow estimate \cite[\S2, (3)]{WP}
by weighting each eigenvalue of the slope separately.
\begin{theorem}\label{exactremainder}

Write $T=B C^{-1}$ and $K=K_N$ at zero relative time.
Take any $0\le a\le\alpha$, where $K\ge\alpha^2 I$, $\alpha>0$.
Set
\[
 P=I-a^2T^2,\qquad Z=P^{-1/2}C^{-*}C^{-1}P^{-1/2},
 \qquad L=|\det C|\sqrt{\det P}.
\]
These are well defined by the slope comparison, and $L=(\det Z)^{-1/2}$.
With all integrals for Liouville probability the exact identity is
\begin{align*}
 2\int (L-1)
   &=2\int (L-1-\log L)
       +\int \operatorname{tr}(Z-I-\log Z)\\
   &\quad+\int\operatorname{tr}\big((K-a^2 I)T^2P^{-1}\big).
\end{align*}
All three integrands on the right are nonnegative.
The identity also holds with any flow-invariant probability in place
of Liouville probability. For Liouville probability the left side is
zero if and only if $h$ is induced by an isometry.
\end{theorem}
\begin{proof}
The simultaneous-flow identity of Wu and Peng \cite[\S2]{WP}
is $XT=I-TKT-C^{-*}C^{-1}$. Multiply by $P^{-1}$ and integrate
the trace. The left side vanishes as the integral of the derivative
of the trace of $a^{-1}\operatorname{arctanh}(aT)$, with $T$ at $a=0$.
This follows by differentiating the power series under the trace
on the uniform compact range. Only flow invariance of the measure
is needed for this step. Thus
$\int\operatorname{tr}(I-Z)=
\int\operatorname{tr}((K-a^2 I)T^2 P^{-1})$.
The identity follows from $2\log L=-\log\det Z$.
If the left side vanishes for Liouville probability, full support
and continuity give $Z=I$ and
$(K-a^2 I)^{1/2}T=0$ everywhere. Therefore
$C^{-*}C^{-1}=P$ and $TKT=a^2T^2$, so $XT=0$.
The ordered eigenvalues of $T$ are constant along the geodesic flow,
hence constant everywhere by transitivity. In particular $B$ has
constant rank, so Theorem~\ref{main} yields descent. Conversely
for a lifted isometry $B=0$ and $C$ is orthogonal.
\end{proof}

In particular the integrated excess bounds the distortion of the
normalized singular values. Indeed
\[
 2\int (L-1)\ge
 \int\big\|Z^{1/2}-I\big\|_{\rm HS}^2
       +\int\operatorname{tr}((K-a^2 I)T^2),
\]
by $z-1-\log z\ge(\sqrt z-1)^2$. This argument does not
require an upper bound on curvature derivatives. The identity itself
holds also at any fixed time translation by applying the simultaneous-flow
equation to the translated conjugacy. The descent conclusion uses
reversal at the original normalization.

\section{A quantitative restriction on pairs with the same sign}
We give an estimate valid even when the projection has full rank.
Fix $d\ge3$ and $-\alpha^2<0$ an upper bound for sectional
curvature in the target. Choose $L$ such that
$|R(X,Y)Z|\le L|X||Y||Z|$ there and put $b=L/\alpha^2$.
Write $J=|\det C_0|$ and let $s_i$ be the eigenvalues of
$\alpha B_0 C_0^{-1}$. Write
\[
 M=\max_i |s_i|,\qquad P=\sum_{i<j}(s_i s_j)_+,\qquad
 H_d(b)=\frac{b}{d-1}+d(d-2)^2 b^2(1+b)^{d-3}.
\]
\begin{theorem}\label{cone}
For a reversal-preserving strict contact time conjugacy as above,
\[
 \frac12\int JM^2\,d\mu
 \ \le\ \int(J-1)\,d\mu\ \le\
 H_d(b)\int JP\,d\mu .
\]
In particular, if $P\le\delta M^2$ everywhere for a constant
$\delta<1/(2H_d(b))$, the conjugacy descends to an isometry.
\end{theorem}
\begin{proof}
The slope comparison gives $M<1$ and
$\prod_i c_i\le J\sqrt{1-M^2}$ almost everywhere. The first
bound follows from $\int\prod_i c_i\,d\mu\ge1$ and
$1-\sqrt{1-M^2}\ge M^2/2$. We prove the upper estimate fibre by
fibre. Work in the universal covers. Orient the target so the
pullback of $V$ by the lifted fibre is $J\,d\Omega_x$.

Choose any pole $o$ outside the compact projected fibre.
For each $v$ travel from $p=p(v)$ towards $o$ at speed one,
transporting $n=n(v)$ parallel, until time $\ell(v)=d(p(v),o)$.
Use $s$ for elapsed length along this segment, $0\le s\le\ell(v)$,
and $H$ for this homotopy into the unit tangent bundle. It is $C^1$
even at the last time, since the initial unit direction to the pole is
smooth away from the pole. Stokes applies on the variable-length
cylinder as before. The final section has base point $o$ and
angular degree $\pm1$, so its integral of $\Psi$ is at most $|S^d|$.

At a given initial point choose an orthonormal eigenbasis $e_i$ of
$B_0 C_0^{-1}$ and differentiate at fixed $s$ on the input vectors
$u_i=C_0^{-1}e_i$. Denote the resulting base and covariant vertical
components by $Z_i(s)$ and $D_i^{\rm ang}(s)$. Write $Z_i^\perp$
for the part perpendicular to the radial geodesic.
The Jacobi field $Z_i^\perp$ starts with norm at most $|s_i|/\alpha$
and ends at zero since the final point is fixed and the derivative
of the endpoint time contributes only a radial vector. Thus
\[
 |Z_i^\perp(s)|\le
 \frac{|s_i|}{\alpha}
 \frac{\sinh(\alpha(\ell-s))}{\sinh(\alpha\ell)}
 \le \frac{|s_i|}{\alpha} e^{-\alpha s}.
\]
Indeed the norm of a nonzero such field satisfies
$f''\ge\alpha^2 f$ in the open interval by the Jacobi equation and
Cauchy--Schwarz. There is no interior zero unless the field is
identically zero. Compare with the function with the same endpoints
solving the equality. Commuting the derivatives of parallel transport
gives $|\nabla_s D_i^{\rm ang}|\le L|Z_i^\perp|$, so
\[
 |D_i^{\rm ang}(s)|\le1+b|s_i|\le1+b .
\]
This variation formula is valid for $C^1$ parameters by differentiating
the smooth transport as a function of the initial point and vector.

Only terms with two curvature factors remain in $d\Psi$. There are
$\binom d2(d-2)$ signed terms, each divided by $d-1$, with factors
$\Omega_{ij}\wedge\Omega_{k0}\wedge
\theta_{\widehat i\widehat j\widehat k}$ for $i<j$ and $k\ne i,j$.
On $(\partial_s,u_1,\ldots,u_d)$ the radial slot must enter the
curvature factors because the velocity vector in the fibre is parallel
along $s$. For each choice of three other slots $a_1<a_2<a_3$,
the four-form on the base can discard all radial components of their
base vectors by alternation. The two curvature factors contribute
at most
\[
 6L^2\alpha^{-3}e^{-3\alpha s}
   |s_{a_1}s_{a_2}s_{a_3}|.
\]
There are six shuffles of two pairs. The remaining angular determinant
is bounded by $(1+b)^{d-3}$ by Hadamard's inequality. Integrate in
$s$ using $\int_0^\infty e^{-3\alpha s}\,ds=1/(3\alpha)$ and return
to unit input volume, multiplying by $J$. The absolute value of
the cylinder integral is at most
\[
 d(d-2)b^2(1+b)^{d-3}
 \int_{S_xM} J\sum_{i<j<k}|s_i s_j s_k|\,d\Omega_x .
\]
Every nonzero triple contains a pair with the same sign. The remaining
factor has modulus at most one and each pair belongs to $d-2$ triples,
so the sum is at most $(d-2)P$.

At the initial end the angular integrand relative to $d\Omega_x$ is
\[
 J\left(1+\frac{1}{d-1}\sum_{i<j}
      \frac{\sec_N(e_i,e_j)}{\alpha^2}s_i s_j\right)
 \ \ge\ J\left(1-\frac{b}{d-1}P\right).
\]
Compare this integral with the final end by Stokes using the absolute
error just obtained. This proves the upper estimate upon integration
in $x$ and normalization. Under the stated pinching of $P$ by $M^2$
we get $M=0$ almost everywhere and hence everywhere by continuity.
Thus $B_0=0$ and the conjugacy descends as above.
\end{proof}

\section{A definite patch in dimension four}\label{sec:patch4}

\begin{theorem}\label{definite}
Suppose the ambient dimension is four and the target sectional
curvatures lie in $[-2,-1]$. If the symmetric operator $T=B_0C_0^{-1}$
is nowhere positive definite and nowhere negative definite, the
conjugacy is induced by an isometry. Thus a counterexample in this
curvature range must have open patches of both definite signs.
\end{theorem}

The same assertion applies after a common rescaling of both metrics
and the resulting change of time. This hypothesis concerns the
projection of the image fibres. We allow full rank with mixed signs.

\paragraph{A bound for the Euler density.}
With the curvature conventions of the angular calculation, put
\[
 \mathcal E\,d{\rm vol}=\Omega_{01}\wedge\Omega_{23}
       -\Omega_{02}\wedge\Omega_{13}+\Omega_{03}\wedge\Omega_{12}.
\]
Then $|\mathcal E|\le12$. Indeed, write the negative of the curvature
operator on two-forms in the self-dual and anti-self-dual splitting
as $\left(\begin{smallmatrix}A&D\\D^*&G\end{smallmatrix}\right)$.
The first Bianchi identity gives $\mathrm{tr}\,A=\mathrm{tr}\,G=3u$.
The displayed density is half the trace of the square of this operator
composed with the Hodge star in each factor, as follows by pairing the
complementary basis bivectors. Hence
\[
 2\mathcal E=\mathrm{tr}(A^2)+\mathrm{tr}(G^2)-2\|D\|_{\rm HS}^2 .
\]
For any unit vectors $a,b$ in the two summands, $(a,\pm b)/\sqrt2$
are simple unit bivectors, since their exterior squares vanish. Thus
\[
      2\le \langle Aa,a\rangle+\langle Gb,b\rangle
                      \pm 2\langle Db,a\rangle\le4 .
\]
In particular $\|D\|_{\rm op}\le1/2$. The sums of eigenvalues
$\lambda_i(A)+\lambda_j(G)$ lie in $[2,4]$. Squaring each sum and
bounding it by four times itself, then adding over all nine pairs, gives
\[
 3\big(\mathrm{tr}(A^2)+\mathrm{tr}(G^2)\big)+18u^2\le72u.
\]
Thus $\mathcal E\le 12u-3u^2\le12$, and
$\mathcal E\ge-\|D\|_{\rm HS}^2\ge-3/4$, as claimed.

\paragraph{A radial flux bound.}
Fix a lifted image sphere $v\mapsto (p(v),w(v))$ and choose $o$
to be any one of its feet. Write $r=d(o,p)$ and let $\partial_r$
denote the outward radial vector. We first prove for $r>0$
\begin{equation}\label{eq:pole}
            \cosh r+|\langle\partial_r,w\rangle|\sinh r\le2.
\end{equation}
Let $\xi$ be either endpoint of the line at $(p,w)$. Choose the
endpoint $\eta$ of the image line at $o$ making angle at least
$\pi/2$ there with the ray to $\xi$. Use the two-endpoint identity
of Wu and Peng \cite[\S3, (4) and (6)]{WP}, with the common source base point
$x$ and target observation point $o$. The term for $\eta$ vanishes.
The source Gromov product is nonnegative, so
\[
 \beta_\xi(o,p)\le 2(\xi\mid\eta)_o \le \log 2.
\]
Here $\beta_\xi(o,p)$ is the limit of distance from $o$ minus distance
from $p$. The identity uses only the equivariant matching of ideal
endpoints, the fixed time parametrization and reversal. In the present
dimension the conjugacy lifts to the universal covers of the unit
tangent bundles. The lifted footpoint map lies a bounded distance from
the lift of a map realizing the induced marking, by equivariance and
compactness. Thus it matches the ideal endpoints by the boundary
extension of that quasi-isometry. Alternatively the matching follows
directly from bounded distance of asymptotic rays under the uniformly
Lipschitz lifted conjugacy and its inverse.

For the last inequality, the target hinge comparison for curvature
at most $-1$ gives distance at least $\operatorname{arcosh}(\cosh^2 s)$
between points at time $s$ on the two rays from $o$. Take the limit of
twice $s$ minus this distance. The same comparison at $p$, with the
segment to $o$ and either of the two rays of the image line, gives
\[
 \beta_{\xi_\pm}(o,p)
 \ge\log\big(\cosh r\pm\langle\partial_r,w\rangle\sinh r\big).
\]
This proves \eqref{eq:pole}.

On the target cover take the radial vector field $Z$ with
$\operatorname{div}Z=\mathcal E$ given, in polar coordinates
with volume density $j(r,\zeta)$, by
\[
       Z(r,\zeta)=\frac{\int_0^r\mathcal E(s,\zeta)j(s,\zeta)\,ds}
                             {j(r,\zeta)}\,\partial_r .
\]
It is smooth at $o$. Indeed write $j(r,\zeta)=r^3 j_0(r\zeta)$ with
$j_0$ the smooth positive density in normal coordinates, and put
$s=tr$ in the numerator to exhibit a smooth multiple of $r\partial_r$.
The Jacobi comparison $j(s,\zeta)/j(r,\zeta)\le
(\sinh s/\sinh r)^3$ for $0<s<r$ follows from the Hessian comparison
$\Delta r\ge3\coth r$. We deduce on the image sphere
\[
 |\langle Z,w\rangle|\le12\,
 \frac{\int_0^r\sinh^3 s\,ds}{\sinh^3 r}
 \min\left(1,\frac{2-\cosh r}{\sinh r}\right)
 \ \le\ \frac{52}{27}.
\]
For $r\le\log2$ the first ratio increases, by writing $s=r-u$ and
using that $\sinh(r-u)/\sinh r$ increases at fixed $u\ge0$.
For $r\ge\log2$ the product before multiplication by $12$ becomes
$(4-z^2)/(3(z+1)^2)$ with $z=\cosh r$, which decreases. Its value at
$r=\log2$ is $13/81$. At $r=0$ the field is zero.

\begin{proof}[Proof of Theorem~\ref{definite}]
Use $J=|\det C_0|$ and the eigenvalues $r_i$ of $T$ in an orthonormal
eigenframe $e_i$. Use the orientation making the pullback of $V$
positive. Put $U=-\sum_{i<j}\sec(e_i,e_j)r_i r_j$.
Using the forms $V,W,\Psi$ from the rank argument in dimension four,
$d\Psi=-\mathcal E\,d{\rm vol}/2$. In fact the residual terms of
$dW$ are $\Omega_{12}\wedge\Omega_{30}-\Omega_{13}\wedge\Omega_{20}
+\Omega_{23}\wedge\Omega_{10}$. Thus
$\Psi+\tfrac12\pi^*(\iota_Z d{\rm vol})$ is closed.
Its integral on the image sphere is at most $|S^3|$ by contraction
to the pole and the fibre degree. Pulling back the added term gives
$\langle Z,w\rangle\det B_0/2$ times source area, using the indicated
orientation. Hence
\[
 2\int_{S_xM}(J-1)\,d\Omega_x
 \le \int_{S_xM}J\left(U+\frac{52}{27}|\det T|\right)d\Omega_x .
\]

Under the sign assumption, permute and if needed negate all three
eigenvalues so the list is $a,b,-c$ for $a,b,c\in[0,1)$. This
includes two eigenvalues of the same strict sign and one zero.
Then
\[
 U+\frac{52}{27}|\det T|
 \le 2ab-c(a+b)+\frac{52}{27}abc\le 2ab
 \le 2\left(1-\sqrt{\det(I-T^2)}\right).
\]
Here $a+b\ge2ab$ and
$(1-ab)^2-(1-a^2)(1-b^2)=(a-b)^2$.
Substitution and integration over $x$ give
$\int J\sqrt{\det(I-T^2)}\,d\mu\le1$.
The slope bound \eqref{eq:gap} with $\alpha=1$ now implies
$\int\prod_i c_i\,d\mu\le1$. Apply Theorem~\ref{det}.
Finally reversal changes the sign of $T$ after the natural identification
of the two output normal spaces, so one definite point implies both
open sign regions.
\end{proof}

\section{Uniform rigidity for small projected diameter}\label{sec:small}

Write $T=B_0C_0^{-1}$, $J=|\det C_0|$, and use $|\cdot|$ for the
Hilbert--Schmidt norm on linear maps. All diameters here are on the
target universal cover. Put
\[
 \lambda=3(d+2),\qquad b=\frac{(d-1)\lambda+d}{\lambda-d},\qquad
 c=\frac{\kappa+1}{2},\qquad h_0=\frac{\kappa-1}{2}.
\]

\begin{theorem}\label{small}
Let $d\ge3$ and $-\kappa\le\sec_N\le-1$. Suppose that
\begin{equation}\label{eq:range}
 \max_{0\le z\le 1/(\lambda-1)}
           \big\{h_0\sqrt{bz}-cz\big\}<1 .
\end{equation}
There exists $\delta(d,\kappa)>0$ such that the conjugacy descends
to an isometry if all its lifted image fibres have projected diameter
at most $\delta(d,\kappa)$. It also suffices that
$\sup_{SM}\|T\|_{\rm op}$ be sufficiently small depending only
on $d,\kappa$. Condition \eqref{eq:range} holds for
$\kappa\le1+2\sqrt2$ in all these dimensions and for
$\kappa\le 67/10$ in ambient dimension four.
\end{theorem}

Indeed $b/(\lambda-1)<1/2$ by substitution, giving the first
range even without the negative term. For $d=3$, $b=11/4$ and
$\lambda=15$. At $\kappa=67/10$ the function is increasing up to
$1/14$, where its value is
$(57/20)\sqrt{11/56}-77/280<1$. Reducing $\kappa$ only decreases
the function since $\sqrt{bz}\ge z$ on the interval.

Wu and Peng \cite[Theorem B]{WPI} give a small-diameter criterion
for any fixed negatively curved target, with a uniform version
depending on a modulus of continuity of the curvature. Our radius
in the stated ranges needs no such modulus. We use angular coordinates,
centering and comparison with the midpoint curvature as in
\cite[\S8]{WPI} and \cite[\S\S4--7]{WP}. The estimate below uses
the spectral gap above the translations and separates concentration
of the derivatives from the limiting displacement field.

\paragraph{Angular coordinates.}
Constants in $O(\cdot)$ depend only on $d,\kappa$. In particular
$|R(X,Y)Z|\le L|X||Y||Z|$ for such a constant $L$, by polarization.
Fix a projected image fibre and a foot $o=p(v_0)$. Allow also any other pole $o$ when the
whole projected fibre is close to it. Write
$F=\exp_o^{-1}p$, $\rho=|F|$, and let $P$ denote radial parallel
transport from $o$ to $p$. Set $s=P^{-1}w\in S_o\widetilde N$ and
$\widetilde C=P^{-1}C_0$, $\widetilde T=P^{-1}TP$. In this notation
$S_o\widetilde N$ refers to the unit sphere at the lifted point.
For $\rho\le1$ the following estimates hold for a tangent variation
with $z=\widetilde C\,dv$:
\begin{equation}\label{nearcoords}
 ds=z+O(\rho|\widetilde T z|),\qquad
 dF=\widetilde T z+O(\rho^2|\widetilde T z|).
\end{equation}
To see the first, vary the radial segment on the fixed time interval
$[0,1]$ and parallel transport back along it. The variation field
has endpoints zero and $dp=P\widetilde T z$. Its norm at parameter
$u$ is at most $u|dp|$ by convexity. Commuting the variation and the
transport gives error at most $L\rho|dp|/2$. For the second estimate
use the same Jacobi field in a parallel frame. It has initial derivative
$dF$, and its second derivative has norm bounded by $L\rho^2u|dp|$.
Integrating twice proves the formula. Both continue to $\rho=0$.

By \eqref{eq:slope}, $\|T\|_{\rm op}<1$. Thus $s$ is a local
diffeomorphism where $\rho<\rho_0$ for a fixed small $\rho_0>0$,
and $|dp|\le2\|T\|_{\rm op}|ds|$ there. If $\sup \rho<\rho_0$ this is a covering of a simply connected sphere and
hence a diffeomorphism. If instead $\|T\|_{\rm op}\le\delta'$ with
$2\pi\delta'<\rho_0/2$, use $o=p(v_0)$ and lift all unit-speed meridians from $s(v_0)$,
starting at $v_0$. The lifts extend through length $\pi$, since
$\rho\le2\pi\delta'$ along any such lift and the closed smaller
region is compact in the local diffeomorphism locus. In detail, the
inverse derivatives there are bounded for this fixed sphere, so the
lift has a limit at a finite endpoint and continues in an inverse chart.
Dependence on the meridian is continuous by finitely many local
inverse charts along each lift. At the antipode the endpoints form
a connected subset of a discrete fibre in this region, so all agree.
This defines a continuous section on the sphere by polar coordinates.
Its image is open by the local inverse property and closed by
compactness, hence it is the whole source sphere. This proves that
$s$ is a diffeomorphism and $\sup\rho\le2\pi\delta'$ also in this case.

\paragraph{Centering.}
It suffices now to prove the diameter criterion. Use round probability
measures $d\omega$ in the $s$ coordinate and $dv$ in the original
sphere. Suppose the projected diameter is at most $\varepsilon/3$
with $\varepsilon<\rho_0$. We may choose a pole such that
\begin{equation}\label{eq:center}
                \sup |F|\le\varepsilon,\qquad \int F\,d\omega=0.
\end{equation}
Indeed for any pole in the closed ball about $p(v_0)$ of radius
$2\varepsilon/3$ the chart is a diffeomorphism. The mean of $F$
as a vector at that pole is continuous in the pole, by continuous
dependence of the charts and their inverses on compact sets. It points
strictly inward on the boundary by convexity of squared distance.
It has a zero by the ball fixed point theorem, for example by
applying that theorem in normal coordinates to a sufficiently short
step along the vector field. Reversal makes $s$ odd and $F(s)$ even.
Indeed the two lifted compositions with the flips differ by a deck
transformation whose square is trivial, and a finite-order isometry
of a Hadamard space has a fixed point.

Set $j\,d\omega=J\,dv$. In the $s$ coordinate regard $\widetilde T$
also as a map to the ambient tangent space at $o$. By
\eqref{nearcoords} and $\|T\|_{\rm op}<1$,
\begin{equation}\label{eq:approxdF}
 j=1+O(\varepsilon|T|),\quad
 |d_s F-\widetilde T|\le O(\varepsilon)|T|,\quad
 |(d_sF)^*s|\le O(\varepsilon^2)|T|.
\end{equation}

\paragraph{The radial connection term.}
In an orthonormal eigenbasis $e_i$ of $\widetilde T$ with eigenvalues
$r_i$, we claim
\begin{equation}\label{eq:radialtrace}
 j-1\le \frac c2\langle F,s\rangle\mathrm{tr}\widetilde T
    +\frac{h_0}2 |T|\sqrt{(d-1)|F|^2+\langle F,s\rangle^2}
    +O(\varepsilon^2)(|F||T|+|T|^2).
\end{equation}
To see this write $ds=(I-\mathcal B)\widetilde C$.
For the radial geodesic $u\mapsto\exp_o(uF)$ let $P_u$ be its
parallel transport, $R_u$ its ambient curvature tensor transported
back to $o$, and $Z_z(u)$ its variation field with final vector
$P\widetilde T z$. Commuting derivatives of the field parallel
along this geodesic gives
\[
 \mathcal B z=\int_0^1 R_u(F,P_u^{-1}Z_z(u))s\,du .
\]
The sign comes from differentiating the forward transport of a
constant vector at $o$, then subtracting that derivative from the
variation of $w$. By the same Jacobi estimates as in \eqref{nearcoords},
$P_u^{-1}Z_z(u)=u\widetilde T z+O(\rho^2)|\widetilde T z|$ uniformly.
Since $j=|\det(I-\mathcal B)|^{-1}$ and
$|\mathcal B|=O(\rho|T|)$, it follows that
\[
 j-1=\sum_i r_i\int_0^1 u\,\langle R_u(F,e_i)s,e_i\rangle\,du
            +O(\varepsilon^2)(|F||T|+|T|^2).
\]
Subtract the tensor of constant curvature $-c$. Its contribution
to the sum is $(c/2)\langle F,s\rangle\mathrm{tr}\widetilde T$.
For the difference, the Jacobi operator in direction $e_i$ has
operator norm at most $h_0$ and kills $e_i$. Thus the diagonal
contraction is bounded by
$h_0\sqrt{|F|^2-\langle F,e_i\rangle^2}$ in absolute value.
Cauchy--Schwarz over $i$ proves \eqref{eq:radialtrace}.

\paragraph{Separating large slopes from the limiting field.}
We show that for all sufficiently small $\varepsilon$ on each fibre
\begin{equation}\label{eq:fibreweighted}
               \int J\sqrt{\det(I-T^2)}\,dv\le 1.
\end{equation}
Suppose instead there are violations with $\varepsilon\downarrow0$.
Identify the angular spheres with a fixed unit sphere $S^d$ by linear
isometries, and suppress the sequence index. Write
\[
 E=\int |T|^2\,d\omega,\qquad G=\{|T|\le\sqrt\varepsilon\}.
\]
If $E=0$ then $p$ is constant, $j=1$, and there is no violation.
After taking a subsequence assume $\int_G|T|^2\,d\omega/E\to m$
with $0\le m\le1$. Put $D=\int(j-1)\,d\omega$.
By the violation of \eqref{eq:fibreweighted},
\[
 D>\int j(1-\sqrt{\det(I-T^2)})\,d\omega,\qquad
 \liminf\frac D E\ge \frac m2+\frac{1-m}{d}.
\]
Indeed on $G$ the bracket is at least
$1-\exp(-|T|^2/2)\ge(\tfrac12-O(\varepsilon))|T|^2$ and on the
complement it is at least $|T|^2/d$ by the arithmetic-geometric mean.

Equations \eqref{eq:center} and \eqref{eq:approxdF} and the
Poincar\'e inequality give boundedness of $F/\sqrt E$ in $H^1$.
Pass to a weak $H^1$ and strong $L^2$ limit $F_*$. This limit is
nonzero since otherwise \eqref{eq:radialtrace} and Cauchy--Schwarz
would give $\limsup D/E\le0$. In particular $E=O(\varepsilon^2)$
by \eqref{eq:center}. The matrices $\widetilde T/\sqrt E$
converge weakly in $L^2$ to $dF_*$ by \eqref{eq:approxdF}.
The same weak limit holds after restricting them to $G$ and putting
zero elsewhere. Indeed the discarded part is bounded in $L^2$ and
its $L^1$ norm is at most $\sqrt{E/\varepsilon}=o(1)$. Hence
\begin{equation}\label{eq:smallenergy}
                     \int |dF_*|^2\,d\omega\le m .
\end{equation}
In the second term of \eqref{eq:radialtrace} the discarded part also
contributes $o(E)$, since $\sup|F|\le\varepsilon$ and
$\int_{G^c}|T|\,d\omega\le E/\sqrt\varepsilon$.

\paragraph{Spectral estimate and conclusion.}
Put $f=\langle F_*,s\rangle$. Since $(dF_*)^*s=0$ by
\eqref{eq:approxdF}, one has
\[
 F_*=\nabla f+fs,\qquad dF_*=\nabla^2 f+fI,\qquad f\in H^2(S^d).
\]
In fact the first identity follows by differentiating $f$ weakly,
and then $\nabla f$ is in $H^1$. The normal parts cancel when
differentiating $F_*$. The function $f$ is odd. It has no harmonics
of degree one, since integration by parts and centering give
$0=\int F_*\,d\omega=(d+1)\int fs\,d\omega$.
Thus the eigenvalues of $-\Delta$ occurring in $f$ are at least
$\lambda=3(d+2)$ by the spherical harmonic formula $l(l+d-1)$.
With all sphere integrals below taken against $d\omega$, put
\[
 Q=\int(|\nabla f|^2-d f^2)>0 .
\]
Integration by parts and the integrated Bochner identity give
\begin{align*}
 \int f\,\mathrm{tr}(dF_*)&=-Q,\\
 \int\big((d-1)|F_*|^2+f^2\big)
       &=(d-1)\int|\nabla f|^2+d\int f^2\le bQ,\\
 \int|dF_*|^2
       &=\int\left((\Delta f)^2-(d+1)|\nabla f|^2+d f^2\right)
          \ge(\lambda-1)Q .
\end{align*}
Here the last two bounds apply mode by mode. At eigenvalue $\nu$
the energy on the last line has coefficient $(\nu-1)(\nu-d)$.

It follows from \eqref{eq:smallenergy} that $m>0$ and
$z=Q/m\le1/(\lambda-1)$. In \eqref{eq:radialtrace} the first product
converges after division by $E$ and integration by strong-weak
pairing. In the second term apply Cauchy--Schwarz on $G$ and the
discard estimate above. Consequently
\[
 m+\frac{2(1-m)}d\le\limsup\frac{2D}E
 \le -cQ+h_0\sqrt{mbQ}
 =m\left(h_0\sqrt{bz}-cz\right)<m .
\]
This contradiction proves \eqref{eq:fibreweighted} with a uniform
diameter threshold. Upon integrating in $x$, \eqref{eq:gap} and
Theorem~\ref{det} imply isometric descent. The small-slope assertion
follows from the meridian lifting argument. This proves
Theorem~\ref{small}.

\section{Moving the curvature evaluation to the target fibre}
\label{transfer}
We now prove Theorem~\ref{unif}. Suppose there is a sequence violating
its conclusion with projected diameters tending to zero, at fixed
$d,\kappa$. All asymptotic estimates in the rest of the proof use
only these parameters. By Theorem~\ref{exactremainder} we have
$\mathcal D=\int_{SM}(J-1)\,d\mu_M>0$. For a vector $b$ at $y$ and a map
$L:w^\perp\to T_yN$ write
\[
 M_{R(y)}(b,L)=\sum_{i=1}^d \langle R_y(b,Le_i)w,e_i\rangle,
 \qquad K_{R(y)}(L)=-\sum_{i=1}^d\langle R_y(Le_i,w)w,Le_i\rangle
\]
in an orthonormal frame of $w^\perp$. These expressions do not
depend on the frame.

\section{Angular and displacement estimates without source pinching}
We impose $-\kappa\le\sec_N\le-1$ and only strict negative curvature
on the closed source. The lifted projected diameters are at most
$\varepsilon/(10(d+1))$, where $\varepsilon$ tends to zero. All constants
may depend on $d$ and $\kappa$. Use Liouville probability,
$T=BC^{-1}$, $J=|\det C|$, and $\mathcal D=\int_{SM}(J-1)$.

\begin{lemma}[Large angular derivatives]\label{largeC}
Assume $-\kappa\le\sec_N\le-1$ and negative source curvature
without a uniform lower bound. Write
$\mathcal D=\int (|\det C|-1)\,d\mu_M$. There is a constant
$R_0=R_0(d,\kappa)$ such that
\[
 \int_{\{\|C\|_{\rm op}\ge R_0\}}\|C\|_{\rm op}\,d\mu_M
       \le O_{d,\kappa}(1)\,\mathcal D .
\]
Thus the same conclusion holds for any fixed threshold greater
than one, with the constant also depending on that threshold.
\end{lemma}

\begin{proof}
Use $C(s,t)$ of the mixed derivative calculation and put
$M(v)=\|C(0,0)\|_{\rm op}$. At fixed $t=0$ the identity
\[
 \partial_s(BC^{-1})=(A-BC^{-1}D)C^{-1}=C^{-*}C^{-1}
\]
and $\|BC^{-1}\|_{\rm op}<1$ by the slope comparison yield
\[
 \int_{-1}^1 \|C(s,0)^{-1}\|_{\rm HS}^2\,ds\le 2d .
\]
Choose a unit vector $w$ with $|C(0,0)^*w|=M(v)$.
The vector $C(s,0)^*w$ satisfies the source Jacobi equation
in reverse time since $C_s=D$ and $D_s=C K_M$.
Its norm is convex. On one of the two half intervals it is
therefore at least $M(v)$. Except on a set of total length at
most $1/2$, the smallest singular value is at least
$(4d)^{-1/2}$ by the integral estimate. Hence for a set of
$s\in[-1,1]$ of length at least $1/2$,
\[
 |\det C(s,0)|\ge (4d)^{-(d-1)/2}M(v).
\]
As $|\partial_t\log|\det C(s,t)||=|\operatorname{tr}(K_N BC^{-1})|
\le d\kappa$, the unshifted determinant $J(\phi_{-s}v)=|\det C(s,-s)|$
there is at least $cM(v)$ for $c=e^{-d\kappa}(4d)^{-(d-1)/2}$.
For $M(v)\ge2/c$ this gives
\[
 M(v)\le 2c^{-1}\int_{-1}^1(J\mathbf 1_{\{J\ge2\}})(\phi_{-s}v)\,ds .
\]
Integrate in $v$ and use flow invariance. Since
$\int\log J\ge0$ by \cite[\S2, (3)]{WP},
$\int_{\{J\ge2\}}J=O(\mathcal D)$.
On any remaining fixed range $1+\eta\le M(v)\le2/c$, the
unweighted deficit of the singular values of $C^{-1}$ in the same
identity controls the measure by $O_\eta(\mathcal D)$.
\end{proof}

\paragraph{The exceptional set.}
Write $e(L)$ for Hilbert--Schmidt distance to the linear isometries.
Let $\mathcal B$ consist of the points where any singular value
of $C$ lies outside $[1/2,2]$. Then
\begin{align}
 \int_{SM} \left(|T|^2+e(C^{-1})^2+J-1-\log J\right)
    &\le O(1)\mathcal D,\label{eq:weakerror}\\
 \int_{\mathcal B}(1+J+|C|)&\le O(1)\mathcal D .\label{eq:weakbad}
\end{align}
The first estimate follows from \cite[\S2, (3)]{WP} using
$z^{-2}-1+2\log z\ge(z^{-1}-1)^2$ for $z>0$.
It bounds the exceptional probability and the mass of $J$ there
by the same tail observation as in Lemma~\ref{largeC}. Use that
lemma for the remaining term. In particular
$\int(1+J)|T|^2=O(\mathcal D)$ by $\|T\|_{\rm op}<1$ and
$\int_{\mathcal B^c} e(C)^2=O(\mathcal D)$.

\paragraph{Two squared distances give a differentiable centre.}
Fix a small constant $r>0$ depending only on $d,\kappa$, and take
$\varepsilon$ sufficiently small after $r$. In the target cover for
a trial centre $o$, a unit $s$ at $o$ and a point $y$ at distance
$\rho\le 2\varepsilon$ from $o$, put
\[
 \varphi(o,s,y)=
 \frac{d(y,\exp_o(-rs))^2-d(y,\exp_o(rs))^2}{4r},\quad
 q=\nabla_y\varphi,\quad n=q/|q| .
\]
Write $P$ for transport from $o$ to $y$. Uniformly in these data,
\begin{align*}
 \varphi&=\langle\log_o y,s\rangle+O(r\rho^2),
 &q&=Ps+O(r\rho),& \|\nabla_y q\|&=O(r),\\
 d_s q&=P|_{s^\perp}+O(r^2),
 &\nabla_o\varphi&=-s+O(\rho/r).
\end{align*}
In the last derivative hold $y$ fixed and move $s$ by parallel
transport. Indeed the Hessian of each half squared distance is
$I+O(r^2)$ by Hessian comparison, giving the first row by cancellation
and integration from $y=o$. For the second row, write $q$ as the
difference of logarithms at $y$ divided by $2r$. In parallel frames
the differential of each exponential in its vector is $I+O(r^2)$,
and that of each logarithm in its endpoint is its inverse. These
estimates follow by integrating the Jacobi equation on $[0,1]$
with acceleration bounded by $O(r^2)$ times the norm of the field.
Transport around any triangle here differs from the identity by
$O(r^2)$, by varying a radial segment along the opposite side and
integrating curvature, using convexity of the variation norm.
This proves the angular derivative estimate. The derivative of
$\exp_o(\pm rs)$ with $s$ parallel is bounded by the Jacobi equation
with initial derivative zero, so $\|\nabla_o q\|=O(1/r)$.
At $y=o$ the derivative in the pole alone is $-s$ by differentiating
$\varphi(o,s,o)=0$. This gives the last bound.

For fixed $o,y$ the map $s\mapsto n$ is a diffeomorphism since
its derivative is close to parallel transport and the sphere is
simply connected. Choose the angular coordinate $s=s(v)$ by requiring
$n(o,s,y)=w$ at $h(x,v)=(y,w)$. On a source fibre,
\[
          (d_s n)d_v s=(I-(\nabla_y n)T)\,C .
\]
Both factors multiplying $d_v s$ and $C$ are uniformly invertible
for small fixed $r$, so again the angular map is a diffeomorphism.
It is odd by reversal. Its absolute Jacobian is comparable to $J$.
Moreover $|d_s y|\le O(1)|T|$ and
$|s-P^{-1}w|\le O(r\rho)$.

Let $d\omega$ denote round probability in $s$ and take
\[
 \mathcal H(x,o)=(d+1)\int \varphi(o,s,y(x,o,s))\,s\,d\omega(s).
\]
This is $C^1$ by the parameter inverse function theorem. At fixed
parallel angular coordinate $s$, strict contact preservation gives
$\langle w,dy\rangle=\langle v,dx\rangle$ regardless of how the
input direction changes. Thus
\begin{align*}
 \nabla_x\mathcal H&=(d+1)\int |q|\,s\otimes v^\flat\,d\omega,
 &\nabla_o\mathcal H&=-I+
              O\left(r^{-1}\int\rho\,d\omega\right).
\end{align*}
The latter uses $\int s\otimes s^\flat\,d\omega=I/(d+1)$.
For each $x$, take a ball about one image foot $p_0$ of radius
$\varepsilon/2$. On this ball
$\mathcal H=\log_o p_0+O_{d,\kappa}(\operatorname{diam}\{y\}+r\varepsilon^2)$
by the first row above. Indeed $\log_o$ is distance nonincreasing, so the error due to
the different feet is at most $(d+1)$ times the diameter. The field
points inward on the boundary. It has a zero by Brouwer, unique
among poles with all distances at most $\varepsilon$ by strict
negativity of the derivative along joining geodesics. The implicit
function theorem and uniqueness give a $C^1$ equivariant centre
$o(x)$ with $|do|\le O(1)$.

At this centre let $F=\log_o y$ and denote its angular mean by
$\bar F$. The centring equation gives
\[
 |\bar F|\le (d+1)\int |F-\bar F|\,d\omega+
                            O(r\varepsilon)\int |F|\,d\omega .
\]
Poincar\'e and absorption therefore bound $\int\rho^2\,d\omega$
by $O(1)\int |T|^2\,d\omega$. Comparing $d\omega$ with $J\,dv$
and using \eqref{eq:weakbad} on $\mathcal B$ gives
\begin{equation}\label{eq:polemass}
             \int_{SM}(1+J)\rho^2\,d\mu_M=O(\mathcal D).
\end{equation}

\paragraph{The first spherical harmonics.}
On each source sphere write $s_0(v)=P^{-1}w$ for the original
parallel angular chart. By \eqref{nearcoords},
$d_v s_0=(P^{-1}|_{w^\perp}+O(\rho|T|))C$.
In the following estimates first integrate in $v$ and then over
normalized base volume. Thus
\[
 \int_{\mathcal B}|d_vs_0|+
 \int_{\mathcal B^c}e(d_v s_0)^2=O(\mathcal D).
\]
On $\mathcal B^c$ the derivative is bounded and
$|d_vs_0|^2-d\le 2(|\det d_vs_0|-1)+O(1)e(d_vs_0)^2$
by expansion in the singular values. Since $s_0$ is a sphere
diffeomorphism and $\mu_M(\mathcal B)=O(\mathcal D)$,
\[
                 \int_{\mathcal B^c}|d_vs_0|^2\le d+O(\mathcal D).
\]
Project $s_0(v)$ on the first harmonics, writing $s_0(v)=R_xv+z(v)$.
Both $R_x$ and $z$ are uniformly bounded. Put
$Z_0=\int|z|^2$ and $Z_1=\int_{\mathcal B^c}|d_vz|^2$.
The derivative cross term with $R_xv$ integrates to zero globally
by orthogonality, and its discarded part is $O(\mathcal D)$ by the
$L^1$ bound above. Hence $Z_1\le dZ_0+O(\mathcal D)$.
Solve $-\Delta u=z$ on each sphere with mean zero, componentwise.
Oddness and orthogonality imply
$\int|\nabla u|^2\le Z_0/(3(d+2))$ by the spherical spectrum, and
$\|\nabla u\|_\infty=O_d(1)$ by the fixed round sphere $W^{2,p}$
estimate for any fixed $p>d$ and Sobolev embedding.
Integrating against $z$ and using the $L^1$ estimate on the
exceptional set gives
\[
          Z_0\le\sqrt{Z_1 Z_0/(3(d+2))}+O(\mathcal D).
\]
The two inequalities give $Z_0+Z_1=O(\mathcal D)$ by absorption.

Write $G=C^{-*}\operatorname{proj}_{v^\perp}+w\otimes v^\flat$.
On $\mathcal B^c$, $C^{-*}$ differs from $C$ by $O(e(C^{-1}))$,
so
$\int_{\mathcal B^c}|P^{-1}G-R_x|^2=O(\mathcal D)$.
Also $\int_M e(R_x)^2\,dx=O(\mathcal D)$ for normalized volume,
by the same estimate and boundedness of $R_x$ on the discarded
directions. Since $|s-s_0|\le O(r\rho)$, it follows that
\[
           \int_M\int |v-R_x^*s|^2\,d\omega(s)\,dx=O(\mathcal D).
\]
Indeed on the good set the new angular Jacobian is bounded, and
$|v-R_x^*s|\le O(1)(e(R_x)+|z|+\rho)$. On the exceptional set
use its $O(\mathcal D)$ mass under the angular measure and the
uniform bound on the integrand. Differentiating $\mathcal H=0$
now gives
\[
 \int_M|do-R_x|^2\,dx=O(\mathcal D),\qquad
               \int_{\mathcal B^c}|P\,do-G|^2=O(\mathcal D).
\]
Here $|q|=1+O(r\rho)$ and
$(d+1)\int s\otimes (R_x^*s)^\flat\,d\omega=R_x$.

\paragraph{Endpoint bounds.}
Set $U(y,w)=-\log_y o(x)$ with $(x,v)=h^{-1}(y,w)$ on the covers.
This section descends and is even by reversal. It satisfies
$\|U\|_\infty\le\varepsilon$ and $\|U\|_2=O(\sqrt{\mathcal D})$
by \eqref{eq:polemass}. For the horizontal lift compare \cite[Proposition 7.2]{WPSmooth}
and \cite[\S7.1]{WPI}. The inverse horizontal and vertical
footpoint derivatives are $\widehat C^*=C^*\operatorname{proj}_{w^\perp}
+v\otimes w^\flat$ and $-B^*$ by symplectic inversion. In parallel
frames the endpoint Jacobi estimates for the logarithm give
\[
 \nabla^{\rm hor}U=I-P\,do\,\widehat C^*+O(\rho^2)(1+|C|),\qquad
 d_w U=P\,do\,B^*+O(\rho^2)|B| .
\]
Use $G\widehat C^*=I$ and $GB^*=T$. On $\mathcal B^c$ the two
derivatives have squared integral $O(\mathcal D)$ by the last
estimates and $|B|\le 2|T|$. On $\mathcal B$ their absolute
integrals are $O(\mathcal D)$ by \eqref{eq:weakbad} and boundedness
of $do$. In addition
\begin{equation}\label{eq:targetraw}
                 \|d_wU-T\circ h^{-1}\|_1=O(\mathcal D),
\end{equation}
by Cauchy--Schwarz on the good set for
$(|P\,do-G|+\rho^2)|T|$, and the $L^1$ bound on the rest.

\paragraph{Reduction to an integral on the target.}
Use $R_a(U)$ for curvature at $\exp_y(-aU)$ transported to $y$.
With $M_R$ as at the start of Section~\ref{transfer}, we obtain
\[
 \mathcal D=\int_{SN}\int_0^1(1-a)M_{R_a(U)}(U,d_wU)\,da\,d\mu_N
                    +O(\varepsilon\mathcal D).
\]
Indeed the radial connection calculation before \eqref{eq:radialtrace}
applies with the parallel coordinate $s_0$ at the chosen centre.
The integrand with $T$ in place of $d_wU$ is exactly the linear
term there in parallel frames, with $a=1-t$, since the same
segment is traversed from the other end. The quadratic determinant
and Jacobi errors cost $O(\varepsilon^2\mathcal D)$ by
\eqref{eq:polemass} and $\int(1+J)|T|^2=O(\mathcal D)$.
Changing from $ds_0$ (round probability) to $dv$ costs
$O(\varepsilon\mathcal D)$: on $\mathcal B^c$ the density differs
from one by $O(e(C^{-1})+\rho|T|)$, multiplied by $O(\rho|T|)$,
and on $\mathcal B$ use $O(\varepsilon)(1+J)$.
Finally change variables by $h$ and use \eqref{eq:targetraw}.

\section{Regularization without an injectivity radius bound}

\begin{lemma}[Smoothing on the target bundle]\label{intrinsicsmoothing}
Suppose $N$ is closed of dimension $n=d+1$, $d\ge1$, with
$-\kappa\le\sec_N\le-1$. Give $SN$ the horizontal and vertical
splitting of the Levi-Civita connection with the sum metric and
Liouville probability $\mu_N$. For a $C^1$ section $F$ of the
pullback of $TN$ to $SN$, use the pullback connection for $\nabla F$.
Assume
\[
 \|F\|_\infty\le M\varepsilon,\qquad
 |\nabla F|\le a+b,\qquad a,b\ge0,\qquad
                 \int (a^2+b)\,d\mu_N\le D .
\]
For $0<\varepsilon<\varepsilon_0(d,\kappa,M)$ there is a smooth
section $F_*$ with
\[
 \|F_*\|_\infty\le M\varepsilon,\quad
 \|\nabla F_*\|_\infty\le C,\quad
 \|F_*\|_2+\|\nabla F_*\|_2\le C\sqrt D,\quad
 \|F-F_*\|_2\le C\varepsilon\sqrt D .
\]
If $F(y,-w)=F(y,w)$, the same holds for $F_*$. Constants depend only
on $d,\kappa,M$. In particular the estimates require neither an
injectivity radius bound nor curvature derivative bounds.
\end{lemma}

\begin{proof}
Use the universal cover, with lifted sections. Write $P_{zy}$ for
parallel transport from $z$ to $y$ on the unique joining geodesic.
For $p=(y,w)$ and $q=(z,u)$ put
\[
 r=d(y,z),\qquad \theta=d_{S_y}(w,P_{zy}u),\qquad
 \mathcal B(p)=\{q:r<\varepsilon,\ \theta<\varepsilon\}.
\]
The integrations in $q$ use Riemannian volume $dz$ and round
probability $d\omega_z(u)$ on the cover. Write $dq$ for this product.
Fix a nonnegative smooth function $\chi$ on $[0,\infty)$ equal to
one near zero and vanishing on $[1,\infty)$. Normalize
$\chi(r^2/\varepsilon^2)\chi(\theta^2/\varepsilon^2)$ to have
integral one in $q$, writing the result as $K(p,q)$. Define
\[
             F_*(p)=\int K(p,q)P_{zy}F(q)\,dq .
\]
The construction commutes with deck transformations and simultaneous
velocity reversal. It is smooth in $p$, including at coincident
points by smoothness of squared distance near the diagonal. The
supremum estimate follows immediately.

For clarity we give uniform bounds for its first derivative. Put
$k=2d+1$. The normalizing integral before division is comparable to
$\varepsilon^k$, by polar comparison in curvature between $-\kappa$
and $-1$ and the round sphere formula. Varying $y$ with $z$ fixed,
\[
                    |\nabla_y P_{zy}|\le C r.
\]
Indeed the variation of the joining geodesic for a unit endpoint
change is a Jacobi field with initial value zero and terminal norm
one. Its norm on the segment is at most one by convexity. Commuting
the derivatives of a parallel section and integrating curvature along
the segment proves the bound. Thus the derivative in $p$ of the
unnormalized cutoff is bounded by $C/\varepsilon$ on $\mathcal B(p)$
and zero outside, by parallel variation of $w$ for horizontal
directions and the sphere distance bound for vertical directions.
Differentiating the normalization therefore gives
\[
 |K(p,q)|+\varepsilon|\nabla_p K(p,q)|
      \le C \varepsilon^{-k}\mathbf 1_{\mathcal B(p)}(q).
\]
Together with the transport bound and the supremum estimate of $F$
this gives the uniform derivative bound.

We next verify
\begin{equation}\label{eq:oscillation}
 \int_{SN}\varepsilon^{-k}\int_{\mathcal B(p)}
     |P_{zy}F(q)-F(p)|^2\,dq\,d\mu_N(p)
        \le C\varepsilon^2 D .
\end{equation}
Use any lift of $p$ in the inner integral. Join $p$ to $q$ first by
parallel displacement of $w$ along the segment to $z$, then by the
short sphere geodesic to $u$. Denote this broken path by $\gamma$.
The difference has norm at most $2M\varepsilon$ and at most
$\int_\gamma(a+b)$ in arc length. If $A=\int_\gamma a$ and
$B=\int_\gamma b$, its square is bounded by
$2A^2+2\min(B,2M\varepsilon)^2$, hence by
$C\varepsilon\int_\gamma(a^2+b)$.

For the path average use polar coordinates on the cover, first at
$y$ and then at the transported velocity in $S_z$. The measure $dq$
is bounded above by a constant times
$r^{n-1}\theta^{d-1}dr\,d\theta$ times the two uniform direction
probabilities. At fixed lengths and at any intermediate horizontal
time, the base point and transported velocity project to Liouville
probability when $p$ and the first direction are averaged. This is
geodesic flow invariance for the direction of travel, with the
independent uniform $w$ transported isometrically. At any intermediate
vertical time the same holds by round geodesic flow invariance
in the fibre after averaging the second direction. These facts apply
on the quotient even if the projected segments cross a fundamental
region more than once. Thus the path integral averages to at most
$2\varepsilon D$ for fixed lengths. Integrating the polar upper bound
gives \eqref{eq:oscillation}.

Jensen now gives $\|F-F_*\|_2\le C\varepsilon\sqrt D$.
In the derivative term containing $\nabla_p K$ subtract $F(p)$
from $P_{zy}F(q)$ because $\int\nabla_p K\,dq=0$.
Cauchy--Schwarz and \eqref{eq:oscillation} bound this term in $L^2$
by $C\sqrt D$. The remaining derivative term is bounded in $L^2$
by $C\varepsilon\|F\|_2$ by the transport estimate and the same
polar averaging at the endpoint. Hence
\[
             \|\nabla F_*\|_2
                   \le C\sqrt D+C\varepsilon\|F\|_2 .
\]

Finally every smooth section $U$ of this bundle satisfies
$\|U\|_2\le C_d\|\nabla U\|_2$. Indeed let $\bar U$ be its fibre
mean. The fibrewise Poincar\'e inequality controls $U-\bar U$ by
the vertical derivative, and $\nabla\bar U$ is the average of the
horizontal derivative by parallel transport. For a vector field $V$
on $N$, integration by parts gives
\[
 d\int |V|^2\le-\int\operatorname{Ric}(V,V)
  =\int\big(\operatorname{tr}((\nabla V)^2)
                         -(\operatorname{div} V)^2\big)
  \le\int|\nabla V|^2 .
\]
Apply this with $V=\bar U$. Combining the section estimate with
$\|F\|_2\le\|F_*\|_2+C\varepsilon\sqrt D$ allows absorption of
$C\varepsilon\|F\|_2$, completing the proof.
\end{proof}

Apply Lemma~\ref{intrinsicsmoothing} to $U$ with $D$ there
a constant multiple of $\mathcal D$, using the split derivative
bounds after \eqref{eq:polemass}. Denote the even result by $V$.
Thus
\begin{equation}\label{dataV}
 \|V\|_\infty\le C\varepsilon,\quad \|\nabla V\|_\infty\le C,\quad
 \|V\|_2+\|\nabla V\|_2\le C\sqrt{\mathcal D},\quad
 \|U-V\|_2\le C\varepsilon\sqrt{\mathcal D}.
\end{equation}

\section{Replacing the displacement inside the radial curvature integral}

Here is a transfer that uses only the endpoint estimates.
At each target point $y$ use $w\in S_yN$ with round probability,
and let $U,V$ be the even raw and regularized fields on $SN$.
Use the estimates above, namely
\[
 \|U\|_\infty+\|V\|_\infty=O(\varepsilon),\qquad
 \|U\|_2+\|V\|_2+\|d_w V\|_2=O(\sqrt{{\mathcal D}}),\qquad
 \|V-U\|_2=O(\varepsilon\sqrt{{\mathcal D}})
\]
and $|d_w U|\le A+B$ with
$\int_{SN}(A^2+B)\,d\mu_N=O({\mathcal D})$ and $A,B\ge0$.
For $W=U,V$ let $R_a(W)$ be the curvature tensor at
$\exp_y(-aW)$ transported back along the radial geodesic to $y$,
and put
\[
 \mathcal R(W)=\int_{SN}\int_0^1(1-a)
       \sum_i\langle R_a(W)(W,d_w W(e_i))w,e_i\rangle\,da\,d\mu_N .
\]
The $e_i$ are any orthonormal frame of the sphere.
The claim is
\begin{equation}\label{eq:bianchi-replacement}
                  |\mathcal R(V)-\mathcal R(U)|=O(\varepsilon {\mathcal D})
\end{equation}
with no derivative bound on curvature and no bound on the source.
Constants in this argument may depend on $d$, the target curvature
bound and the constants in the assumptions.

To prove it fix $y$, put $E=V-U$, $W=U+zE$ for $0\le z\le1$,
and let $H(a,z,w)=\exp_y(-aW)$. Denote by $P$ the corresponding
radial transport from $y$, and by $\Omega=H^*R$ the pullback
curvature two-form with values in the endomorphisms of $H^*TN$.
Let $u_1,\ldots,u_{d+1}$ be an orthonormal basis of $T_yN$ and
$X_i=u_i-\langle u_i,w\rangle w$ on the sphere. Choose its volume
form $\omega$ of total mass one. Consider
\[
 \beta=\sum_i \langle\Omega P w,P u_i\rangle\wedge\iota_{X_i}\omega
\]
on $[0,1]^2\times S_yN$. On a constant-$z$ face its coefficient
relative to $da\wedge\omega$ is
$\sum_i\langle R(H_a,H_{X_i})P w,P u_i\rangle$.
The Jacobi estimates with fixed initial point give
\[
 H_a=-P W,\quad
 H_{X_i}=-aP\,d_w W(X_i)+O(a^3|W|^2|d_w W|),\quad
 |H_z|\le O(a)|E| .
\]
The $X_i$ resolve the identity on $w^\perp$ and the curvature
endomorphism is skew-symmetric. Thus on this face the coefficient of
$((1-a)/a)\beta$ equals the angular integrand in $\mathcal R(W)$
with error $O(a^2|W|^3|d_w W|)$. Its integral is $O(\varepsilon^2{\mathcal D})$
by the stated bounds.

Use Stokes for $((1-a)/a)\beta$ on $a\in[\tau,1]$ and then let
$\tau\downarrow0$. The face at one has zero weight. On the face
$a=\tau$ the weighted integrand is bounded by
$O(\tau)|E||d_w W|$, so its integral tends to zero. Differentiating
the weight in the interior costs $a^{-2}$. The curvature form then
uses the slots $z,X_i$, each carrying a factor $a$, and the result
is bounded by $O(1)|E||d_w W|$.
For $d\beta$, the covariant derivative of the curvature two-form
drops out by the second Bianchi identity. The transported vectors are
parallel in $a$. Their $z$ derivatives are bounded by
$O(a^2)|W||E|$, and their angular derivatives by
$O(1)(1+a^2|W||d_w W|)$, by commuting covariant derivatives of
parallel transport along the radial segment. The derivative of
$\iota_{X_i}\omega$ is a bounded multiple of $\omega$.
When a $z$ derivative occurs the curvature slots are $a,X_i$.
For an angular derivative the slots are $a,z$. After multiplication
by the weight all these terms are bounded by
\[
 O(1)|E|\big(|W|+|W|^2|d_w W|\big).
\]
This uses only first derivatives of the fields. Stokes and the
pullback Bianchi identity apply by smooth approximation in $C^1$
on the fixed compact parameter cylinders before the limit in $\tau$.
The two $z$ faces enter with opposite signs. Finally
\[
 \int_{SN}|E|(|U|+|V|+|d_w U|+|d_w V|)\,d\mu_N=O(\varepsilon {\mathcal D})
\]
by Cauchy--Schwarz on the square-integrable terms and
$\|E\|_\infty\int B=O(\varepsilon {\mathcal D})$.
This proves \eqref{eq:bianchi-replacement}.

\paragraph{The signed change of variables on the target.}
The preceding estimates give ${\mathcal D}=\mathcal R(V)+O(\varepsilon {\mathcal D})$.
For the last change of variables use
$\Xi_a(y,w)=(\exp_y(-aV),P_a w)$, where now $P_a$ denotes transport
starting at $y$. Write $V_a=P_aV$ and use the same connection
splittings as before. In parallel frames, uniformly in $a$,
\[
 d\Xi_a=I+O(|\nabla V|+|V|),\qquad
 \nabla V_a=P_a\nabla V+O(|V|^2).
\]
These follow from the endpoint Jacobi estimates with initial position
the base component of the input and initial derivative $-a\nabla V$,
and from commuting derivatives of parallel transport. The first
derivatives are uniformly bounded. In particular the signed Jacobian
and the adjugate differ from one and the identity respectively by
$O(|\nabla V|+|V|)$. The degree is one by homotopy to $\Xi_0$.

For any continuous tensor field $A$ on $SN$, the degree formula
therefore gives
\begin{equation}\label{pullback}
 \|A\circ\Xi_a\|_2^2\le2\|A\|_2^2+C {\mathcal D}\|A\|_\infty^2 .
\end{equation}
Indeed, the set where the signed Jacobian is below $1/2$ has
measure $O({\mathcal D})$, including all points of negative Jacobian.
Use the signed degree formula on $|A|^2$ and estimate the contribution
from this set by the uniform Jacobian bound.

Let $\Lambda$ be Liouville probability as a volume form on $SN$.
For two vectors $b,c$ at $y$ put
\[
 \mathcal B(b,c)=
      \iota_{(R_y(b,c)w)^{\rm vert}}\Lambda
 \quad\text{at }(y,w).
\]
This skew bilinear form with values in forms of degree $\dim SN-1$
has zero covariant exterior derivative. Extend $b,c$ on the base
parallel to first order. The divergence in the formula is purely
vertical, and $w\mapsto R_y(b,c)w$ is a round Killing field.
For two sections $A,B$ of the pulled back tangent vector bundle
write $I_a(A,B)=\int\Xi_a^*\mathcal B(A,\nabla B)$ with the
one-form slot of $\nabla B$ wedged first. By Stokes and skew
symmetry $I_a(A,B)=I_a(B,A)$.
Moreover $|I_a(A,B)|\le C\|A\|_2\|\nabla B\|_2$ since $d\Xi_a$
is uniformly bounded. In expanding the wedge the output vertical
vector is sent back by the signed adjugate, which in the parallel
splitting differs from the identity by $O(|\nabla V|+|V|)$.
Then
\[
 I_a(V_a,V_a)=\int_{SN} M_{R_a(V)}(V,d_w V)\,d\mu_N
                      +O(\varepsilon {\mathcal D}).
\]
Indeed each error is bounded by a constant times the integral of
$|V|(|\nabla V|+|V|)^2$. Moreover $V_a$ and $V\circ\Xi_a$ have
gradient norms in $L^2$ of order $O(\sqrt{{\mathcal D}})$. For the latter
use the signed degree formula on $|\nabla V|^2$ exactly as in
\eqref{pullback}, noting that the set of signed Jacobian below
$1/2$ has measure $O({\mathcal D})$. Integrating the same estimate along
$a$ gives $\|V_a-V\circ\Xi_a\|_2=O(\varepsilon\sqrt{{\mathcal D}})$ since
$V_a$ is parallel and the speed is $|V|$. The symmetry of $I_a$
therefore allows replacement of both arguments by $V\circ\Xi_a$
at cost $O(\varepsilon {\mathcal D})$. By degree the resulting value is
$\int_{SN}M_{R(y)}(V,d_w V)\,d\mu_N$. Integrating against
$(1-a)\,da$ therefore gives
\begin{equation}\label{targetbase}
 2{\mathcal D}=\int_{SN}M_{R(y)}(V,d_wV)\,d\mu_N+O(\varepsilon {\mathcal D}).
\end{equation}

\section{Weak angular convergence and the final comparison}\label{sec:weak}
We show how to use \eqref{targetbase} despite possible concentration
of the angular derivatives. On $SN$ set $L=T\circ h^{-1}$.
The endpoint estimate gives $\|d_wU-L\|_1=O(\mathcal D)$.
Theorem~\ref{exactremainder} at $a=0$, or directly
\cite[\S2, (3)]{WP}, gives
\begin{equation}\label{goodcost}
 \int_{SN} K_{R(y)}(L)\,d\mu_N
 \le 2\int_{SM}\log J\,d\mu_M\le 2\mathcal D .
\end{equation}
\paragraph{A compactness estimate on one round sphere.}
Fix $\theta=1-1/\kappa$. For each $\gamma>0$ there is
$C_\gamma$ depending only on $d,\kappa,\gamma$ such that for
every even $V\in H^1(S^d;\mathbb R^{d+1})$, symmetric tangential
$L\in L^2$ and algebraic curvature tensor $R$ in the given range,
\begin{align}
 \int M_R(V,dV)\,d\omega
 &\le \theta\int K_R(L)\,d\omega
      +\gamma(\|V\|_{H^1}^2+\|L\|_2^2)
      +C_\gamma\,\|dV-L\|_{(C^1)^*}^2 . \label{weakround}
\end{align}
The last norm tests ambient-vector-valued one-forms against all such
forms of round $C^1$ norm at most one. Suppose the estimate failed
and normalize $\|V\|_{H^1}^2+\|L\|_2^2=1$ along a violating sequence
with $C_\gamma\to\infty$. This forces the dual norm to zero since
the left side stays bounded. Pass to a subsequence with converging
curvature tensors by polarization, weak convergence in $H^1$ and
$L^2$ respectively and strong $L^2$ convergence of the fields $V$.
The limits satisfy $dV=L$. Thus, writing $f=V\cdot w$, we have
$V=\nabla f+fw$ since $dV$ takes values in $w^\perp$.
The function $f$ is odd and belongs to $H^2$.
The fixed-tensor identity of Wu and Peng \cite[\S8.1, (21)]{WPI},
by odd smooth approximation, gives at the limit
\[
 \int M_R(V,dV)\,d\omega\le
 \int (K_R(L)-|L|^2)\,d\omega
 \le\theta\int K_R(L)\,d\omega .
\]
The left side is continuous in this passage by strong-weak pairing,
and the nonnegative quadratic term on the right is weakly lower
semicontinuous. This contradicts the fixed margin $\gamma$.

\paragraph{Exceptional base points.}
Let $b(y)=\int_{S_yN}|d_wU-L|\,d\omega$ with round
probability. On the set $b(y)>\varepsilon$ the normalized base measure
is $O(\mathcal D/\varepsilon)$. Thus its absolute contribution to
\eqref{targetbase} is $O(\sqrt\varepsilon\,\mathcal D)$ by
$\|V\|_\infty=O(\varepsilon)$, $\|d_wV\|_2=O(\sqrt{\mathcal D})$
and Cauchy--Schwarz.
On the remaining fibres integration by parts on the unit sphere gives
\[
 \|d_wV-L\|_{(C^1)^*}
 \le b(y)+C_d\|V-U\|_{L^2(S_yN)} .
\]
The integral of its square there is $O(\varepsilon\mathcal D)$
by $b^2\le\varepsilon b$ and \eqref{dataV}.
Now integrate \eqref{weakround} only over these remaining base
points. Using the nonnegativity in \eqref{goodcost} to include
all fibres on its right, we obtain from \eqref{targetbase}
\[
 2\mathcal D\le
 \big(2\theta+C\gamma+o_{\gamma}(1)\big)\mathcal D .
\]
The constant $C$ is independent of $\gamma$. Choose $\gamma>0$
so that $2\theta+C\gamma<2$, possible since $\theta<1$.
Letting $\varepsilon$ tend to zero gives the contradiction.
If $\mathcal D=0$, Theorem~\ref{exactremainder} at $a=0$ already
gives descent. This proves Theorem~\ref{unif}.

\section{Metric neighbourhoods and finiteness at fixed marked lengths}\label{sec:finite}

Fix an abstract group $\Gamma$ and mark each closed connected
negatively curved manifold by an identification of its fundamental
group with $\Gamma$ up to conjugacy. The marked length function
assigns to each nonidentity element its closed geodesic length.
Isometries of marked manifolds must respect the identifications
up to conjugacy. All manifolds in this section are smooth.

\begin{theorem}\label{finitecodes}
Fix $n\ge4$ and $\kappa\ge1$. The following hold for marked
negatively curved $n$-manifolds.
\begin{enumerate}
\item There is $\epsilon(n,\kappa)>0$ with the following property.
Suppose two manifolds have the same marked length function and
the target has sectional curvature in $[-\kappa,-1]$. If there is
an equivariant $(1+\epsilon,\epsilon)$-quasi-isometric embedding of
their universal covers for the given marking, the manifolds are
marked isometric. In particular a marking-preserving
$(1+\epsilon)$-bilipschitz homeomorphism suffices. There is no
quantitative bound on source curvature in this assertion.
\item Restrict the family to sectional curvatures in $[-\kappa,-1]$.
If a marked length function is realized by one such manifold
of diameter at most $D$, the number of its marked isometry classes
in these bounds is at most a finite number depending only on
$n,\kappa,D$. The other diameters need not be prescribed.
\end{enumerate}
\end{theorem}

Compare Guillarmou and Lefeuvre \cite[Theorem 4 and Corollary 1.2]{GL},
who obtain finiteness for negatively curved metrics on a given
manifold with bounds on the curvature tensor and its derivatives.
Here we use only the sectional bounds in part (2). We give a finite encoding
directly on the covers to keep track of the markings.

\paragraph{A uniform test with three rays.}
Write $X,Y$ for the universal covers and $h:SX\to SY$ for a marked
time conjugacy as above, equivariant and commuting with reversal.
Such conjugacies exist by the marked construction in \cite[\S5]{D}
and the normalization in \cite[p.~6]{WP}. For a point $x\in X$
and unit $v$ at $x$ write $p_v=\pi h(v)$, and denote the forward
ideal endpoint of $v$ by $\xi_v$, identifying boundaries via the
marking. For $o\in Y$ put
$b_v=\beta^Y_{\xi_v}(o,p_v)$, in the convention of
\eqref{eq:pole}. By \cite[\S3, (4)]{WP}, for $v\ne u$ at the same
point,
\begin{equation}\label{twobase}
 b_v+b_u=2\big((\xi_v\mid\xi_u)^Y_o-(\xi_v\mid\xi_u)^X_x\big).
\end{equation}
By the comparison in \eqref{eq:pole},
\begin{equation}\label{eq:footdist}
 \cosh d(o,p_v)\le \exp\big(\max(b_v,b_{-v})\big).
\end{equation}
In particular the diameter of each lifted projected fibre is
at most $H=\operatorname{arcosh}2$, which is the bound of Wu and Peng
\cite[(6)]{WPI}. Indeed take $o$ another foot
on that fibre, and use either direction of the line there making
angle at least $\pi/2$ to a given endpoint, as in the proof of
\eqref{eq:pole}. Only the curvature upper bound $-1$ on $Y$ and
nonnegativity of the source Gromov product enter that argument.
The same bound holds for the inverse
whenever the original source has sectional curvature at most $-1$.

For points or ideal endpoints set
$\delta_x(a,b)=\exp(-(a\mid b)_x)$ in the respective cover.
In the target we use its triangle inequality even on finite
points, where it need not vanish on the diagonal. This is strong
hyperbolicity of $\operatorname{CAT}(-1)$ spaces
\cite[Definition 4.1 and Theorem 5.1]{NS}, passing to boundary
arguments by limits along rays. A point $a_R$ at distance $R$ on
the ray from $x$ to $\xi$ satisfies $\delta_x(a_R,\xi)=e^{-R}$.

\paragraph{Proof of part (1).}
Let $f:X\to Y$ be any equivariant map for the marking with
\[
 (1+\epsilon)^{-1}d_X(p,q)-\epsilon
 \le d_Y(f(p),f(q))\le (1+\epsilon)d_X(p,q)+\epsilon
\]
on the universal covers. No continuity is necessary. Equivariance,
cocompactness and the upper bound keep $f$ at bounded distance from
the footpoint correspondence, so images of rays converge to the
matched endpoints. Write $o=f(x)$ and use the notation of
\eqref{twobase}. For any fixed large positive integer $R$ the target
kernel at two ideal endpoints differs from its value on the images
of the two ray points at time $R$ by $O(e^{-R/2})$, uniformly for
$0\le\epsilon\le1$. Indeed the successive terms on one ray are at
most $e^{5/2-j/2}$ at times $j,j+1$, by the two distance estimates.
Sum and apply the target triangle inequality for the kernel.

The three distances in the product of two finite ray points change by
at most $O((R+1)\epsilon)$ each. The finite source product is at most
its ideal limit by the ordinary triangle inequality along the two rays.
Consequently for all unit $v,u$ at $x$,
\[
 \delta_o(\xi_v,\xi_u)
 \ \ge\ \delta_x(\xi_v,\xi_u)-\beta,\qquad
 \beta=O(e^{-R/2}+(R+1)\epsilon).
\]
In the source we use only this monotonicity and the equality
$\delta_x(\xi_u,\xi_{-u})=1$.

Fix $v$. The function
$u\mapsto\delta_o(\xi_v,\xi_u)-\delta_o(\xi_v,\xi_{-u})$
is continuous and odd on the connected direction sphere, so it has
a zero. For this $u$, the two equal target kernels are at least
$(1-\beta)/2$ by the target triangle inequality applied to
$\xi_u,\xi_{-u}$. Thus for $\beta<1/3$ they are at least $1/3$.
The upper bound on the ratio of each source kernel to the corresponding
target kernel is $1+3\beta$. Formula \eqref{twobase} gives
\[
 b_v+b_u\le2\log(1+3\beta),\qquad
 b_v+b_{-u}\le2\log(1+3\beta).
\]
But $b_u+b_{-u}=2(\xi_u\mid\xi_{-u})_o^Y\ge0$. Hence
$b_v\le2\log(1+3\beta)$ for all $v$.
It follows by \eqref{eq:footdist} that the projected diameter is at
most $2\operatorname{arcosh}((1+3\beta)^2)$, uniformly in the
source geometry. Take $R$ large first, then $\epsilon$ small. The
target-only diameter criterion now gives the isometry. A marking
homeomorphism with the stated bilipschitz bound lifts to an equivariant
map with the same bound by lifting paths in both directions.

\paragraph{Encoding marked realizations.}
Fix a reference universal cover $X_0$ with quotient diameter at most
$D$, and fix $z_0\in X_0$ and a direction $v_0$ there. For each
realization with universal cover $X_i$, choose an equivariant
normalized conjugacy $h_i:SX_0\to SX_i$ and let $z_i=\pi h_i(v_0)$.
For a conjugacy between any two of these covers and any pair of
points in the first cover, any corresponding feet in the second
have distance differing from the original by at most $2H$.
Indeed one can first use the two directions tangent to the connecting
geodesic, which give the original distance exactly. Changing either
direction moves its image foot by at most $H$.
In particular $B(z_i,D+2H)$ contains representatives of every base
orbit, by taking preimages through $h_i$ and translating in $X_0$.
Here balls can be taken closed.

Fix a large $R$ and a small $0<\tau<1$. In each $X_i$ choose an
ordered $\tau$-net of the ball $B(z_i,D+2H+R)$ with uniformly
bounded cardinality. A maximal separated set works by volume
comparison. Its disjoint balls of radius $\tau/2$ have volume at
least that of the Euclidean ball, and all lie in a ball of radius
$D+2H+R+1$ with volume at most the comparison volume in curvature
$-\kappa$. Make also a single ordered $1$-net in
$B(z_0,D+4H+R)$ with cardinality bounded by the same argument.
For every net point $a$ in $X_i$ choose a unit direction at $a$
and lift it back by $h_i^{-1}$ to the reference cover. Its foot
belongs to the latter ball. Label $a$ by the index of a reference
net point within distance one of that foot.

The code consists of the net cardinality, the ordered labels and
all integer parts of pairwise net distances divided by $\tau$.
There are at most finitely many codes in terms of
$n,\kappa,D,R,\tau$. Suppose two codes agree. Correspond the nets
by their order, and use $h_j h_i^{-1}$ to match the ideal endpoints.
For a matched pair of net points $a,a'$, every foot corresponding to
$a$ under this conjugacy lies within $2+3H$ of $a'$. Indeed using
the chosen direction at $a$ puts the two reference feet within two,
and applying $h_j$ costs at most $2H$ more. The final $H$ allows
any direction at $a$.

Associate to any point of the chosen ball in $X_i$ the mate of a net
point within $\tau$. This assignment $f$ changes distances by at most
$3\tau$ there and stays within $K=3+5H$ of every corresponding
foot, by the two-point bound and $\tau<1$. No continuity is needed.
Take $x\in B(z_i,D+2H)$ and $o=f(x)$. The ray point $a_R$ in any
unit direction at $x$ belongs to the netted ball. Its image $f(a_R)$
is within $K$ of the point at time $R$ on the corresponding target
line, whose point at time zero is within $K$ of $o$. Thus
\[
      (f(a_R)\mid \xi)^Y_o\ge R-2K ,
\]
where $\xi$ denotes the matched endpoint and $Y=X_j$.
Indeed in the defining product with the point at time $s>R$ use
the lower bounds $R-2K,s-K$ on the distances from $o$ and the upper
bound $s-R+K$ on the remaining side. The change of finite products
is at most $9\tau/2$. By the same target triangle inequality and
source monotonicity as in part (1), the one-sided error
$\delta_x(\xi_v,\xi_u)-\delta_o(\xi_v,\xi_u)$ is at most
\[
                     2e^{-R+2K}+9\tau/2 .
\]
Choose $R$ large and $\tau$ small in terms only of $n,\kappa$ so
this bound can serve as $\beta$ in the last step of part (1).
It suffices to do this for the representatives of the orbits because
the conjugacy is equivariant. The target diameter criterion applies here.
Each code gives at most one marked isometry class, proving part (2).

\section{A global test by the mean angular determinant}\label{sec:global}
Assume $-\kappa\le\sec_N\le-1$ and only strict negative curvature
on the closed source. Use the flip-normalized strict contact conjugacy.
Put $n=d+1$, $a(x)=\operatorname{diam}\{p(x,v):v\in S_xX\}$
on the source cover, and use Liouville probability.
The function $a$ is continuous and descends to the quotient.
Let $\mathcal D=\int(J-1)$, $J=|\det C|$.
Below $C$ in estimates denotes a scalar constant unless it occurs
as the vertical derivative, for example inside a norm or determinant.
We write $p(x,v)=\pi h(x,v)$ on the covers.
Constants below depend only on $d,\kappa$.
Write $V_\kappa(t)$ for the radius $t$ ball volume in the
simply connected $n$-dimensional model of curvature $-\kappa$.

\begin{theorem}\label{familydeficit}
For $d\ge3$, writing $R=\operatorname{diam}N$,
\[
 \frac{1}{\operatorname{vol}M}\int_M a(x)^d\,dx\le C\mathcal D ,
 \qquad
 \max_x a(x)^{2n+q_d}\le C\,V_\kappa(R+2+2\operatorname{arcosh}2)\mathcal D .
\]
Here $q_3=4$, $q_4=5$ and $q_d=d$ for $d\ge5$.
Consequently the target-only diameter theorem implies a uniform
positive gap from one in the mean angular determinant of any
non-isometric conjugacy at fixed $d,\kappa$ and bounded $R$.
\end{theorem}

\begin{proof}
Write $H=\operatorname{arcosh}2$. The two-endpoint estimate
\eqref{eq:pole} gives $a\le H$ by taking the pole at any image foot.
It uses only the sectional upper bound on the target and
nonnegative source Gromov products.

Fix $x$ with $a=a(x)>0$ and choose two image feet at distance $a$.
About each pole take the parallel angular coordinate $s_0=P^{-1}w$.
On the part projecting within $c_0 a$ of the pole it is a local
diffeomorphism with $|dp|\le 2|ds_0|$ and
$|\det ds_0|\le C J$, by \eqref{nearcoords} and $\|T\|_{\rm op}<1$.
Take $c_0\le1/8$ sufficiently small since $a\le H$.
The angular image of this part contains the angular ball of
radius $c_0a/4$ about the chosen direction at the pole.
Indeed lift meridians starting at the chosen preimage.
Their projections stay within $c_0a/2$ of the foot, so
continuation holds by compactness in the local diffeomorphism locus.
Thus the $J\,dv$ mass of each part is at least $c_1a^d$ by the
area formula, with $dv$ round probability.

Let $b(x)=\int_{S_x} (J-1-\log J)\,dv$. The part of $J$ above
two has integral at most $C b(x)$. Thus either $b(x)\ge c_2a^d$
or both neighbourhoods have $dv$ mass at least $c_3 a^d$.
In the second case let $f$ be the distance from the first foot to
the variable foot. This is Lipschitz on the fixed sphere, takes
values in $[0,a]$, and $|df|\le |B|$ almost everywhere.
Choose a median $m$ of $f$ for round probability. If $m\le a/2$,
put $F=(f-m)_+$, and otherwise put $F=(m-f)_+$. Then
$0\le F\le a$, the set $\{F>0\}$ has measure at most $1/2$,
and $F\ge a/4$ throughout at least one of the two neighbourhoods.
Set
\[
 q=\frac{2d}{d-2},\qquad p=\frac{2(d-1)}{d-2},\qquad
 X=\|F\|_q\ge c\,a^{1+d/q}=c\,a^{d/2}.
\]
For $u=F^p$ the spherical Sobolev--Poincar\'e inequality gives
$\|u\|_{d/(d-1)}\le C_d\|du\|_1$. Indeed the usual estimate
after subtracting the mean also controls the mean since $u$
vanishes on a set of measure at least $1/2$.
On $\{\|C\|_{\rm op}\le2\}$ we have $|dF|\le2|T|$ almost
everywhere, and on the complement $|dF|\le |C|$ by
$B=TC$ and $\|T\|_{\rm op}<1$. As $pd/(d-1)=2(p-1)=q$,
Cauchy--Schwarz gives
\[
 X^p\le C_d X^{p-1}\|T\|_2+
           C_d a^{p-1}\int_{\{\|C\|_{\rm op}>2\}} |C|\,dv .
\]
If the first term is at least half the left side then
$\|T\|_2^2\ge c X^2\ge c' a^d$. Otherwise the integral in the
second term is at least $c X^p/a^{p-1}\ge c' a^d$, since
$dp/2-(p-1)=d$. Including the earlier alternative involving
$b(x)$ gives
\[
 a(x)^d\le C\left(b(x)+\int_{S_x}|T|^2\,dv+
                      \int_{\{\|C\|_{\rm op}>2\}} |C|\,dv\right).
\]
No measurable choice of the feet or median is needed. Integration
using Lemma~\ref{largeC} and \eqref{eq:weakerror} proves the first
assertion.

For the second fix a maximal fibre at $x$ and put $A=a(x)>0$.
If $x'$ has distance at most $r$ from $x$, take any pole $o$ in the target cover. For each endpoint $\xi$ the Busemann displacement from
$o$ to the corresponding foot at $x'$ is at most the supremum of these displacements over all endpoints, denoted by $b_{x'}(o)$.
Changing the source point from $x'$ to $x$ changes this by at most
$r$ by the source Busemann cocycle \cite[\S3]{WP}. Applying
\eqref{eq:footdist} to the two ends of every ray at $x$ gives
\[
        b_{x'}(o)+r\ge \log\cosh(A/2).
\]
Hence $b_{x'}(o)\ge r$ for every $o$ and every $x'$ in the source ball with $r=\tfrac12\log\cosh(A/2)$,
where $c A^2\le r<1$ on this bounded range. In particular $a(x')\ge r$
by choosing a foot as pole.

For precision set
\[
 E(x')=b(x')+\int_{S_{x'}}(1+J)|T|^2\,dv+
            \int_{\{\|C\|_{\rm op}>2\}\cap S_{x'}} |C|\,dv .
\]
Its normalized integral is $O(\mathcal D)$ by the same estimates.
We claim $E(x')\ge cA^{q_d}$ throughout this ball. This already
follows if $a(x')$ exceeds a fixed small constant from the first
part's pointwise bound. Otherwise take the centred parallel chart
$s=P^{-1}w$ of \eqref{eq:center} on that fibre. It can be used
with $\sup|F|\le3a(x')$ for $F=\log_o p$, and $\int F\,d\omega=0$.
No variation of this pole in the base is required. The chart
Jacobian and \eqref{eq:approxdF} give
\[
 \|d_s F\|_2^2\le C E(x'),\qquad
 \|F\|_{2d/(d-2)}\le C \sqrt{E(x')}.
\]
The second estimate is round Sobolev--Poincar\'e. We have
$|d_s F|\le C$ by the slope bound, so also
$\|F\|_\infty^d\le C E(x')$ by the $L^{2d/(d-2)}$ estimate on a
cap of radius comparable to $\|F\|_\infty$ at the maximum.

Put $f(s)=\langle F(s),s\rangle$. The target Busemann
displacement for $w$ differs from $f(s)$ by $O_\kappa(|F(s)|^2)$,
by integrating from $p$ to $o$ and using the horosphere Hessian
bound. Since $b_{x'}(o)\ge cA^2$, either
$\|F\|_\infty\ge c' A$, which suffices, or
$\|f\|_\infty\ge c'' A^2$.
In the latter case oddness gives $\int f\,d\omega=0$, and
\eqref{eq:approxdF} in its pointwise form gives
$|df|\le C |F|$ (the normal derivative term is $O(|F|^2)|T|$).
In particular $\|df\|_\infty\le C A$.

For completeness, any smooth mean-zero function on a round sphere
has at each point $s$ the bound
\[
 |f(s)|\le C_d\int d(s,t)^{1-d}|df(t)|\,d\omega(t).
\]
Average the difference $f(s)-f(t)$ in polar coordinates and
integrate along meridians. The resulting weight at radius $u$ is
$\int_u^\pi\sin^{d-1}v\,dv/\sin^{d-1}u\le C_d u^{1-d}$.
This works also for $C^1$ functions. At a maximum of $|f|$, the
part within distance $\beta A$ costs at most $C\beta A^2$, absorbed
for a fixed small $\beta>0$. On the rest use H\"older with exponents
$2d/(d-2)$ and $2d/(d+2)$. Integrating the power of the weight gives
\[
 A^2\le C\sqrt{E(x')}\begin{cases}
 1& d=3,\\
 (1+|\log A|)^{3/4}&d=4,\\
 A^{(4-d)/2}&d\ge5 .
 \end{cases}
\]
This proves the claim, using boundedness of
$A(1+|\log A|)^{3/2}$ in dimension four.

The source cover ball of radius $r$ has volume at least
$\omega_n r^n$ by nonpositive curvature. Its projection to $M$
has multiplicity at most the number of $\gamma$ with
$d_X(x,\gamma x)\le 2r$. For an image foot $y$ of $x$, these
elements satisfy $d_Y(y,\gamma y)\le 2r+2H$ by using the tangent
directions to the joining geodesic and then changing the two feet.
Translates by them of the Dirichlet fundamental region about $y$
are disjoint up to null sets and contained in the target ball of
radius $R+2r+2H$. Volume comparison bounds the multiplicity by
$V_\kappa(R+2+2H)/\operatorname{vol}(N)$. The total base
volumes agree by the contact hypothesis. Thus the normalized
measure of the projected ball is at least
$\omega_n r^n/V_\kappa(R+2+2H)$.
Integrate the bound on $E(x')$ there to obtain the second assertion.
\end{proof}

\section{An angular criterion and a gap for maps in the marking}\label{sec:angular}

Assume $n=d+1\ge4$ and the hypotheses of Theorem~\ref{finitecodes}(1)
on the marked lengths and curvatures. In particular only the target
has numerical curvature bounds $-\kappa\le\sec_Y\le-1$.
For arbitrary $x\in X$ and $o\in Y$, write $u(v)\in S_oY$ for the
unit direction to the matched endpoint of $v\in S_xX$, and put
$b(v)=\beta^Y_{\xi_v}(o,p_v)$. Write $m=\min(1,\max_v b(v))$ at this pair of points. Use probability on each sphere
and normalized volume on the quotient.

\begin{lemma}\label{chainangular}
For any linear isometry $R:T_xX\to T_oY$,
\[
 m^{(d+2)/2}\le C_d\int_{S_xX}|u(v)-Rv|^2\,dv .
\]
The bound holds at every pair of observation points, with no
control of the regularity of the boundary map.
\end{lemma}
\begin{proof}
The two-endpoint identity \eqref{twobase} and hyperbolic hinge
comparison give
\[
 b(v)+b(-v)\ge0,\qquad
 b(v)+b(j)\le -2\log\big(|u(v)-u(j)|/2\big)
                  \le C |u(v)+u(j)|^2
\]
in the second inequality chain whenever $|u(v)+u(j)|\le1$.
Indeed the source product is nonnegative and the target product
is at most minus the logarithm of the sine of half the angle.
The last step uses $|u(v)-u(j)|^2=4-|u(v)+u(j)|^2$.

Put $e(v)=|u(v)-Rv|^2+|u(-v)+Rv|^2$ and $\eta=\int e$.
Take a small dyadic $r=2^{-J}$ such that $\eta\le r^{d+2}$.
Fix any $v$, put $z=R^{-1}u(v)$ and take a uniformly distributed
$q\in S_xX$. On the shortest round arc from $z$ to $q$ let $q_t$
be the point at fraction $t$ of the arc. The antipodal exception
has probability zero. The law of $q_t$ for $0<t\le1$ has density
at most $t^{-d}$ relative to round probability. In polar coordinates
the angular radius $\theta$ is sent to $t\theta$ and
$\sin(t\theta)\ge t\sin\theta$.

Partition $[r,1]$ into intervals $[s,2s]$ for $s=2^j r$,
$0\le j<J$. On each use
\[
           N_s=\left\lceil(s/r)^{1+d/2}\right\rceil
\]
equal steps. Let $t_0=r,\ldots,t_L=1$ list all partition nodes,
including subdivisions. The expected value of
\[
  |z-q_{t_0}|^2+
  \sum_{i<L}|q_{t_{i+1}}-q_{t_i}|^2+
  \sum_{i=0}^L e(q_{t_i})
\]
is bounded by
\[
 C_d\left(r^2+\sum_s(s^2/N_s+N_s s^{-d}\eta)\right)
 \le C'_d r^2 .
\]
Indeed the speed is at most $\pi$ and each interval costs at most
$C_d r^2(s/r)^{1-d/2}$, summable because $d>2$.
The same bound holds with $-q$ in place of $q$, starting at the
same $z$. Choose $q$ for which the sum of the two costs is at
most $C''_d r^2$.

For small enough $r$ the preceding endpoint inequalities give
\[
 b(v)-b(q_{t_0})\le b(v)+b(-q_{t_0})
       \le C(|z-q_{t_0}|^2+e(q_{t_0})).
\]
For consecutive nodes $i,i+1$ apply the same argument with
$q_{t_i}$ and $-q_{t_{i+1}}$, paying the squared step length
and the two endpoint errors, up to an absolute factor. All uses
meet the small chord condition because the total cost is small.
Summing gives $b(v)\le b(q)+C_d r^2$ and, from the other arc,
$b(v)\le b(-q)+C_d r^2$. Since $b(q)+b(-q)\le C e(q)$, this gives
$b(v)\le C_d r^2$ for arbitrary $v$. Hence $m\le C_d r^2$.
For small positive $\eta$ take $r$ between $\eta^{1/(d+2)}$
and twice that number. For zero $\eta$ let $r$ tend to zero.
For larger $\eta$ use $m\le1$.
\end{proof}

\begin{lemma}\label{stretchgap}
At these same points every linear map $L:T_xX\to T_oY$ satisfies
\[
 \int\langle Lv,u_o(v)\rangle\,dv
 \le (1-c(n,\kappa)m^{(n+1)/2})\int|Lv|\,dv ,
\]
where $u_o(v)=u(v)$ and $m$ is the truncated maximum just defined.
\end{lemma}

\begin{proof}
Write $u_o(v)$ for the direction at $o$ of the endpoint matched
to $v$. First we prove that for any $D<\infty$ and $\delta>0$
there is a positive lower bound for $|u_o(v)-u_o(w)|$ if
$d_Y(o,p_0)\le D$ and $|v-w|\ge\delta$, where $p_0$ is any
image foot over $x$. It depends only on $D,\delta,\kappa$.
By Theorem~\ref{finitecodes} and its proof the fibre diameters
are at most $H=\operatorname{arcosh}2$ and corresponding feet
distort distances by at most $2H$.
Let $x_v(R)=\exp_x(Rv)$, $y_v(R)=\exp_o(Ru_o(v))$.
The image foot of the source velocity at time $R$ follows the
asymptotic ray starting at $p_v$ by the conjugacy. Its distance to
$y_v(R)$ is at most $D+H$ by convexity. Hence
\[
 R|v-w|\le d_X(x_v(R),x_w(R))
 \le 2D+4H+d_Y(y_v(R),y_w(R)).
\]
The first inequality uses nonpositive source curvature.
By comparison with curvature $-\kappa$ along the shorter angular arc,
\[
 d_Y(y_v(R),y_w(R))\le
 \kappa^{-1/2}\sinh(\sqrt{\kappa}R)\angle(u_o(v),u_o(w)).
\] Choose $R$ so that
$R\delta>2D+4H+1$ to obtain the claimed separation.

For a linear map $L:T_xX\to T_oY$ normalize $\int|Lv|\,dv=1$ and put
\[
            \epsilon=\int\big(|Lv|-\langle Lv,u_o(v)\rangle\big)\,dv .
\]
We claim that for sufficiently small $\epsilon$ the least singular
value of $L$ has a positive lower bound, both constants depending
only on $n,\kappa$. Otherwise take examples with $\epsilon_j\to0$
and least singular value tending to zero. Use orthonormal frames to
identify the source and target spheres with fixed spheres.
By equivalence of norms pass to $L_j\to L_\infty\ne0$, singular.
By nonnegativity and passage to a further subsequence we have
\[
 u_{o_j}(v)\ \longrightarrow\ L_\infty v/|L_\infty v|
                  \quad\text{for almost every }v .
\]

Let $y_j$ denote the chosen image feet over $x_j$. If $d_Y(o_j,y_j)$ stays bounded on a subsequence,
the separation just proved passes to the limiting map on the set of
convergence, and then by density and continuity to any distinct
directions off the kernel. This is impossible. For example, adding
and subtracting a nonzero kernel vector to a nonzero perpendicular
vector and normalizing gives distinct directions with the same image.

Otherwise take $r_j=d_Y(o_j,y_j)\to\infty$. Let $z_j$ be the source
direction matched to the forward endpoint of the ray from $y_j$
through $o_j$. Pass to $z_j\to z$ and also to a limit of the unit
directions from $o_j$ back to $y_j$ in the chosen frames.
For every fixed $v\ne z$ the matched ray at $y_j$ makes an angle
$\theta_j$ bounded away from zero with the segment towards $o_j$,
by separation at $D=0$. If $\varphi_j$ is its endpoint's angle
at $o_j$ with the segment back to $y_j$, then
\[
               \sin(\theta_j/2)\sin(\varphi_j/2)\le e^{-r_j}.
\]
Indeed the exponential of the Busemann difference between the two
poles is at least $\cosh r_j-\cos\theta_j\sinh r_j\ge
e^{r_j}\sin^2(\theta_j/2)$, and the reciprocal satisfies the bound
with $\varphi_j$. Thus the limit of $u_{o_j}$ is constant almost
everywhere, contrary to oddness of the normalized nonzero linear map.
This proves the claim.

For small $\epsilon$ the odd diffeomorphism $A(v)=Lv/|Lv|$ has
uniformly bounded Jacobian since $\|L\|$ is bounded by normalization.
The identity
\[
           2\epsilon=\int |Lv|\,|u_o(v)-A(v)|^2\,dv
\]
therefore bounds $\int |u_o(A^{-1}w)-w|^2\,dw$ by $C(n,\kappa)\epsilon$.
Apply the proof of Lemma~\ref{chainangular} to
$u_o\circ A^{-1}$ and $b\circ A^{-1}$ on the target sphere, with
the identity as comparison isometry. The two starting inequalities
of that proof are unchanged by an odd reparametrization, and so is
the maximum of $b$. It follows that $m^{(n+1)/2}\le C(n,\kappa)\epsilon$.
For larger $\epsilon$ the same conclusion follows from $m\le1$.

Removing the normalization, including the zero map, yields
\[
 \int\langle Lv,u_o(v)\rangle\,dv
 \le (1-c(n,\kappa)m^{(n+1)/2})\int|Lv|\,dv .
\]
\end{proof}

\section{Mean speed controlled by the mean visual radius}\label{sec:speed}

Assume smooth closed connected negatively curved manifolds of
dimension $n=d+1\ge4$ with equal marked lengths and target
sectional curvatures in $[-\kappa,-1]$. Use normalized volume $\nu$
on the source quotient and angular probability. Write
\[
 R(x,o)=\max_v\beta^Y_{\xi_v}(o,p_v),\qquad
 r(x)=\inf_o R(x,o),\qquad H_0=\operatorname{arcosh}2 .
\]
We use no regularity or inverse of a minimizing map. The marked
endpoint identities give $|b(v)|\le R(x,o)$ for
$b(v)=\beta^Y_{\xi_v}(o,p_v)$, by the antipodal formula.
The cocycle makes $R$ separately $1$-Lipschitz in the two variables
and $r$ is $1$-Lipschitz. Taking any corresponding foot as pole and
using the diameter bound gives $0\le r\le H_0$.

\begin{theorem}\label{variablestretch}
For every locally Lipschitz equivariant map $f$ in the marking,
\begin{align*}
 \int_{SM}|df_x v|\,d\mu_M
 &\ge 1+c(n,\kappa)
       \left(\int_M \min(1,R(x,f(x)))\,d\nu(x)\right)^{(n+1)/2}
 \\ &\ge 1+c'(n,\kappa)
       \left(\int_M r(x)\,d\nu(x)\right)^{(n+1)/2}.
\end{align*}
If every radius-$D$ ball in the lifted source contains a point
with projected diameter at least $\delta>0$, then the mean speed
has a positive gap above one depending only on $n,\kappa,\delta,D$.
In particular a bound for the diameter of either quotient gives
a uniform gap for nonisometric markings. These assertions impose
no numerical curvature restriction on the source.
\end{theorem}

\begin{proof}
Write $p=(n+1)/2$, $a(x)=\min(1,R(x,f(x)))$ and define
\[
 E(x)=\int |df_xv|\,dv,\qquad
 e(x)=E(x)-\int\langle df_xv,u_{f(x)}(v)\rangle\,dv .
\]
The pointwise estimate of Lemma~\ref{stretchgap} gives
\begin{equation}\label{aweighted}
                         e(x)\ge c(n,\kappa)a(x)^p E(x).
\end{equation}
This includes $E=0$.

Use the first angular moment
\[
      W(x)=\int\beta^Y_{\xi_v}(f(x),p_v)\,v\,dv,\qquad
      \gamma_n=\int|\langle v,v_0\rangle|\,dv<1
\]
for any unit $v_0$. Then $|W(x)|\le\gamma_n R(x,f(x))$.
In distributions on $M$,
\[
                        \operatorname{div}W=1-E+e .
\]
Indeed along the flow the Busemann difference has derivative
$1-\langle df_xv,u_{f(x)}(v)\rangle$ almost everywhere.
Multiply by a base test function and integrate by parts along the
flow, as in Wu and Peng \cite[Proposition 7.2]{WPSmooth}.
The difference quotients are bounded for the fixed map by compactness
and local Lipschitz continuity. This identity also holds against
Lipschitz test functions by approximation.

The separate Lipschitz bounds for $R$ give
$|\nabla a|\le 1+\|df\|_{\rm op}\le 1+C_n E$ almost everywhere,
and $\nabla a=0$ almost everywhere on $\{a=1\}$. Test the divergence
by $a$. Since $e\ge0$,
\[
 \int a\,d\nu
 \le \int aE\,d\nu-\int\langle W,\nabla a\rangle\,d\nu
 \le \gamma_n\int a\,d\nu+C_n'\int aE\,d\nu .
\]
The strict inequality $\gamma_n<1$ allows absorption. Thus by
H\"older and \eqref{aweighted},
\[
   \left(\int a\,d\nu\right)^p
        \le C(n,\kappa)\left(\int e\,d\nu\right)
                            \left(\int E\,d\nu\right)^{p-1}.
\]
Since $\int E\,d\nu=1+\int e\,d\nu$, the claim follows by considering
$\int E\le2$ and $\int E>2$ separately. Also $a\ge r/H_0$.

It remains to bound the mean radius from below in the stated
geometric cases. Write $A(x)$ for the projected diameter.
By \eqref{eq:footdist}, $r(x)\ge\log\cosh(A(x)/2)$.
Put $s=\tfrac12\log\cosh(\delta/2)>0$.
Every ball of radius $D+s$ contains a ball of radius $s$ on
which $r\ge s$ by the Lipschitz bound. The latter ball has volume
at least that of a Euclidean radius-$s$ ball by nonpositive curvature.
There is also a uniform upper bound for the volume of a radius-$D+s$
ball in $X$. Indeed its entire unit bundle maps under $h$ into
the unit bundle over a target ball of radius $D+s+2H_0$ by the
two-foot comparison. The lifted Liouville volumes agree and the
target ball volume is bounded by comparison with curvature $-\kappa$.
Integrate the local lower bound for the integral of $r$ over
centres in a fundamental domain, then unfold the deck translates.
Each point receives a weight equal to the volume of its lifted
radius-$(D+s)$ ball. The uniform upper bound just proved gives a
positive lower bound on $\int r\,d\nu$. Finally a nonisometry has
some $A(x)>\delta(n,\kappa)$ by Theorem~\ref{unif}. Its orbit gives
the density hypothesis at scale $\operatorname{diam}M+1$.
The two-foot comparison also gives
$\operatorname{diam}M\le\operatorname{diam}N+2H_0$ by equivariance.
\end{proof}

\section{How angular mass can concentrate}\label{sec:mass}

Assume $n=d+1\ge4$, equal marked lengths and common sectional
bounds $[-\kappa,-1]$. Write $\gamma=1/\sqrt\kappa$ and keep the
unshifted, reversal-normalized $h(x,v)=(p_v,w_v)$, $J=|\det C|$
and $T=BC^{-1}$. Use operator norms in this section. Use round
probability $dv$ on each source sphere and let $D(v,r)$ denote
a round ball in that sphere. All constants below depend only on
$n,\kappa$ unless other parameters are indicated. From here on $a(x)$ is again
the projected diameter of Section~\ref{sec:global}, and no longer the truncated
displacement in the proof of Theorem~\ref{variablestretch}.

\begin{theorem}\label{angularmass}
There exist $c>0$, $K<\infty$ such that at every lifted $x$,
\[
  \int_{D(v,r)} (|B|+|C|+J)\,dv\le K r^{d\gamma}
                 \qquad(0<r\le\pi).
\]
If $a(x)\ge\delta>0$, then with $c$ also depending on $\delta$
\[
 \int_{\{|T|\ge c\}}|B|\,dv\ge c.
\]
In particular for any $q>1$ the unweighted slope satisfies
\[
 \left(\int_{S_xX}|T|^2\,dv\right)^{q-1}
          \int_{S_xX}|C|^q\,dv \ \ge c(n,\kappa,q,\delta)>0 .
\]
\end{theorem}
\begin{proof}
First we show a uniform modulus on each fibre. For directions $v,j$
at round distance $\delta\in(0,1)$ take
$R=\gamma\log(1/\delta)$. The corresponding ray points at time $R$
are at distance at most $\delta\sinh(\sqrt\kappa R)/\sqrt\kappa$
by Jacobi comparison, also for the reversed directions.
Consequently their conjugate feet are at bounded distance:
the two-foot comparison in the proof of
Theorem~\ref{finitecodes} gives additive error at most
$2\operatorname{arcosh}2$ directly.

Put $o=p_v$ and let $u_o(j)$ be the direction to the matched
endpoint at $o$. The rays to this endpoint from $o$ and $p_j$ stay
within their initial distance by convexity. Thus at time $R$ the
rays from $o$ to the endpoints corresponding to $v,j$ are at
bounded distance. Hinge comparison gives
\[
 |u_o(j)-w_v|+|u_o(-j)+w_v|\le K\delta^\gamma
\]
by $\sinh R$ growth, enlarging $K$ for bounded $R$.
Pair $j$ with $-v$ and $-j$ with $v$ in the first comparison of
Lemma~\ref{chainangular}. Since the two displacements for
$\pm v$ vanish, both displacements for $\pm j$ at $o$ are bounded
above by $K\delta^{2\gamma}$ for small $\delta$. Thus
\eqref{eq:footdist} implies $d_Y(p_j,o)\le K\delta^\gamma$.
Along the segment to $o$ the direction to the forward endpoint
changes relative to parallel transport by at most $\sqrt\kappa$
times the segment length, by the horosphere Hessian bound.
Equivalently apply distance Hessian comparison to points tending
to the endpoint and pass to the limit in the two directions.
It follows that the radial parallel coordinate $s=P^{-1}w$
of \eqref{nearcoords} satisfies
\[
                   |s(j)-w_v|\le K\delta^\gamma.
\]

We justify use of the angular Jacobian on a fixed small cap despite
the possible absence of global injectivity of $s$. With pole $o=p_v$
take the fixed small radius $\rho_0$ of \eqref{nearcoords}. As long
as $d_Y(p_j,o)<\rho_0$, the map $s$ is a local diffeomorphism with
$|dp|\le2|ds|$ and absolute Jacobian at least $2^{-d}J$.
On the ball of round radius $\rho_0/4$ about $w_v$ there is a single
inverse branch through $v$, obtained by lifting radial arcs from
$w_v$. Each lift stays within distance $\rho_0/2$ in the base and
continues by compactness, as in the proof using \eqref{nearcoords}.
The lifts vary continuously by local inversion. For $r$ uniformly
small, every radius in $D(v,r)$ maps by $s$ into that ball, and
its feet stay within $\rho_0/2$, by the estimates just proved.
Composing this image path with the inverse branch recovers the
original path by uniqueness of lifts. In particular $s$ is injective
on this cap. Its image lies in a round cap of radius $K r^\gamma$.
This proves the estimate for $J$ there. Cover the unit sphere by
a bounded number of caps of fixed radius to get the global estimate
and increase the constant for larger radii.

Finally $|B|\le |C|\le K J$ pointwise. For the second inequality
recall the stable and unstable decomposition used to prove
invertibility of $C$. The absolute pairing of the two components
of $(0,e)$ is at least $|e|^2/(2\sqrt\kappa)$ by source horosphere
comparison. The same pairing of the components of $(Be,Ce)$ is
bounded above by $K(|Be|^2+|Ce|^2)$ by the target bounds on the
graph operators and the inverse of their sum. Thus every singular
value of $C$ is bounded below by a positive constant. The product
of singular values now controls the largest one.

For the lower estimate assume $a(x)\ge\delta$. Take two feet attaining this diameter. The function
measuring distance from the first foot differs by a fixed positive
amount on two fixed-size caps around the chosen directions, by
the uniform modulus. The round $L^1$ Poincar\'e inequality therefore
gives $\int |B|\,dv\ge c_0>0$, since its gradient is bounded by
$|B|$ almost everywhere. On $\{|T|<c\}$ the integral is at most
$c\int |C|\,dv$ by $B=TC$. Choosing $c$ small gives the assertion.
H\"older's inequality on the remaining set and
$\Pr(|T|\ge c)\le c^{-2}\int|T|^2\,dv$ give the last estimate.
\end{proof}

In particular if the mean squared slope on a sequence of such
fibres with $a(x)\ge\delta>0$ tends to zero, a bounded positive amount of
angular mass must remain on sets of vanishing probability. Each
fixed small cap carries at most $K r^{d\gamma}$ mass, so the
concentration cannot be at finitely many points. A uniform first
moment by itself does not exclude such a sequence.

\section{Angular singular values and individual focal times}
Assume both sectional curvatures lie in $[-k^2,-1]$ with $k\ge1$.
Use the blocks, graph operators and maps $J_s,J_u$ from the proof
of Theorem~\ref{mixed} at zero relative time. Write $H_M=S_M+U_M$,
$H_N=S_N+U_N$. Let $\sigma_1\ge\cdots\ge\sigma_d$ be the singular
values of $C$ and let $r_1\ge\cdots\ge r_d$ be the decreasing
rearrangement of $|\tau_i|$.

\begin{theorem}\label{focalsingular}
With constants depending only on $k$, for every $i$ and $v$,
\[
           c_k e^{r_i}\le \sigma_i\le C_k e^{k r_i}.
\]
For $e\in\ker B_t$ at any crossing, writing $H_N(t)$ at the shifted
target point, one has
\[
        \langle H_N(t)^{-1} C_t e,C_t e\rangle
                =\langle H_M^{-1} e,e\rangle .
\]
In particular the crossing speeds $D_i$ lie in $[k^{-1},k]$
almost everywhere.
\end{theorem}

\begin{proof}
Put
\[
       R_+=S_N^{-1}+T,\qquad R_-=U_N^{-1}-T,\qquad
       W=R_++R_-,\qquad P=W^{-1/2}R_+W^{-1/2}.
\]
To compare the gaps to times let $A_t^0,B_t^0$ be the upper
blocks of the target geodesic flow, starting at $h(v)$.
Then $N(t)=(A_t^0)^{-1}B_t^0$ starts at zero and has derivative
$(A_t^0)^{-1}(A_t^0)^{-*}$ by the Jacobi equation and symplecticity.
Indeed $A_t^0$ has singular values between $\cosh t$ and
$\cosh(kt)$ by comparison for fields with zero initial derivative.
The lower bound follows from the scalar norm inequality $f''\ge f$
until the first zero, which it excludes. For the upper bound iterate
$f(t)\le f(0)+k^2\int_0^t(t-u)f(u)\,du$ for $t\ge0$, reversing
time if necessary. Since $A_t^0-B_t^0 S_N$ decays for $t\to+\infty$,
the limit of $N(t)$ is $S_N^{-1}$. Similarly the negative limit is
$-U_N^{-1}$. Thus for $t\ge0$ both $S_N^{-1}-N(t)$ and
$U_N^{-1}+N(-t)$ lie between
\[
              k^{-1}(1-\tanh(kt)) I
                  \quad\text{and}\quad (1-\tanh t) I .
\]

List the times in decreasing order as $b_i=\tau_{d+1-i}$.
Since $B_t=A_t^0(T+N(t))C$ and $N$ is strictly increasing, the
$i$th \emph{smallest} eigenvalue of $T+N(t)$ vanishes at $b_i$.
This uses the count of $d$ crossings including multiplicities.
In particular $R_\pm$ are positive definite. If $b_i\ge0$, the
$i$th smallest eigenvalue of $R_+$ lies between the preceding
two scalar bounds at $b_i$, by the min-max principle. For $b_i<0$
that eigenvalue is between $1/k$ and $2$, since the corresponding
eigenvalue of $T$ is positive and $\|T\|_{\rm op}\le1$.
For $R_-$ use index $d+1-i$ and time $-b_i$ instead.
As $2I/k\le W\le 2I$, the increasing eigenvalues $p_i$ of $P$
therefore satisfy
\[
           c_k e^{-2k|b_i|}\le p_i(1-p_i)
                        \le C_k e^{-2|b_i|}.
\]
Indeed the increasing eigenvalues of $I-P$ are the $1-p_i$ in
reverse order, and congruence by $W^{-1/2}$ changes ordered
positive eigenvalues by bounded factors.

The two graph transport identities give
\[
 C S_M C^*-D C^*=R_+^{-1},\qquad
 C U_M C^*+D C^*=R_-^{-1}.
\]
For example $C S_M-D=S_N J_s$ and
$J_s C^*=(I+T S_N)^{-1}$. Consequently
\begin{equation}\label{eq:gapmatrix}
 C H_M C^*=R_+^{-1}+R_-^{-1}
           =W^{-1/2}[P(I-P)]^{-1}W^{-1/2}.
\end{equation}
Since $2I\le H_M\le2kI$, ordering the eigenvalues proves the
singular value estimate. In this ordering step a termwise inequality
is preserved when both lists are sorted in the same direction.

The argument applies also at a shifted origin. The inverse of the
sum of inverses in \eqref{eq:gapmatrix} equals $R_+W^{-1}R_-$.
If $e\in\ker B_t$ then $z=C_t e$ satisfies $T_t z=0$. Hence the
quadratic form of this inverse on $z$ equals that of
$S_N^{-1}(S_N^{-1}+U_N^{-1})^{-1}U_N^{-1}=H_N(t)^{-1}$,
using all graph operators at that time. This gives the second
identity. Apply Lemma~\ref{speed} and the bounds on $H_M,H_N(t)$.
\end{proof}

\begin{corollary}\label{oneescape}
Under the hypotheses of Theorem~\ref{angularmass}, on every sphere
\[
              \int \exp\Big(\sum_i|\tau_i|\Big)\,dv\le C_{n,k}.
\]
For chosen fibres with $a(x)\ge\delta>0$ along a sequence with
$\int |T|^2\,dv\to0$, there are constants $L,c>0$ depending only
on $n,k,\delta$ and numbers $R_j\to\infty$ such that on the $j$th fibre
for all sufficiently large $j$,
\[
 \mathcal E_j=\{v:\tau_d>R_j,\ \max_{i<d}|\tau_i|\le L\},\qquad
 \int_{\mathcal E_j}|B|\,dv\ge c,\qquad
 \int_{\mathcal E_j}|\det J_s|\,dv\ge c .
\]
The reflected sets have the same bounds with $J_u$ in place of $J_s$.
All matrix norms in this corollary are operator norms.
\end{corollary}
\begin{proof}
Multiplication proves the exponential moment bound by
Theorem~\ref{angularmass}. As $|B|\le\sigma_1$,
on $\{r_2>L\}$ we have $|B|\le C_{n,k}e^{-L}J$.
Choose $L$ so the integral here uses at most one quarter of the
positive lower bound for $\int |B|$ in that theorem. Write
$E_j=\int |T|^2\,dv>0$. On $\{r_1\le R_j\}$ the integral of $|B|$
is at most $C_k e^{kR_j}\sqrt{E_j}$, which tends to zero with
$R_j=(4k)^{-1}\log(1/E_j)$. The remaining set splits into the
two reflected parts with equal integrals by reversal.
Finally, $J_u^{-*}=(I-U_NT)C$ and
$J_s^*H_N J_u=H_M$ imply
\[
        |\det J_s|=\frac{\det H_M}{\det H_N}
                       \det U_N\det R_-\, J.
\]
When $\tau_1\ge-L$, the above tail estimates bound $R_-$ below
by a positive constant depending only on $k,L$. This proves the
claim since $J\ge c_{n,k}|B|$.
\end{proof}

\section{Three orbit points and the inverse angular metric}

Assume negative source curvature and $-\kappa\le\sec_N\le-1$.
Use the two-time blocks of Theorem~\ref{mixed}. With no arguments,
all blocks are at $(s,t)=(0,0)$. Work in parallel frames and put
\[
   T=BC^{-1},\qquad H=C^{-*}C^{-1},\qquad
   E=\int_{SM}\operatorname{tr}(T^2)\,d\mu_M .
\]
The Hilbert--Schmidt distance to the linear isometries is denoted by $e$.

\begin{theorem}\label{threetime}
There is a constant depending only on $d,\kappa$ such that
\[
 \int_{SM}\big(\|H-I\|_{\rm op}+e(C^{-1})^2\big)\,d\mu_M
                      \le C(d,\kappa) E^{1/3}.
\]
In particular, for every fixed $\delta>0$ the measure of points with
$\|C\|_{\rm op}\ge1+\delta$ is at most $C(d,\kappa,\delta)E^{1/3}$.
\end{theorem}

\begin{proof}
Fix $v$ and hold the target time fixed at zero. Define
$S(s)=B(s,0)C(s,0)^{-1}$. Its derivative is
$C(s,0)^{-*}C(s,0)^{-1}>0$. For $r>0$ put
\[
        P=(S(0)-S(-r))/r,\qquad Q=(S(r)-S(0))/r .
\]
We claim the pointwise estimate
\[
                    H\ \ge\ 2(P^{-1}+Q^{-1})^{-1}.
\]
Indeed for either $\sigma=\pm r$ the source matrix Jacobi field
\[
 Y_\sigma(s)=C(s,0)^*(S(s)-S(\sigma))
            = B(s,0)^*-C(s,0)^* S(\sigma)
\]
vanishes at $\sigma$. Both adjoint blocks satisfy the Jacobi equation
along the reversed source geodesic by the right multiplication rule
for the two-time differential. At zero the shape operator is
\[
 Y_\sigma'(0)Y_\sigma(0)^{-1}
 =D^* C^{-*}+C^{-1}(S(0)-S(\sigma))^{-1}C^{-*}.
\]
For $\sigma=-r$ this operator is at least $I/r$, and for $\sigma=r$
it is at most $-I/r$. This follows by applying convexity of the norm
to each column combination with prescribed value at zero, using
nonpositive source curvature. Subtraction gives
$C^{-1}(P^{-1}+Q^{-1})C^{-*}\ge2I$.
Conjugate by $C$ and invert to prove the claim.

For $0<r\le1$ let
$M_v=\max_{s\in\{-r,0,r\}}\|T(\phi_{-s}v)\|_{\rm op}$.
The two-time matrix at $(s,0)$ is the differential of
$\psi_s h$ at $\phi_{-s}v$. Thus $S(s)$ is obtained from
$T(\phi_{-s}v)$ by target evolution for time $s$, with derivative
$I-T_t K_N T_t$ at time $t$ along that target orbit.
The slope bound gives $\|T_t\|_{\rm op}\le1$ at every time. Hence
on this interval $\|T_t\|_{\rm op}\le M_v+(1+\kappa)r$, and
\[
 \|S(\pm r)\mp rI\|_{\rm op}
       \le M_v+\kappa r(M_v+(1+\kappa)r)^2.
\]
Both $P$ and $Q$ are therefore at least
$(1-C_\kappa(M_v/r+r^2))I$. Their harmonic mean has the same
lower bound, trivially so if the scalar is nonpositive.

Consequently the integral of $\operatorname{tr}((I-H)_+)$, the sum
of the positive eigenvalues of $I-H$, is at most
$C_{d,\kappa}(\sqrt E/r+r^2)$ by flow invariance and Cauchy--Schwarz.
The trace identity
\[
            \int\operatorname{tr}(I-H)\,d\mu_M
             =\int\operatorname{tr}(T^* K_N T)\,d\mu_M\ge0
\]
bounds the integral of the negative part by that of the positive part.
Thus the integral of the sum of absolute eigenvalues is bounded by
twice the preceding estimate. This sum controls both terms of the
theorem since $(\sqrt z-1)^2\le |z-1|$ for $z\ge0$.
Take $r=\min(1,E^{1/6})$ for $E>0$, using $E\le d$.
For $E=0$ let $r$ tend to zero.
The final measure bound follows since the specified points satisfy
$\lambda_{\min}(H)\le(1+\delta)^{-2}$.
\end{proof}

This estimate bounds the measure of the large-derivative set.
It gives no first moment of $C$ on that set.

\section{Pointed limits of the two covers and flows}
Assume common bounds $-k^2\le\sec\le-1$, $k\ge1$. Take any sequence
of the marked pairs and choose arbitrary $x_j\in X_j$ on the source
covers. Use as $y_j\in Y_j$ any corresponding foot over $x_j$.

\begin{lemma}\label{pointedcovers}
After passage to a subsequence, both pointed covers converge on
bounded sets to proper $\operatorname{CAT}(-1)$ spaces with $C^2$
atlases and $C^1$ Riemannian metrics. In local harmonic charts the
metrics converge in $C^1$ and the changes of coordinates in $C^2$ on
compact subsets. In countably many such charts covering the limits
the curvature components converge weak star in $L^\infty$ on smaller
boxes. On bounded time intervals the geodesic flows and their inverses
are uniformly locally bi-Lipschitz and converge locally uniformly.
The lifted normalized conjugacies and their inverses converge locally
uniformly to mutually inverse homeomorphisms of the limit unit tangent
bundles intertwining these flows.
\end{lemma}

\begin{proof}
\emph{Charts.} Apply Benoist and Hulin
\cite[Lemma 5.2, Proposition 5.14 and its proof, (5.7)--(5.8),
(5.26)--(5.28)]{BHlimits} after multiplying distances by $k$,
then return to the original units. The scaled spaces are complete
simply connected with curvature between $-1$ and $-1/k^2$.
Their proof extracts the harmonic charts simultaneously on a
countable net of the pointed limit. The uniform $C^{2,\alpha}$
transition bounds allow $C^2$ convergence after further extraction.
Restriction to smaller boxes and diagonal extraction also give the
asserted weak star convergence by the curvature bounds. We require
no pointwise convergence of curvature.

Here are details of the local regularity estimate underlying that
construction. In a small ball about a point choose as coordinates
the distances, minus one, to points one unit away in orthonormal
directions. Their gradients at the centre form an orthonormal basis.
Hessian comparison bounds their Hessians uniformly on the half unit
ball. On a sufficiently small concentric ball their differentials
therefore stay close to the central basis after radial transport.
They give a chart with uniformly bounded differential and inverse
on a smaller ball. Indeed along any joining segment in the ball the
gradients vary by at most a constant times its length in parallel
frames, giving a lower Lipschitz bound by integration. The image
contains a fixed Euclidean ball by this bound and openness.
The metric is uniformly elliptic and Lipschitz in these coordinates
by the Hessian bounds on the coordinate functions.

On a small Euclidean subball of radius $r$ centred at zero replace
the coordinates by their harmonic extensions from its boundary.
After scaling the domain and coordinate values by $1/r$ the operator
has principal coefficients $I+O(r)$ and bounded first order
coefficients of size $O(r)$. For fixed $p>2n$ the zero boundary
$W^{2,p}$ estimate for the Euclidean Laplacian and absorption give
$W^{2,p}$ distance $O(r)$ of these extensions from the identity
on the unit ball. Hence they are uniformly bi-Lipschitz for small
fixed $r$. For harmonic components $u_i$ the Bochner formula gives
\[
 \tfrac12\Delta_g\langle\nabla u_i,\nabla u_l\rangle
  =\langle\nabla^2u_i,\nabla^2u_l\rangle+
                         \operatorname{Ric}(\nabla u_i,\nabla u_l).
\]
The right side is bounded in $L^{p/2}$. The interior $W^{2,p/2}$
estimate in the distance chart gives uniform $C^{1,\alpha}$ control
of these inner products for $0<\alpha<1-2n/p$. These are the inverse
metric entries in harmonic coordinates, and the inverse coordinate
change has uniform $C^{1,\alpha}$ bounds. On overlaps the transition
maps now have uniform interior $C^{2,\alpha}$ bounds by the harmonic
equation. These estimates use no derivatives of curvature.

Give each pair of covers the compatible orientations for which
$\det C>0$, choosing chart signs accordingly. Orthonormalizing the
coordinate frames gives locally $C^1$ convergent frames. On smaller
direction patches one can likewise complete the velocity to an
oriented orthonormal frame by projecting fixed frame vectors and
orthonormalizing. This identifies the sphere coordinates in all
these charts. The local Sasaki norms are uniformly equivalent to
the coordinate norms by metric and connection bounds.

\emph{Flows.} In parallel frames a unit speed geodesic variation
has data $(J,J')$ with $|J''|\le k^2|J|$. Gronwall in either
time direction bounds the differential of the flow and its inverse
by $\exp((1+k^2)|t|)$ in Sasaki norm. The time derivative has norm
one. Bounded base sets travel within bounded base sets for bounded
times. Thus compactness in the charts gives locally uniform
subsequential limits, simultaneously on every finite interval,
with the composition and inverse identities and local bi-Lipschitz
bounds intact. The geodesic vector fields converge uniformly on
smaller charts by $C^1$ metric convergence. The limiting paths
therefore solve the limiting equation. For uniqueness compare any
solution $z(t)$ in a chart with the smooth flows $\Phi_j$ by
differentiating $\Phi_j^{-t}(z(t))$ on a short interval in the
common coordinates. Its speed is bounded by the uniform inverse
differential bound in coordinates times the uniform difference
of the vector fields, hence tends to zero. Subdivision gives
uniqueness throughout. The projected limit paths minimize on every
finite segment by distance convergence. Conversely every segment
is obtained by taking limits of joining segments, using compactness
of initial directions and uniqueness of segments in the limit.
In particular all directions give complete lines. The exponential
maps on bounded tangent balls converge locally uniformly and retain
the lower distance bound $d(\exp_x a,\exp_x b)\ge |a-b|$.

\emph{Conjugacies.} Corresponding feet distort distances by at most
$2\operatorname{arcosh}2$, by using the geodesic joining the source
points and the two fibre diameters. To see equicontinuity even when
the input bases differ, take unit vectors $(x,v),(x',v')$ at
Sasaki distance $0<\delta<1$. Write $(p,w),(p',w')$ for their
images. At times $\pm R$ with $R=\log(1/\delta)/(1+k^2)$ the two
source feet are within a bounded distance by the flow estimate.
The target feet are therefore within bounded distance there and
at zero. At $p$, the directions to the two ends of the second
image line differ from the respective $\pm w$ by $O(e^{-R})$.
Indeed moving the initial point of the corresponding rays to $p$
costs at most $d(p,p')$ at time $R$ by convexity, and one applies
hyperbolic hinge comparison.

Pair each of these ends with the opposite end of the first line
in the estimate of Lemma~\ref{chainangular}, using common source
base $x$ and target pole $p$. The first line has zero displacement.
Switching the source base for the other end to $x'$ costs at most
$\delta$ by the source Busemann cocycle. Thus both displacements
of the second line at $p$ are at most $O(e^{-2R}+\delta)$.
By \eqref{eq:footdist}, $d(p,p')=O(e^{-R}+\sqrt\delta)$.
The horosphere Hessian bound $k$ then gives the same modulus for
the velocities compared by parallel transport. This argument works
also for the inverse conjugacies. Local uniform convergence on
bounded sets follows after diagonal extraction, and the inverse
and flow identities pass to the limits.
\end{proof}

\section{A local product of two volume differences}

In this argument work on the lifted graph. Use common sectional
curvature bounds $[-\kappa,-1]$ in dimension $n=d+1$, $d\ge3$.
Use the two horizontal positions $x,p$ and the two unit vectors
$v,w$. Write $A,B,D,C,T$ as before, $Z=C^{-1}D$ and $J=|\det C|$.
In these mixed charts and the compactness arguments that follow
we use smoothness of the conjugacies \cite[Theorem 1.1]{WPSmooth}.
We record how small mean slope controls the whole matrix in
ordinary source measure.

\begin{lemma}\label{ordinarymat}
On a sequence with $\int|T|^2\,d\mu_M\to0$, the differentials of
$h$ approach block rotations in source probability. This means that
$|B|+|D|+|A-C|+e(C)$ tends to zero in probability, where $e$ measures
distance to a linear isometry. Moreover $|C^{-1}|$ and $|Z|$
are uniformly bounded.
\end{lemma}
\begin{proof}
The inverse bound is in the proof of Theorem~\ref{angularmass}.
We bound $Z$ by its Riccati equation. In parallel frames along
the simultaneous flow, denoted here by $X$, one has
\[
 XZ=C^{-1}K_N C^{-*}-K_M+Z^2,\qquad
 X(C^{-1})=ZC^{-1}-C^{-1}K_N T .
\]
These follow from $XD=K_N A-C K_M$, $XC=K_N B-D$ and
$A-BZ=C^{-*}$. For any parallel unit input $a$ the scalar
$z=\langle Za,a\rangle$ satisfies $z'\ge z^2-\kappa$.
Existence for all times gives $|z|\le\sqrt\kappa$ by scalar comparison
forward and backward. Hence $XZ$ is also uniformly bounded.

Write $P=C^{-1}C^{-*}$. The three-time estimate of Theorem~\ref{threetime} gives
$\int|P-I|\to0$ since $P$ has the same eigenvalues as $C^{-*}C^{-1}$.
Now $XP=ZP+PZ+O(|T|)$. Taking the trace against $Z$ and integrating
by parts yields
\[
 2\int\operatorname{tr}(Z^2P)=-\int\operatorname{tr}((XZ)(P-I))+o(1).
\]
Thus $\int |Z|^2\to0$. On sets with $P$ close to the identity,
$C$ is uniformly bounded and close to a linear isometry.
Use $B=TC$, $D=CZ$ and $A=C^{-*}+BZ$ to conclude.
\end{proof}

On the oriented covers let $\omega_X,\omega_Y$ be the base volume
forms, and $V_X,V_Y$ the vertical round area forms in covariant
splittings. Use the same notation for all pullbacks to the graph.
Choose orientations so that $\det C>0$. This also gives
$\det A>0$: both stay nonzero through all shifts by the inverse
block formula. At sufficiently large positive shifts the two slopes
$B_t C_t^{-1}$ and $B_t^{-1}A_t$ are positive definite by the
crossing signs for the forward and inverse conjugacies.
With $\lambda=\omega_X\wedge V_X$ the unnormalized base times
angular volume, put
\[
   \alpha=\omega_X-\omega_Y,\qquad \beta=V_Y-V_X .
\]
Expansion in the covariant splittings gives exactly
\[
 \alpha\wedge\beta=(J+|\det A|-2)\lambda .
\]
Indeed $\omega_X\wedge V_Y=J\lambda$,
$\omega_Y\wedge V_X=|\det A|\lambda$ and
$\omega_Y\wedge V_Y=\lambda$ by strict contact preservation.

Take smooth mixed parameterizations of graphs over a fixed Euclidean
ball in dimension $k=2n-1$, with uniformly bounded derivatives into
both unit tangent bundles in the Sasaki metrics. Require $J\lambda$
to have density between fixed positive constants in these parameters.
Orient them positively. Such estimates, rather than derivatives of
the mixed metrics, are all that enter the following lemma. We have
\[
             d\alpha=0,\qquad |\alpha|+|\beta|+|d\beta|\le C .
\]
The last bound follows from the structure equation for vertical
area, which uses only curvature and the orthonormal coframe. The
constants may depend on the stated chart bounds.

\begin{lemma}\label{openpatch}
Suppose the parameterized graphs satisfy the following properties.
On $\{J\le4\}$ the distance to block rotations in
Lemma~\ref{ordinarymat} tends to zero in parameter measure.
Also $\mathbf1_{\{J>4\}}$ converges weak star to the indicator of
a measurable set $E$, and the complement has positive measure.
Then there is an open subball on which the measure of $\{J>4\}$
tends to zero.
\end{lemma}
\begin{proof}
At a block rotation both forms vanish. On $\{J\le4\}$ all blocks
are bounded by the estimate for $C$ in Theorem~\ref{angularmass}
and Lemma~\ref{ordinarymat}. Hence the integrals of $|\alpha|+|\beta|$
there tend to zero. On $\{J>4\}$ the product has density bounded
below by a positive constant since $J-2\ge J/2$.

Fix a ball $B_r$ compactly contained in the parameter domain. For
$\delta=\operatorname{avg}_{B_r}|\alpha|$ there is a primitive $a$ of $\alpha$
with $\|a\|_\infty\le C r\delta^{1/k}$ on that ball. Here
$\operatorname{avg}$ denotes the Euclidean average. Indeed average the usual
straight-line homotopy from all poles in the concentric half ball
with a smooth probability density at most $Cr^{-k}$. At $z$ the
integrand from pole $p$ is bounded after time integration by
$\int_0^1 |z-p|\,|\alpha(p+t(z-p))|\,dt$.
Changing variables to $u=p+t(z-p)$ and using
$|z-u|\le 2r(1-t)$ bounds the average by
$C\int_{B_r}|z-u|^{1-k}|\alpha(u)|\,du$.
Split at $|z-u|=r\delta^{1/k}$ and use the uniform supremum
bound inside and the integral bound outside. For $\delta=0$ take
the zero primitive.

Let $\theta_r=|E\cap B_r|/|B_r|$. Use a smooth cutoff supported
in $B_r$, between zero and one, equal to one on $B_{r/2}$ and
with derivative bounded by $C/r$. Integrate $\alpha\wedge\beta$
against it and integrate by parts using $a$. After division by
$|B_r|$, the absolute upper bound is
$C\delta^{1/k}(\operatorname{avg}_{B_r}|\beta|+r)$.
The possibly negative part on $\{J\le4\}$ tends to zero.
Passing to the limit gives, for every such ball,
\[
               \theta_{r/2}\le C\theta_r^{1/k}(\theta_r+r).
\]
Take a density point of the complement and a small ball there.
All half-radius balls centered in its concentric quarter have
fraction at most $2^k$ times the original fraction. Choose the
initial radius and fraction so small that on each of these balls
the coefficient $C\theta^{1/k}$ is at most $1/4$ and the radius
is below the same small threshold for $\theta$. Iterating at each
centre then keeps the fractions below threshold and makes them
tend to zero. By differentiation of measures the quarter ball
meets $E$ in measure zero. Weak star convergence proves the claim.
\end{proof}

\section{Localizing the matrix estimates on lifted balls}

For a lifted source point $o$ write $B_R=B_X(o,R)$ and
$SB_R=\pi^{-1}(B_R)\subset SX$. Here $d\Lambda=dx\,dv$ uses
Riemannian base volume and round angular probability. In particular
we do not divide by the volume of the ball or of the quotient.
Use operator norms.

\begin{lemma}\label{liftlocal}
Choose lifted source points for any sequence of marked pairs with
common curvature bounds $[-\kappa,-1]$. We assume no global smallness.
Suppose
for each fixed $R<\infty$ that
\[
                  \int_{SB_R}\|T\|_{\rm op}^2\,d\Lambda\longrightarrow0 .
\]
Then on every such ball
\[
       \int_{SB_R}(\|C^{-1}C^{-*}-I\|_{\rm op}
                          +\|Z\|_{\rm op}^2)\,d\Lambda\longrightarrow0 ,
\]
and $dh$ approaches the block rotations in $\Lambda$-measure.
\end{lemma}
\begin{proof}
Suppress the sequence index. The volume of every fixed enlarged
ball is uniformly bounded by comparison. Put $H=C^{-*}C^{-1}$ and
$P=C^{-1}C^{-*}$, with the same eigenvalues. At any fixed $0<r\le1$
the pointwise three-time estimate in the proof of Theorem~\ref{threetime} gives
\[
 \int_{SB_R}\operatorname{tr}\big((I-H)_+\big)\,d\Lambda
 \le C_{d,\kappa}\left(r^2\operatorname{vol}(B_R)
       +\frac{3}{r}\int_{SB_{R+1}}\|T\|_{\rm op}\,d\Lambda\right).
\]
Indeed the three flow times $0,\pm r$ send $SB_R$ into $SB_{R+1}$
and preserve lifted Liouville measure. First take the upper limit
along the sequence, using Cauchy--Schwarz, then let $r$ decrease
to zero. Thus the positive part tends to zero on every fixed ball.

Choose $0\le\chi\le1$ equal to one on $B_R$ and supported in
$B_{R+1}$ with $|\nabla\chi|\le C$, using a smooth function of
distance constant near the centre. Pull it back to $SX$.
Write $X$ for geodesic differentiation in parallel frames.
Integrating $XT=I-H-TK_NT$ against the cutoff gives
\[
 \int\chi\operatorname{tr}(I-H)\,d\Lambda
 =\int\chi\operatorname{tr}(TK_NT)\,d\Lambda
                  -\int(X\chi)\operatorname{tr}T\,d\Lambda=o(1).
\]
The positive part estimate on $B_{R+1}$ now controls the negative
part on $B_R$. Hence both $H-I$ and $P-I$ tend to zero in local $L^1$.

Finally $XP=ZP+PZ+O_{d,\kappa}(\|T\|_{\rm op})$ and $Z,XZ$ are
uniformly bounded as in Lemma~\ref{ordinarymat}. Tracing against
$\chi Z$ and integrating by parts gives
\[
 2\int\chi\operatorname{tr}(Z^2P)\,d\Lambda
    =-\int\operatorname{tr}\big(((X\chi)Z+\chi XZ)(P-I)\big)\,d\Lambda
         +o(1)=o(1).
\]
Both integrations by parts have compact support. Replacing $P$ by
$I$ on the left costs $o(1)$, proving the claim about $Z$. Away
from a set of vanishing measure, $C$ is bounded and approaches
a linear isometry in measure. The relations $B=TC$, $D=CZ$ and
$A=C^{-*}+BZ$ prove the last assertion.
\end{proof}

\section{Averaging on a measurable part of a chart}

Let $z=(s,x)$ run over a bounded open space-time box and $w$ over
a bounded parameter box $W$ with Lebesgue measure. For the Fourier
argument of velocity averaging compare Golse, Lions, Perthame and
Sentis \cite[Theorem 1]{GLPS}. We give the argument because the nonconcentration
condition here is imposed only on a measurable set.

\begin{lemma}\label{locavg}
Suppose $V_j(z,w)$ tend uniformly to a continuous velocity $V$ on
the closed boxes. Let $q_j,h_j$ be uniformly bounded functions with
\[
           \partial_s q_j+\operatorname{div}_x(V_jq_j)=h_j
\]
in distributions. Let $E$ be measurable with
$\|\mathbf1_{E^c}q_j\|_2\to0$. For almost every $z$ suppose
\[
 |\{w\in E_z:\tau+\xi\cdot V(z,w)=0\}|=0
       \quad\text{for every }(\tau,\xi)\in S^n,\qquad
 E_z=\{w:(z,w)\in E\}.
\]
Then $\int_W q_j(z,w)\,dw$ is precompact in local $L^2(dz)$.
\end{lemma}
\begin{proof}
The supremum over unit frequencies of the measure in $E_z$ of
$|\tau+\xi\cdot V(z,w)|<\delta$ tends to zero for almost every
$z$ as $\delta\downarrow0$. Otherwise take a converging subsequence
of frequencies and apply dominated convergence off the limiting zero
set. The supremum is measurable by using a countable dense set of
frequencies and lower semicontinuity for the open strips.
Given $b>0$ choose $\delta>0$ and a compact set $K$ missing measure
less than $b$ where this supremum is at most $b$. Also require that
$z\mapsto\mathbf1_{E_z}$ be continuous into $L^1(W)$ on $K$, by Lusin.

Split a fixed smooth compactly supported cutoff by a smooth partition
on a mesh of diameter $r$, with pieces $\chi_i$ supported on boxes
of bounded overlap. Discard boxes missing $K$. In every remaining
box fix $z_i\in K$ there and replace $\chi_iq_j$ by
$u_{ij}=\chi_iq_j\mathbf1_{E_{z_i}}(w)$. The squared $L^2$ error of
the summed averages is $O(b)+o_{r\to0}(1)+o_{j\to\infty}(1)$.
Indeed outside $K$ use boundedness, on $K$ use uniform continuity
of the indicators in $L^1(W)$, and off $E$ use the support hypothesis.

Freeze $V_i^0(w)=V(z_i,w)$ and take the space-time Fourier transform.
With $\zeta=(\tau,\xi)$ the transformed equation is
\[
 \mathrm i(\tau+\xi\cdot V_i^0)\widehat u_{ij}
   = \widehat g_{ij}+\mathrm i\xi\cdot\widehat e_{ij},
 \qquad e_{ij}=(V_i^0-V_j)u_{ij}.
\]
Here $g_{ij}=\mathbf1_{E_{z_i}}(\chi_i h_j+
 q_j(\partial_s+V_j\cdot\nabla_x)\chi_i)$ is bounded in $L^2$
for fixed mesh. There is no $w$ derivative. Split the velocity
integral at each nonzero frequency into the strip
$|\tau+\xi\cdot V_i^0|<\delta|\zeta|$ and its complement.
Use Cauchy--Schwarz with measure at most $b$ on the strip within
$E_{z_i}$, and divide by the symbol on the complement.
Plancherel bounds the squared $L^2$ tail above frequency $R$ of
$\int_W u_{ij}\,dw$ by
\[
 C\left(b\|u_{ij}\|_2^2+\delta^{-2}\|e_{ij}\|_2^2+
             \delta^{-2}R^{-2}\|g_{ij}\|_2^2\right).
\]
Choose $r$ small and then $j$ large to ensure
$\|e_{ij}\|_2\le\delta\sqrt b\,\|u_{ij}\|_2$.
For each box approximate its average by its frequency truncation
multiplied back by the indicator of that box in physical space.
This cannot increase the error and restores bounded overlap.
The truncated families are precompact on each box for fixed $R$.
The squared errors sum to $O(b)+o_{R\to\infty}(1)$ for fixed mesh.
Finite initial indices are immaterial. Taking $b$ arbitrarily small
proves the assertion.
\end{proof}

\begin{lemma}\label{fanprimitive}
Let $x_j(s,y,w)$ be paths starting at $y$ with Eulerian velocities
$V_j$ as in Lemma~\ref{locavg}. Suppose
$(s,y,w)\mapsto(s,x_j(s,y,w),w)$ are uniformly bi-Lipschitz onto
their images and converge uniformly to the corresponding map for
$x_\infty$. Let $A$ be a compact set of initial parameters $(y,w)$
whose trajectories for $0\le s\le t$ stay in interior spatial and
parameter charts. Assume the nonconcentration hypothesis of
Lemma~\ref{locavg} on the image $E$ of $[0,t]\times A$ by the limit.
If $f_j(x)$ are uniformly bounded and tend weak star to zero in
$L^\infty$, then
\[
 \int_A\sup_{0\le r\le t}\left|\int_0^r
            f_j(x_j(s,y,w))\,ds\right|^2dy\,dw\longrightarrow0 .
\]
\end{lemma}
\begin{proof}
Write $U_j(r,y,w)$ for the primitive. Push forward
$\mathbf1_A\,dy\,dw$ and $U_j(s,\cdot)\mathbf1_A\,dy\,dw$
by $(y,w)\mapsto(x_j(s,y,w),w)$ at each time. The densities
$\rho_j,q_j$ are uniformly bounded by the bi-Lipschitz assumption.
Testing along paths yields
\[
     \partial_s q_j+\operatorname{div}_x(V_jq_j)=\rho_j f_j .
\]
The supports lie in shrinking neighbourhoods of the compact set
$E$, so the squared mass off $E$ tends to zero. The preceding lemma
gives precompactness of $\int q_j\,dw$ in $L^2$, up to the time
endpoints by boundedness. For every $r\in[0,t]$,
\[
 \int_A |U_j(r,y,w)|^2dy\,dw
   =2\int_0^r\int f_j(x)\left(\int_W q_j(s,x,w)\,dw\right)dx\,ds
   \longrightarrow0 .
\]
This is weak star convergence against a precompact family of tests.
A finite time net and uniform Lipschitz continuity in $r$ prove
the claim. Continuous factors along the paths converging uniformly
to a continuous limit may multiply the integrands by approximation
by functions constant on short time intervals.
\end{proof}

\section{Convergence of tangent planes by row replacement}

On both covers use the stable and unstable graph operators $-S,U$
with $I\le S,U\le k I$. Put
\[
                  H=(S+U)/2,\qquad \Theta=(U-S)/2
\]
on each normal space. For a transverse pair $(a,l)$ the form
\[
       \mathcal Q(a,l)=|H^{-1/2}(l-\Theta a)|^2-|H^{1/2}a|^2
\]
is preserved by the differential of the time conjugacy, using the
respective operators on each side. In fact write
$(a,l)=(p,-Sp)+(q,Uq)$. The expression equals
$-4\langle Hp,q\rangle$, which is minus twice the symplectic
pairing of the stable and unstable components in that order.

Consider graph parametrizations $\Gamma_j=(f_j,g_j)$ in local
bundle coordinates, where $g_j=h_j f_j$. We use parameters on a
fixed connected box of dimension $m_0=2d+1$, consisting of a fixed
coordinate projection of the graph, so $\Pi D\Gamma_j=I$.
Assume $\Gamma_j$ uniformly Lipschitz, converging uniformly to
$\Gamma=(f,g)$, with the metrics converging in $C^1$ on these
coordinate charts. Use continuous orthonormal normal frames chosen
locally with uniform convergence. The coordinate expressions for
a graph tangent consist of a common longitudinal component $\lambda$,
and the source and target transverse pairs $(a,l)$ and $(b,z)$,
where $l,z$ are covariant velocity variations.

\begin{lemma}\label{rows}
On any measurable subset $E$ of the box where all four graph
operators, evaluated at $f_j,g_j$, converge in measure, one has
$D\Gamma_j\to D\Gamma$ in measure.
\end{lemma}
\begin{proof}
At each point of the parameter box form two square matrices acting on
parameter velocities by
\[
 \begin{split}
 L_j&=(\lambda,\ H_X^{1/2}a,\ H_Y^{-1/2}(z-\Theta_Y b)),\\
 R_j&=(\lambda,\ H_Y^{1/2}b,\ H_X^{-1/2}(l-\Theta_X a)).
 \end{split}
\]
Both are uniformly bounded. Their norms on each vector are equal
by preservation of $\mathcal Q$. Together they recover the full
graph tangent with uniformly bounded linear inverse on the common
longitudinal subspace, since each of $a,b,l,z$ can be read off in
turn and the bundle frames are uniformly controlled. The parameter
projection recovers the input vector. Thus both matrices have least
singular value bounded below uniformly. In particular
$O_j=R_j L_j^{-1}$ is orthogonal. The two determinant signs are
constant on the connected box by continuity. After passing to a
subsequence assume the signs fixed in $j$.

On $E$ let $L,R$ be formed with the limiting coefficients and
$D\Gamma$. We have weak star convergence in $L^\infty(E)$ of
\[
     \det L_j,\quad \det R_j,\quad R_j\operatorname{adj}L_j
       \quad\text{to}\quad
     \det L,\quad \det R,\quad R\operatorname{adj} L .
\]
Indeed each entry in the third array is a determinant with one row
replaced. All these expressions are linear combinations of maximal
minors of $D\Gamma_j$, by multilinearity in the rows. The coefficients
are bounded and converge in measure on $E$, including the connection
coefficients of the covariant variations. The minors converge weak
star on the box by weak continuity of minors for uniformly Lipschitz
maps. This follows inductively by writing a wedge of differentials
as the exterior derivative of its first component times the remaining
wedge, and using uniform convergence of that component. One can
therefore test against $L^1$ functions supported on $E$.

In particular $|\det L|$ is bounded below and
$\det R=(\det O_j)\det L$. With $O=RL^{-1}$ the last convergence
says $|\det L_j|O_j$ converges weak star to $|\det L|O$.
Since $O_j$ are orthogonal, testing on pairs of unit vectors in a
countable dense set gives $\|O\|_{\rm op}\le1$ almost everywhere
on $E$. Also $|\det O|=1$, hence $O$ is orthogonal. Expanding the
square now gives
\[
          \int_E|\det L_j|\,\|O_j-O\|_{\rm HS}^2\longrightarrow0 .
\]
This proves convergence in measure of $O_j$.

For clarity, let $D_j^0$ denote the linear reconstruction of the
ambient graph tangent from the two arrays above, with the common
longitudinal component taken from the first one. It depends only
on the frames, connections, and four graph operators. It converges
in measure on $E$ to a bounded $D^0$. Set $B_j^0 u=D_j^0(u,O_j u)$.
Then $D\Gamma_j=B_j^0 L_j$ and $\Pi B_j^0=L_j^{-1}$.
Since $B_j^0$ converges in measure and $L_j$ are uniformly bounded,
inversion shows that $L_j$ converges in measure as well. Thus
$D\Gamma_j$ converges in measure, necessarily to its weak star
limit. The conclusion for the full sequence follows by applying
the argument to every subsequence.
\end{proof}

\section{Mixed charts and convergence where the projection has full rank}

Use the common bounds $-k^2\le\sec\le-1$ and the pointed coordinate
convergence of the two covers on bounded sets. We use $C^1$ convergence
of the metrics in these coordinates, bounded curvature components
and local uniform bi-Lipschitz bounds on the geodesic flows for bounded
times. After subsequences the flows and inverses converge locally
uniformly on bounded time intervals and the curvature components
converge weak star in each of a countable collection of spatial
charts. We do not identify the limiting curvature components by
differentiating a limit metric.

\paragraph{Construction of the mixed charts.}
Write $(x,v,p,w)$ for a graph point with $h_j(x,v)=(p,w)$.
In covariant splittings, a tangent vector has components
$(\lambda v+a,l,\lambda w+b,z)$ with $a,l$ normal to $v$ and
$b,z$ normal to $w$. We have
\[
              b=C^{-*}a+Tz,\qquad l=C^{-1}z-Za .
\]
Thus its full norm is bounded by a uniform constant times
$|\lambda v+a|+|z|$, using Lemma~\ref{ordinarymat} and the slope
bound. Exchanging source and target gives the same estimate with
$|\lambda w+b|+|l|$. Take a local orthonormal frame near the target
foot whose connection is small. Such frames on a uniform smaller
chart follow by orthonormalizing a coordinate frame, then rotating
by the exponential of a linear skew matrix field canceling the
connection at the central point. The uniform modulus of continuity
of the connection follows from $C^1$ convergence of the metrics.
The frames can be chosen convergent in $C^1$ by this construction.
Write $\omega$ for ordinary sphere coordinates of $w$ in this frame.
Replacing $z$ in the estimate by $d\omega$ costs at most a constant
times the connection norm times $|\lambda w+b|$ in addition to a
uniform coordinate factor. Absorb this term. Thus projection to
$(x,\omega)$ is a local diffeomorphism on the graph with both
derivative and inverse derivative uniformly bounded in the induced
Sasaki product metric. Projection to $(p,\nu)$, using source
coordinates $\nu$ for $v$ in a similar frame, has the same property.

There are uniform parameter balls about each chosen graph point.
Indeed lift radial paths in a small ball from its projected centre.
The inverse derivative bound keeps the lifts in the interior of
the bundle charts. They continue by compactness on closed smaller
charts for each fixed $j$, since the graph is closed. Path lifting
for this local diffeomorphism gives a smooth inverse branch on the
ball, by local inversion along each path. It contains every graph
point joined to the centre by a path of sufficiently small intrinsic
length, by uniqueness of lifting of the projected path in that ball.
The resulting parametrizations are uniformly bi-Lipschitz into the
ambient coordinate product by the derivative bound and the fixed
coordinate projection recovering the parameters.

With $\lambda_X$ the source Liouville volume, the density of
$J\lambda_X$ in $(x,\omega)$ is bounded above and below uniformly.
Indeed the intrinsic mixed form $\omega_X\wedge V_Y$ of
Lemma~\ref{openpatch} and its preceding calculation equals
$J\lambda_X$ with the chosen orientations. Its density is the
Jacobian of the covariant projection to $(\lambda v+a,z)$, which
has both norm and inverse norm controlled on the parameter vectors.
Equivalently the angular derivative at fixed $x$ in frame coordinates
is $C$ followed by an invertible factor uniformly close to the
identity before passing to the sphere coordinates, since $B=TC$.

\begin{theorem}\label{regularprojection}
On a fixed smaller mixed chart let $\Gamma_j=(f_j,g_j)$ be these
graph parametrizations and assume they converge uniformly to
$\Gamma=(f,g)$. On the measurable set
\[
                 D_0=\{|\det Df|>0\}
\]
one has $D\Gamma_j\to D\Gamma$ in measure after the above extractions.
Here $f$ is the projection to the source unit tangent bundle.
The set can equivalently be defined using $g$ up to null sets.
\end{theorem}

\begin{proof}
The coordinate volume densities of the two unit tangent bundles
converge uniformly and are positive. The pullbacks of their Liouville
forms agree by strict contact preservation. By weak continuity of
minors the equality passes to $f,g$, which proves the last assertion.
We show convergence of the graph operators for the source. The
target proof interchanges the roles.

\emph{Reparametrizing at later times.}
For any fixed finite time interval transport the charts by the two
geodesic flows. At any one time $s_0$ the resulting map into the
product parametrizes a piece of the same graph by conjugacy. Its
derivative still has uniform upper and lower bounds, now depending
on the time interval. Project this transported graph onto mixed
coordinates $(y,\omega)$ of the preceding construction, with $y$
the new source foot. On sufficiently small parameter neighbourhoods
these changes of coordinates are uniformly bi-Lipschitz. To see
this explicitly, a smooth map of equal-dimensional Euclidean balls
with derivative and inverse derivative bounded by $K$ has a local
inverse on a ball of radius $r/(2K)$ about the image of the centre
of a ball of radius $r$. Lift radial paths as above. On the
concentric domain ball of radius $r/(4K^2)$ the inverse recovers
every point, by lifting the images of the straight segments from
the centre. Shrinking once more gives common interior coordinate
boxes for the uniformly converging changes and their inverses.
The limit changes are bi-Lipschitz as well.

For small time $s$ relative to $s_0$ follow the source ray from
$(y,v_j(y,\omega))$, writing $x_j(s,y,\omega)$ for its foot.
Holding $\omega$ fixed, $D_y x_j$ is uniformly close to the identity
for small $|s|$ in the same spatial coordinates. Indeed its Jacobi
fields have prescribed initial value and uniformly bounded initial
covariant derivative by the mixed chart bounds. The Jacobi integral
equation gives the estimate in parallel frames, and the connection
bound changes parallel components by $O(|s|)$. Thus on smaller
convex boxes
\[
             (s,y,\omega)\longmapsto(s,x_j(s,y,\omega),\omega)
\]
is uniformly bi-Lipschitz. The velocities expressed in these moving
base coordinates converge uniformly on smaller common boxes by
convergence of flows and inverse changes of variables. All the
preceding constructions can be made near each point of a compact
parameter and time set, using finitely many such neighbourhoods.
More explicitly, one can cover the compact initial parameter set by
finitely many smaller sets and, on each, subdivide the time interval
into finitely many short steps using charts at the starting times.
The sizes can be chosen uniformly on the compact domain by the
chart bounds for that time interval. Negative times work in the same way.

\emph{The full rank condition.}
For fixed $s$ the limit map in the new variables
\[
            (x,\omega)\longmapsto (x,V(s,x,\omega))
\]
to the source sphere bundle is the original $f$ precomposed by the
inverse parameter changes just described and postcomposed by the
limit source flow at $s_0+s$. Here $V$ is the limiting velocity in
spatial coordinates. Thus on the transported part of $D_0$ the
map has full rank almost everywhere. Indeed precomposition by a
bi-Lipschitz change preserves full rank almost everywhere. For
postcomposition the same follows by the area formula on $D_0$,
or directly by the lower Lipschitz bound on the outer map at
points where the initial and composite derivatives exist.
Consequently at almost every $(s,x)$ the map
$\omega\mapsto V(s,x,\omega)$ into the unit sphere has rank $d$
almost everywhere on the corresponding transported subset.
Fubini and the area formula in sphere coordinates show that its
restricted parameter measure pushes forward absolutely continuously
with respect to spherical area. Every affine hyperplane section
has area zero, so the nonconcentration hypothesis of
Lemma~\ref{locavg} holds simultaneously for all frequencies.

\emph{Curvature integrals.}
Restrict to a compact subset of $D_0$ in a single one of the initial
parameter neighbourhoods above. At the start of each step its limit
image $A$ in $(y,\omega)$ is compact. Use Lemma~\ref{fanprimitive}
with each curvature component minus its weak star limit.
The resulting convergence is on the fixed $A$. It also holds on the
images $A_j$ of the original compact set by the actual parameter
changes. Indeed $A_j$ lies in a shrinking neighbourhood of $A$,
the primitives are bounded, and the inverse changes have uniformly
bounded volume distortion. This justifies transfer back to the
original parameters.

For the weak star limit component itself, approximation in spatial
$L^1$ by continuous functions gives convergence of its primitives
along the varying curves to those along the limiting curves.
The error in mean absolute value, uniformly in the upper time
endpoint, is bounded by a constant times the spatial $L^1$ error
by change of variables in $y$ at fixed $s,\omega$, including for
the limiting map. For continuous approximations use uniform
convergence of the paths. Velocity and parallel frame components
converge uniformly along paths by $C^1$ metric convergence and the
parallel transport equation. They are therefore allowed as factors
in the primitive estimate. Summing the finitely many pieces shows
that in parallel frames the curvature matrices have convergent
time primitives in measure on our compact set, uniformly over
endpoints in the fixed time interval.

\emph{From primitives to graph operators.}
For the first order Jacobi systems the preceding convergence implies
convergence of the fundamental matrices in measure on bounded
time intervals. In fact all coefficient matrices are bounded.
For two systems subtract their integral equations and integrate
the coefficient difference by parts against the second fundamental
matrix. That matrix and its time derivative are bounded uniformly
on the interval. Gronwall bounds the difference by a fixed multiple
of the supremum of the primitive difference. Thus it suffices to
use the Cauchy criterion in measure.

The operators of the fields vanishing at fixed positive time $R$
converge in measure by this argument and invertibility of the
vertical Jacobi tensor there, with least singular value at least
$\sinh R$. They approximate the stable operator uniformly as
$R\to\infty$. Indeed a stable field with initial value $a$ has norm
at most $e^{-R}|a|$ at $R$ by the horosphere lower bound, so adjusting
its initial derivative by at most $e^{-R}|a|/\sinh R$ gives the
field vanishing there. For the unstable operator reverse time.
Exhaust $D_0$ in measure by compact sets, and use every integer
time interval with the same diagonal extractions. The four operators
therefore converge in measure on $D_0$, using the other mixed
projection for the target. Lemma~\ref{rows} proves the result.
\end{proof}

\begin{corollary}\label{nomix}
Suppose that in the original mixed chart, for every finite $M$
the differential of $h_j$ approaches the block rotations in
parameter measure on $\{J_j\le M\}$. Then
$\mathbf1_{\{J_j>4\}}$ converges in measure to $\mathbf1_{D_0^c}$.
If the limiting source projection has image of positive volume,
Lemma~\ref{openpatch} gives an open subball without concentration.
\end{corollary}
\begin{proof}
Write $\ell_j$ for the positive density of the pulled back source
Liouville volume. It converges weak star to $\ell$, the corresponding
density of $f$, by weak continuity of minors, using consistent
orientations. On $D_0^c$ it follows that $\int_{D_0^c}\ell_j\to0$.
As $J_j\ell_j$ is bounded below, $\{J_j\le4\}$ there has vanishing
measure. On $D_0$ both $\ell_j$ and $J_j\ell_j$ converge in measure
by Theorem~\ref{regularprojection} and the mixed form formula.
As $\ell>0$ there, $J_j$ converges in measure to a finite function.
On each bounded range the hypothesis forces convergence to one,
so the limit is one on $D_0$. The positive volume assumption gives
$|D_0|>0$ by the area formula, as needed.
\end{proof}

\section{Convergence in source measure}\label{sec:measure}

There is a compactness consequence independent of any small slope
hypothesis. Assume the pointed convergence and mixed charts of
Theorem~\ref{regularprojection} and local uniform convergence of
the marked lifts $h_j$ and their inverses to mutually inverse
homeomorphisms $h_\infty,h_\infty^{-1}$.

\begin{corollary}\label{sourcemeasure}
In fixed local bundle coordinates, $h_\infty$ is differentiable almost
everywhere and $dh_j$ converges to $dh_\infty$ locally in source
measure after the same extractions. This convergence holds in
$L^p_{\rm loc}$ for $0<p<1$. The logarithms of the absolute
vertical angular determinants converge in $L^p_{\rm loc}$ for every
finite $p\ge1$.
\end{corollary}

\begin{proof}
In a mixed chart write $\Gamma_j=(f_j,g_j)$ and $\Gamma=(f,g)$.
The maps $f_j$ are injective since a source point determines its
graph point. The same holds for $f$ since $g=h_\infty f$ and
$\Gamma$ has a coordinate projection equal to the identity.
By invariance of domain $f$ is a homeomorphism onto an open set.
Every compact subset of this set lies in the images of $f_j$ for
large $j$, with preimages in a common relatively compact smaller
domain. Indeed choose a relatively compact subdomain containing
the compact inverse image and use invariance of degree under small
uniform perturbations away from its boundary. The same argument
about the central graph point gives such charts around each point
of the limiting source, by taking uniform mixed branches through
the corresponding approximating points. The chart radii are
uniform on compact sets.

Let $D_0$ be the full rank differentiability set of $f$ where $g$
is also differentiable. The image of its complement is null by
Lipschitz continuity and the area formula. At $z\in D_0$, the inverse
of $f$ is differentiable at $f(z)$, since the linear expansion and
invertibility give a lower Lipschitz estimate from $z$ to nearby
points. Thus $dh_\infty(f(z))=Dg(z)Df(z)^{-1}$.

By Theorem~\ref{regularprojection},
$dh_j(f_j(z))=Dg_j(z)Df_j(z)^{-1}$ tends in measure on $D_0$ to
$dh_\infty(f(z))$. To move this assertion to source coordinates,
first take a compact subset $K\subset D_0$ on which
$dh_\infty\circ f$ is continuous and whose complement in $D_0$
has arbitrarily small measure in the chosen parameter subdomain.
The images under $f_j$ of that small remainder have uniformly small
volume by the uniform Lipschitz bound. The images of $D_0^c$ also
have volume tending to zero by weak star convergence of the positive
Jacobian densities of $f_j$. Finally $f_j(K)$ lies in a shrinking
neighbourhood of the compact set $f(K)$, so its part outside $f(K)$
has volume tending to zero. Where $z\in K$ and $f_j(z)\in f(K)$,
uniform continuity on $f(K)$ allows replacement of
$dh_\infty(f(z))$ by $dh_\infty(f_j(z))$. This proves local
convergence in measure.

On bounded lifted balls the $L^1$ norms of the full differentials
are bounded by Theorem~\ref{angularmass} and the identities
$B=TC$, $D=CZ$, $A=C^{-*}+BZ$ with the uniform bounds of
Lemma~\ref{ordinarymat}. This gives uniform integrability of powers
strictly below one. The vertical determinants are also $L^1$ bounded
there and uniformly bounded below by positivity of the least
singular value of $C$. Their logarithms therefore have uniformly
integrable powers of every fixed finite order. Apply convergence in
measure to obtain the claims.
\end{proof}

This argument allows a singular part in a distributional derivative
and does not assert strong $L^1$ convergence of the differentials.

\section{From an open region to a gap on every sufficiently large ball}

\begin{theorem}\label{tracegap}
Let $n=d+1\ge4$ and $\kappa\ge1$. Assume closed connected smooth
manifolds with equal marked lengths and both sectional curvatures
in $[-\kappa,-1]$. Use the reversal-normalized conjugacy with the
given marking and $T=BC^{-1}$ at relative time zero.
Assume that every lifted radius-$D$ ball contains a point with
$a(x)\ge\delta>0$. Then for $R,c>0$ depending only on
$n,\kappa,D,\delta$, at every lifted $z$
\[
 \int_{B_X(z,R)}\int_{S_xX}\|T\|_{\rm op}^2\,dv\,dx\ge c .
\]
The base volume here is unnormalized and $dv$ is round probability.
In particular, after decreasing $c$ if necessary,
\[
 \int_{SM}\|T\|_{\rm op}^2\,d\mu_M\ge c,\qquad
 \int_{SM}\log|\det C|\,d\mu_M\ge c
\]
for every such marking. In particular for a nonisometric marking
a bound for either quotient diameter suffices, as at the end of
Theorem~\ref{variablestretch}.
\end{theorem}

\begin{proof}
Suppose the first assertion fails. Take examples satisfying the density hypothesis and
base points with integral less than $1/j$ on the lifted ball of
radius $j$. Use the preceding pointed compactness on source and
target, taking one corresponding foot for the target base point.
Write $h_\infty$ for the limit homeomorphism and $\phi_t,\psi_t$
for the limit flows. Lemma~\ref{liftlocal} gives convergence to block
rotations in ordinary source measure on all fixed bounded regions.

\paragraph{One open patch.}
Take an initial mixed chart around a chosen graph point in the
bounded region. It can be restricted to a fixed smaller ball.
Its limit projection $f$ to the source bundle is injective.
Indeed the whole limiting graph in the chart belongs to the graph
of $h_\infty$, and its mixed coordinate projection still recovers
the parameters. Invariance of domain gives positive volume for
the source projection. On $\{J_j\le M\}$ ordinary source measure
controls parameter measure with a constant depending on $M$,
since $J_j\lambda_X$ has uniformly positive density there and the
projections $f_j$ are injective. Thus Corollary~\ref{nomix} and
Lemma~\ref{openpatch} give an open parameter ball $U$ on which
the measure of $\{J_j>4\}$ tends to zero.
For any parameter subsets there whose projected source volumes
tend to zero, their parameter volumes tend to zero as well:
use the density bound on $\{J_j\le4\}$ and the preceding assertion.

\paragraph{Transport of this patch.}
For each fixed real $t$ transport the parametrizations on $U$ by
the product of the two time-$t$ flows. They converge uniformly
on smaller compact sets and have uniformly bounded derivatives,
with a bound allowed to depend on $t$. Their limits project
homeomorphically onto the two open sets
\[
        \Omega_t=\phi_t f(U),\qquad h_\infty(\Omega_t).
\]
Every compact subset of either open set belongs to the corresponding
projected images for large $j$. This follows from local degree:
in a coordinate neighbourhood enclose each inverse image in a
small closed parameter ball. The limiting projected homeomorphism
has degree of absolute value one near the chosen image, unchanged
by uniform approximation on the boundary. Use a finite subcover.
One may keep these inverse images inside a compact subset of $U$.

By invariance of source volume under the flow, the parameter
volumes of sets with vanishing projected source volume still tend
to zero. In particular this holds for the exceptional sets in the
convergence to block rotations in the transported patches. Moreover
the integral of $1+|dh_j|$ on those projected exceptional sets tends
to zero. Indeed the graph area there dominates the integral of
$|dh_j|$ in operator norm, since
$\sqrt{\det(I+dh_j^*dh_j)}\ge\|dh_j\|_{\rm op}$.
It is bounded above by a constant times the parameter volume, by
the transported derivative bound. The same reasoning applies on
the target side to $h_j^{-1}$, using equality of Liouville volumes
on corresponding subsets and preservation of block rotations under
inversion. Shrinking the tolerance for distance to rotations to zero
sufficiently slowly now gives convergence in local $L^1$ of the
distance to block rotations for both differentials on these patches.

\paragraph{Local distances.}
It follows that in a small product box of $\Omega_t$ the base
component of $h_\infty$ is a function $P(x)$ of the base alone
and is locally distance nonincreasing. Here are details to account
for the varying metrics. Use local orthonormal frames with uniformly
convergent first derivatives for the sphere coordinates. The vertical
derivatives of the base maps tend to zero in $L^1$ and their
horizontal derivatives have distance in $L^1$ tending to zero from
linear isometries, since the extra longitudinal block sends $v$ to
$w$. The derivative in the base coordinates keeping the frame
components fixed differs from the horizontal derivative by a
uniformly bounded coefficient times the vertical derivative.
Uniform convergence of the maps implies distributional convergence
of their coordinate derivatives. The limiting vertical derivatives
vanish, giving the independence by continuity. The limiting base
derivative has operator norm at most one almost everywhere: discard
the $L^1$ error and use weak star compactness of the bounded matrices
in converging frames and convexity of the operator unit ball.
This gives the local distance assertion by mollification in small
coordinate balls, with metric comparison errors tending to zero as
the balls shrink, and subdivision of paths. The argument applies
to the inverse on the target box as well. On smaller boxes the two
base maps are local inverses, by composing the bundle maps in both
orders. Thus $P$ is a local isometry of length spaces.

\paragraph{Following a cone.}
Choose one point $x_0$ and a nonempty open cap $D\subset S_{x_0}X_\infty$
with $\{x_0\}\times D\subset\Omega_0$ in the limiting source.
On the open cone of positive-time rays from this cap assign to
$q=\exp_{x_0}(tv)$ the target point
\[
                    P(q)=\pi h_\infty(\phi_t(x_0,v)).
\]
Here the limiting exponential notation means the geodesic at the
specified initial direction. The radial parametrization and its
inverse are continuous by the pointed convergence and the uniform
comparison bounds on bounded balls. This assignment is a local
isometry at every cone point. In fact the outward direction section
is continuous and its value there belongs to the open patch
$\Omega_t$, so on a neighbourhood it selects the base map just
proved to be locally isometric.

The cone contains closed balls of arbitrarily large radii. For a
fixed central ray the distance to a point of radius $t$ from any
ray outside the cap is at least the Euclidean comparison lower bound
for the two radial vectors, which tends uniformly to infinity as
$t\to\infty$. Such balls are convex. The restriction of $P$ to
each is distance preserving: a joining geodesic maps to a local
geodesic, hence a geodesic in the limiting $\operatorname{CAT}(0)$
target. Furthermore at each $q$ of the ball every corresponding
foot is within $H=\operatorname{arcosh}2$ of $P(q)$ by the fibre
diameter bound, passed to the limit.

\paragraph{Back to the original pairs.}
Fix an arbitrarily large $s$ and a ball of radius $s+D+2$ as above.
Use pointed convergence on this fixed ball and its image to
transport the assignment to maps on the radius-$(s+D)$ balls about
corresponding points in the original covers. They have
additive distance error $o_j(1)$ and are within $H+o_j(1)$ of
every corresponding foot there, uniformly by compact convergence.
Equivalently, choose successively finer finite nets with matching
points, extending by nearest net points. The last assertion follows
also by taking a convergent subsequence of any putative violations
and their unit directions.

Choose $z_j$ within $D$ of the centre with $a(z_j)\ge\delta$.
The comparison domain contains its radius-$s$ ball.
For each unit $v$ at $z_j$, the time-$s$ foot is at distance at
most $H+o_j(1)$ from the assigned image of $\exp_{z_j}(sv)$.
The ray to the same endpoint from the assigned image $o_j$ of $z_j$
stays within $H+o_j(1)$ of the ray from the initial foot by convexity.
Thus its time-$s$ point is within $2H+o_j(1)$ of the assigned
point. In the target kernel of Theorem~\ref{finitecodes} the latter
point therefore has distance at most $\exp(-s+H+o_j(1))$ from the
ideal endpoint, by the triangle inequality for ordinary distances
along the ray beyond time $s$. Using the kernel triangle inequality
twice and comparing the three finite distances gives, for every
pair of endpoints,
\[
  \delta_{o_j}(\xi_v,\xi_u)\ge\delta_{z_j}(\xi_v,\xi_u)
                           -2\exp(-s+H+o_j(1))-o_j(1).
\]
Here we used monotonicity of the finite source Gromov product
along its rays. The three-ray argument of Theorem~\ref{finitecodes}
bounds the maximum Busemann displacement at $o_j$ by
$2\log(1+3\beta)$ for the resulting error $\beta<1/3$.
First take $s$ sufficiently large and then $j$ sufficiently large.
By \eqref{eq:footdist} this gives
$a(z_j)\le 2\operatorname{arcosh}((1+3\beta)^2)<\delta$,
a contradiction.

Finally average the ball assertion over centres in a fundamental
domain and interchange the two base variables, unfolding the deck
translates. Each source point receives the weight of its lifted
radius-$R$ ball, bounded above in terms of $n,\kappa,R$ by volume
comparison. Dividing by the base volume gives the first quotient
assertion. The second follows from the orbit trace inequality
\cite[\S2, (3)]{WP} since $K_N\ge I$.
\end{proof}

\section{A common time in the near equality case}

Assume $n=d+1\ge4$ and sectional curvatures in $[-k^2,-1]$
on both sides. Write $m_{\min}(v)$ for the minimum angular determinant
$m(v)$ in Theorem~\ref{det}, to distinguish it from visual displacements. In what follows a differential at shift $u(v)$ means
\[
       P_v[u(v)]=d_{h(v)}\psi_{u(v)}\,d_vh .
\]
The shift is held fixed when forming this matrix. In particular the
differential does not include the derivative of $u$. A block rotation
on the contact planes means $\operatorname{diag}(R,R)$ for an isometry
$R$ of the two normal spaces.

\begin{lemma}\label{commonrotation}
For a sequence of marked pairs suppose
$\int\log m_{\min}\,d\mu_M\to0$.
Put $u=\tau_1$ and denote flow differentiation by $X$. Then
\[
      \|Xu\|_{L^2(\mu_M)}\longrightarrow0,\qquad
      \tau_d-u\longrightarrow0 \quad\text{in probability},
\]
and $P_v[u(v)]$ approaches the block rotations in probability.
There exist lifted base points on a subsequence such that on each
fixed bounded region these conclusions hold for ordinary source
measure $d\Lambda=dx\,dv$, with $dv$ round probability.
\end{lemma}
\begin{proof}
The proof of Theorem~\ref{det} before the final Jensen inequality gives
\[
 \int\log m_{\min}\,d\mu_M\ \ge\
 2\int\log\cosh((\tau_d-\tau_1)/2)\,d\mu_M
 +\tfrac12\sum_i\int(D_i-1-\log D_i)\,d\mu_M .
\]
Theorem~\ref{focalsingular} gives $k^{-1}\le D_i\le k$ almost
everywhere. The scalar remainder dominates a fixed positive multiple
of $(D_i-1)^2$ on this interval. Thus $q=1+Xu=D_1$ converges to
one in $L^2$ and the spread tends to zero in probability.

In the rest of the calculation use the blocks $A,B,D,C$ of $P_v[u(v)]$
and set
\[
  T=BC^{-1},\qquad Z=C^{-1}D,\qquad H=C^{-*}C^{-1},
       \qquad P=C^{-1}C^{-*}.
\]
The slope bound \eqref{eq:slope} gives
$\|T\|_{\rm op}\le\tanh(\tau_d-u)$, so $T\to0$ in $L^2$.
The bounds for $C^{-1}$ and $Z$ in Lemma~\ref{ordinarymat} are uniform
at \emph{every} shift. Indeed the pairing argument and the global
scalar Riccati comparison there apply without change to each
constant translate of the conjugacy. No bound on $u$ is required.

Along the source orbit take parallel target frames at the moving
time $s+u(\phi_s v)$. All blocks are locally absolutely continuous
in $s$ by the crossing calculation. Where differentiable the target
Jacobi generator now has multiplier $q$, while the source generator
is unchanged. Thus with $K_N$ at the shifted point
\[
 \begin{split}
    XT&=q(I-TK_NT)-H,\\
    X(C^{-1})&=ZC^{-1}-q C^{-1}K_N T,\\
    XZ&=q C^{-1}K_N C^{-*}-K_M+Z^2 .
 \end{split}
\]
In particular $XH$ and $XZ$ are uniformly bounded. These formulas
also justify integration by parts of scalar contractions along the
flow, by absolute continuity, invariance and Fubini.
Since $I-H=XT+o_{L^2}(1)$,
\[
  \int |I-H|_{\rm HS}^2\,d\mu_M
   =\int\operatorname{tr}(T\,XH)\,d\mu_M+o(1)\longrightarrow0 .
\]
The same norm bound holds for $P-I$. As
$XP=ZP+PZ+O_k(|T|)$, with constants allowed to depend on dimension,
\[
  2\int\operatorname{tr}(Z^2P)\,d\mu_M
      =-\int\operatorname{tr}((XZ)(P-I))\,d\mu_M+o(1)
      \longrightarrow0 .
\]
Boundedness of $Z$ lets us replace $P$ by $I$ on the left.
Thus $Z\to0$ in $L^2$. Now $C$ approaches isometries in probability
and $B=TC$, $D=CZ$, $A=C^{-*}+BZ$ prove the block assertion.

To localize, add $|Xu|^2$ and the spread and block rotation error
each truncated above by one. The quotient mean of this nonnegative
function tends to zero. Average its lifted integral on a radius-$j$
ball over centres in a fundamental domain with normalized volume.
Unfolding as in Theorem~\ref{tracegap} bounds the average by the
quotient mean times the comparison volume for radius $j$.
Choose a subsequence making this product less than $1/j$, and
choose centres with integral at most $1/j$. This proves the
local assertion.
\end{proof}

\begin{lemma}\label{limitcommon}
Use the pointed extractions of Lemma~\ref{pointedcovers} and
Theorem~\ref{regularprojection} at the chosen centres. In ordinary
source measure on bounded regions the times $u_j$ converge, after
extraction, to one finite measurable time $u_\infty$ in every
finite $L^p$, $p\ge1$. For each fixed $s$,
\[
             u_\infty(\phi_s v)=u_\infty(v)
                         \quad\text{for almost every }v .
\]
The times are odd under reversal in the limit. In parallel frames
the matrix paths $t\mapsto P_{j,v}[t]$ converge locally in source
measure, uniformly on compact time intervals, to continuous paths
$P_{\infty,v}[t]$ for almost every $v$. At $t=u_\infty(v)$ the
limiting matrix is a block rotation. For each fixed $t$ the path
value agrees almost everywhere with the contact-plane differential
of $\psi_t h_\infty$.
\end{lemma}
\begin{proof}
On the full rank part of each mixed chart the proof of
Theorem~\ref{regularprojection} gives convergence in measure of
the target Jacobi fundamental matrices uniformly on each finite
time interval. The same holds for $dh_j$ there by the graph derivative
conclusion and inversion of the source projection differential.
Pass to ordinary source variables as in the corollary on convergence
in source measure. The same proof works for a compact interval of
times, since the functions take values in the separable space of
continuous matrix paths with the supremum norm. In particular one
can make the limiting path map continuous on the compact set used
in the Lusin argument. Parallel frames can be initialized continuously
in each chart and transported using the converging connections.
Diagonal extraction gives almost everywhere convergence on all
compact time intervals and almost everywhere convergence to zero
of the local errors of Lemma~\ref{commonrotation}.

For clarity, at any fixed $t$ transport each graph by the identity
on the source and $\psi_t$ on the target. These parametrizations
converge uniformly on compact sets and have bounded derivatives
on fixed charts. Their derivatives converge in measure on the
full rank part by the fundamental matrix convergence above.
Consequently their weak star limit there equals the derivative
of the transported limiting graph. Invert the source projection
at its full rank points and use the area formula as in the corollary
on convergence in source measure. This proves the fixed-time
differential assertion. It does not require a single differentiability
set valid for an uncountable collection of times.

At an almost everywhere point of convergence the unshifted matrices
are bounded along the sequence. Theorem~\ref{focalsingular} therefore
bounds all the focal times there. At any subsequential limit of
$u_j(v)$ the limiting matrix is a block rotation by uniform path
convergence. There is at most one such time. Indeed if the upper
right block tends to zero at time $t$ and the lower right block tends
to an isometry, then at any other time $t'$ the least singular value
of the upper right block has lower limit at least $\sinh|t'-t|$.
Use the target Jacobi tensor with zero initial position at $t$
and the uniform bound on the tensor with zero initial derivative
on the interval. This proves convergence to a unique finite
$u_\infty$. The exponential moment of Corollary~\ref{oneescape}
and volume comparison imply uniform integrability of all finite
powers on bounded regions. Reversal follows from $\tau_1(-v)=-\tau_d(v)$
and vanishing spread, with the reversal maps identified in frame
coordinates.

Finally the local $L^2$ bound on $Xu_j$ gives, for each fixed $s$,
\[
 \int_{SB_R}|u_j(\phi_{j,s}v)-u_j(v)|^2\,d\Lambda_j
 \le |s|^2\int_{SB_{R+|s|}}|Xu_j|^2\,d\Lambda_j\longrightarrow0
\]
by integration on the orbit and invariance of lifted Liouville
volume. Composition with the converging flows preserves the stated
local convergence to the composition with the limit flow. Indeed
approximate the limit time in local $L^2$ by continuous functions,
use uniform convergence on compacta for those functions, and use
bounded volume distortion on the enlarged boxes for both flows.
This proves invariance. If $u_\infty$ has a continuous representative
on an open set, the identity at each fixed time holds everywhere
there where both points are in that set, by full support.
\end{proof}

\section{A patch with a H\"older common time}

Use common bounds $[-k^2,-1]$, $d=n-1\ge 3$, and the graph charts
and pointed convergence of Theorem~\ref{regularprojection}.
Suppose on every bounded lifted region, in ordinary source measure,
\begin{enumerate}
\item $\tau_d-\tau_1\to0$,
\item the differential of the conjugacy translated by $u_j=\tau_1$
approaches the block rotations of Lemma~\ref{ordinarymat}. Here
one differentiates with the translation held fixed and then evaluates
at $u_j$.
\end{enumerate}
These are the conclusions of Lemma~\ref{commonrotation}. We also
use $|Xu_j|\le 1+k$ almost everywhere, from
Theorem~\ref{focalsingular}.
The following argument is local in a mixed chart of the unshifted
graph. Its projections to the source and target bundles are denoted by
$f_j,g_j$, with limits $f,g$. The positive source volume density
pulled back by $f_j$ is $\ell_j$. Put $D=\{|\det Df|>0\}$,
disregarding null sets, and take a smaller chart with $|D|>0$.

\begin{theorem}\label{holdertime}
The ordered times evaluated at $f_j$ converge in parameter measure
on $D$ to one finite measurable function $u$. There is an open ball
in this chart on which $D$ has full measure and $u$ has a
$C^{0,9/10}$ representative.
\end{theorem}

\begin{proof}
On $D$, Theorem~\ref{regularprojection} gives convergence in measure
of the graph derivatives and $\ell_j\to\ell>0$. In particular ordinary
source exceptional sets pull back to sets of vanishing measure there,
by first discarding $\{\ell<\delta\}$ and using injectivity. The
unshifted blocks converge in measure there by inverting $Df_j$.
The same proof of Theorem~\ref{regularprojection} gives convergence
in measure of the target Jacobi systems' fundamental matrices uniformly
on bounded time intervals. The times are bounded in measure on $D$
by Theorem~\ref{focalsingular}. Consequently they converge in measure
there. Indeed along an almost everywhere convergent subsequence the
times stay bounded pointwise and are the ordered roots of the eigenvalues
of $T+(A_t^0)^{-1}B_t^0$ as in that theorem. On each bounded interval
the increments of the latter matrix are bounded below by a positive
constant times the time increment, uniformly. This also handles ties.
The limits coincide by assumption. On the complement of $D$,
$\ell_j\to0$ in $L^1$ by weak continuity of minors and positivity.

For each constant $b$ compose the second graph projection with
the target time-$b$ flow. In the original parameters let
\[
 \alpha_{j,b}=\omega_X-\omega_{Y,b},\qquad
 \beta_{j,b}=V_{Y,b}-V_X
\]
with the pullback conventions of Lemma~\ref{openpatch}. Write
\[
 e_b=\begin{cases}\min(1,|b-u|)&\text{on }D,\\
                    1&\text{elsewhere},\end{cases}
 \qquad
 E(B,b)=\left(\operatorname{avg}_{B}e_b^2\right)^{1/2}.
\]
All constants below can be chosen uniformly on compact parameter
subboxes and bounded shift intervals, enlarged slightly in advance.
For bounded shifts the graph derivatives remain bounded above and
below by the finite time estimates, so the mixed density
$J_{j,b}\ell_j$ is uniformly bounded above and away from zero.
Here $J_{j,b}=|\det C_b|$. This follows from the uniform bounds for
$C_b^{-1},Z_b,T_b$ and the covariant mixed projection, exactly as
in Theorem~\ref{regularprojection}. In particular all the forms are
bounded, $d\alpha_{j,b}=0$ and $d\beta_{j,b}$ is uniformly bounded.

The forms satisfy, with products read as oriented densities,
\begin{align}
 |\alpha_{j,b}|+|\beta_{j,b}|&\le C e_b+o_j(1),\label{timeupper}\\
 \alpha_{j,b}\wedge\beta_{j,b}&\ge c e_b^2-o_j(1).\label{timelower}
\end{align}
Here the errors are bounded and go to zero in measure, uniformly
over the shift interval. To verify this, on $D$ pass along subsequences
to pointwise convergence of the preceding data, including the error
from the block rotation at $u_j$. At time $b$ the limiting blocks
are those of a target Jacobi evolution from the rotation, through
time $b-u$. For each such point and all bounded $b$, this means
limits of ordinary smooth evolutions on a pointwise bounded interval,
by the convergence of fundamental matrices. We only use estimates
uniform for those evolutions. For $|b-u|\le1$ the blocks differ from
a parallel translate of the rotation by $O(|b-u|)$ by the Jacobi
equation. This proves \eqref{timeupper}. Both absolute diagonal
determinants are at least $\cosh^d(b-u)$ in the limit. For the
position block this follows by norm comparison with zero initial
derivative. For the velocity block a field starting with zero value
and unit derivative has norm derivative at least $\cosh t$ at
positive time $t$, by $f''\ge f$ for its norm. Reverse time for
negative $t$. Thus the product formula
\[
 \alpha_{j,b}\wedge\beta_{j,b}
     =(J_{j,b}+|\det A_b|-2)\ell_j
\]
bounds the limiting density below on $D$ by
$\lim J_{j,b}\ell_j$ times $1-\cosh^{-d}(b-u)$.
On $D^c$ use $J_{j,b}\ell_j\ge c$ and $\ell_j\to0$.
All estimates pass uniformly in bounded $b$ by the same pointwise
argument on compact time intervals. Taking bounded positive parts
of the violations proves the error assertions for the sequence.

\paragraph{An improvement on a smaller ball.}
There are $0<\theta<1/4$ and $C_0<\infty$ with the following
property. For each $\eta>0$, if $B=B_r$ is an interior ball and
\[
        \epsilon=E(B,a)>0,\qquad
               \epsilon+r/\epsilon\ \text{is sufficiently small},
\]
then some $a'$ with $|a'-a|\le C_0\epsilon$ satisfies
\[
                    E(B_{\theta r},a')\le\eta\epsilon .
\]
Here and below interior balls have centres in a fixed compact
subbox and radii small enough for the enlarged charts.

Suppose the assertion fails along balls with $\epsilon\to0$ and
$r/\epsilon\to0$. For each ball choose an approximating smooth graph
with index $j$ sufficiently far along the sequence. We make precise
the accuracy used for this diagonal choice. In \eqref{timeupper}
and \eqref{timelower} the averages of the absolute errors over $B$
may be taken $o(\epsilon^4)$, uniformly in bounded shifts. Also,
on
\[
                   D\cap\{|u-a|\le1/2\}\cap B
\]
we may discard a set of relative measure $o(\epsilon^4)$ in $B$
so that $|u_j-u|$ and the error from a rotation at $u_j$ are at
most $\epsilon^3$. This follows by the convergence on $D$ for
each fixed ball before choosing its index. The remaining part of
$B$ outside this good set has relative measure $O(\epsilon^2)$.
When using $u_j$ on the graph we mean $u_j\circ f_j$.

\paragraph{Rescaled coordinates.}
Use the mixed coordinates of the graph at shift $a$,
namely source base and target direction. Use orthonormal spatial
coordinates at the two central feet and frames with zero connection
there as in Theorem~\ref{regularprojection}. Use angular coordinates
with orthonormal differentials at the central target direction.
The changes from the original parameters have both differential
and inverse differential bounded uniformly. By the inverse branch
argument there, their images of $B$ contain a ball of radius $c_0r$
about the new centre, in a branch returning to $B$.
Its concentric half contains the image of $B_{\theta r}$ in that
branch for a fixed sufficiently small $\theta$. The volume distortions
in both directions are uniformly bounded. Translate the new
coordinates to zero and rescale by $r$, writing them as $(x,s)$
on the fixed ball $B_{c_0}$ in $\mathbb R^n\times\mathbb R^d$.
Functions on $B$ below are evaluated via this inverse branch.
For a form of degree $q$ take its pullback divided by $r^q$.
Thus the same bounds on coefficients apply up to fixed factors,
and the exterior derivative gains a factor $r$. In particular
the rescaled $\alpha_{j,b}/\epsilon,\beta_{j,b}/\epsilon$ are bounded
in $L^2$ for $|b-a|\le C_0\epsilon$, the former is closed and the
latter has exterior derivative tending uniformly to zero.

On the good set the shifted differential at $a$ is within
$O(|a-u|+\epsilon^3)$ of a block rotation. After extraction these
rotations approach a \emph{single} rotation in measure on the
rescaled ball. Here is a direct justification. Write $p_a,w_a$
for the outputs. Subtract the central coordinate values from
$p_a,v$ and divide by $r$, using ordinary local sphere coordinates
also at the source. These maps have bounded derivatives and admit
uniform limits on a smaller closed ball, or locally uniformly on
the full open ball. After constant frame identifications with
central velocities in the last coordinate, their derivative arrays
in $(x,s)$ equal
\[
           (R_j,0),\qquad (0,R_{j,\perp}^*)
                         \quad\text{up to }o(1)\text{ in measure},
\]
where $R_j=\operatorname{diag}(R_{j,\perp},1)$ with $R_{j,\perp}$
an oriented orthogonal $d$ by $d$ matrix. Indeed the mixed graph
equations are $dp_a=G_a\,dx+T_a z_a$ and
$l=C_a^{-1}z_a-Z_a\,dx$ with the usual longitudinal extensions.
The connection errors tend uniformly to zero at the shrinking scale
and $z_a=ds+o(1)$ in the normal frames. All arrays are bounded,
so the discarded set is harmless. The limiting position depends only
on $x$, while the limiting input direction in rescaled coordinates
depends only on $s$. Thus the weak limit of $R_{j,\perp}$ depends
only on $x$ and only on $s$, hence is constant on the ball.
Weak continuity of the determinant minor of the position derivative
in $x$ gives determinant one for the limiting full matrix. The
operator norm is at most one, so this constant is a rotation.
Convergence of the squared norms gives strong $L^2$ convergence.
Adjust the transverse frames by this constant to make the limiting
rotation the identity.

\paragraph{The weak scalar.}
Let $\operatorname{clip}(t)=\max(-1,\min(t,1))$. The functions
\[
                   l_j=\operatorname{clip}(a-u_j)/\epsilon
\]
on the rescaled ball are bounded in $L^2$ by a fixed constant,
by the good set approximation and its exceptional measure.
Pass to a weak limit $l$. For each fixed bounded $h$ put
$b=a+\epsilon h$. With the above frame identifications we claim
\[
 \frac{\alpha_{j,b}}\epsilon \ \rightharpoonup\
       -(l+h)\sum_{i=1}^d
       dx_1\wedge\cdots\wedge dx_{i-1}\wedge ds_i\wedge
                      dx_{i+1}\wedge\cdots\wedge dx_n .
\]
Indeed on the good set put $\delta=b-u_j$. The fixed-shift
Jacobi equation starting from a block rotation up to $O(\epsilon^3)$
gives
\[
 T_b=\delta I+O(\delta^2+\epsilon^3),\qquad
 \det G_b=1+O(\delta^2+\epsilon^3)
\]
in oriented orthonormal frames, with the unit longitudinal block
included in $G_b$. For the second estimate the velocity derivative
of an initially vertical variation changes by $O(\delta^2)$.
The target coframe evaluated on the base differential is
$G_b$ times the source base coframe plus $T_b z_b$,
where $z_b$ denotes the target covariant velocity derivative.
Here $z_b=z_a+O(\epsilon|h|)$ in parallel frames by the Jacobi
equation and the graph bounds. Also $G_b$ tends to the identity
in measure in our identifications. In the determinant expansion
the term with no $z_b$ cancels up to $O(\delta^2+\epsilon^3)$
against the source volume. The terms with two or more such
factors satisfy the same error estimate. These errors divided
by $\epsilon$ tend to zero in $L^1$. In the linear term
$\delta/\epsilon=l_j+h$, and all its other coefficients converge
strongly in $L^2$ by boundedness and convergence in measure.
The complement of the good set contributes $o(1)$ in $L^1$
after division by $\epsilon$. This proves the claim by the
$L^2$ bound. In particular the cancellation precedes freezing
the coframes, so no derivative of a curvature coefficient enters.

Closedness at $h=0$ implies $\partial_{x_i} l=0$ for $1\le i\le d$
and $\partial_{s_j}l=0$ for every $j$. Indeed the latter derivatives
occur with the $i$th base differential missing and two angular
differentials for any $i\ne j$, available since $d\ge2$.
To obtain the last derivative use source flow invariance in the
shifted coordinates. Its generator before the dilation has components
given by the source velocity and the frame variation of a parallel
target velocity. They converge uniformly to $(e_n,0)$ since the
connection of the target frame vanishes at the centre. The density
of source volume in these coordinates before dilation is uniformly
bounded and tends in measure to one, by the mixed equations on the
good set and the orthonormal coordinates at the centre.
For a compactly supported smooth test on the rescaled ball integrate
the derivative along this generator against $l_j$ and the density.
The resulting integral is $O(r/\epsilon)$: before rescaling the
flow derivative of the clipped numerator is bounded by $1+k$ by
Theorem~\ref{focalsingular}, and the paths are absolutely continuous.
The factor $r$ comes from differentiating the rescaled test and
moving the derivative onto $l_j$. This proves
$\partial_{x_n}l=0$ on passing to the limit. Therefore $l$ is
constant. Its absolute value is bounded by a fixed $C_0$ from the
$L^2$ estimate, independently of the sequence.

Take $h=-l$. The normalized closed forms $\alpha_{j,b}/\epsilon$
now tend weakly to zero in $L^2$. Consequently
\[
          \epsilon^{-2}\alpha_{j,b}\wedge\beta_{j,b}\to0
                    \quad\text{in distributions on }B_{c_0}.
\]
For completeness take the same averaged radial primitive as in
Lemma~\ref{openpatch} on this fixed ball. The primitive operator
is compact on $L^2$: its kernel is bounded by $C|z-u|^{1-(2n-1)}$.
Cutting out $|z-u|<\rho$ costs $O(\rho)$ in operator norm by
integration in either variable, and the remaining kernel is square
integrable. Thus the primitives tend strongly to zero in $L^2$.
Integration by parts proves the displayed convergence since the
other normalized forms and their exterior derivatives are bounded
in $L^2$. Use a nonnegative cutoff equal to one on the concentric
half ball and \eqref{timelower}, with the rescaled volume changes
bounded in both directions and the errors $o(\epsilon^2)$ in
$L^1$. It follows that $E(B_{\theta r},b)=o(\epsilon)$, as required.

\paragraph{Iteration.}
Take $\gamma=9/10$ and $\eta=\theta^\gamma/2$. At any sufficiently
small initial radius $r_0$ and error $\epsilon_0$ the preceding
result gives shifts $a_i$ on balls of radii $r_i=\theta^i r_0$
with errors $\epsilon_i$ satisfying
\[
 |a_{i+1}-a_i|\le C_0\epsilon_i,\qquad
 \epsilon_{i+1}\le\eta\epsilon_i+C_1r_i.
\]
Indeed if $r_i/\epsilon_i$ is above the threshold, keep the shift
and bound the smaller average by the volume ratio times the larger
one. For zero error also keep the shift.
Summing the geometric recursion gives
$\epsilon_i\le C(\epsilon_0+r_0)\theta^{i\gamma}$.
Starting sufficiently small keeps all errors within the threshold
and all shifts in a fixed bounded interval around $a_0$,
by summability.

Start at a density point of $D$ where $u$ has an approximate
finite value $a_0$. Such points exist by differentiation, for
example by applying it to $\arctan u$ on $D$ extended by zero.
An initial ball of radius $2r_0$ there can have arbitrarily small
error for this shift. Thus every centre in the concentric half ball
admits the iteration from radius $r_0$ with uniform constants.
Since $e_a=1$ off $D$, differentiation gives full measure of $D$
on that half ball. The shifts at each centre converge to a number
$A$ whose truncated root mean square error at radius $r_i$
is $O(r_i^\gamma)$, by the triangle inequality and summing the
changes of shift. This number agrees with $u$ at almost every
centre by approximate continuity. For two centres at small
distance choose $r_i$ comparable to that distance and at least
twice as large. The balls overlap in a fixed positive proportion.
On the overlap the triangle inequality bounds
$\min(1,|A-A'|)$ by the sum of the two truncated errors in mean,
hence by $O(r_i^\gamma)$. At small distances this removes the
truncation. Thus $A$ is the asserted H\"older representative.
\end{proof}

\section{Constancy of the common time on a patch}

Here is the last step after the decay estimates of the preceding
section. We spell it out since
differentiating the limiting time, or assuming a modulus for the
curvature tensor, would not be justified.

Use a nonempty open box of limiting mixed parameters with full
source rank almost everywhere. Assume that on this box the source
times $u_j$ pulled back by $f_j$ converge in measure to a locally
$9/10$-H\"older function $\tau$, and that at shift $u_j$ the
frozen differentials approach block rotations in parameter measure.
Frozen means that the derivative is taken at constant time, evaluated
at the indicated value afterwards. Assume also that the $L^1$
norms of $Xu_j$ on every fixed bounded source region tend to zero,
where $X$ here denotes source geodesic differentiation. The times
are locally absolutely continuous on the flow lines with the
indicated derivatives almost everywhere.

\begin{lemma}\label{commonconstant}
Under these assumptions $\tau$ is constant on a nonempty open
subbox.
\end{lemma}
\begin{proof}
Work in smaller boxes with compact closure and let $\alpha=9/10$.
At points considered below shift the output by a bounded constant
$a$ close to the value of $\tau$. Keep $x$ as first parameter and
take coordinates $\sigma$ of the new velocity $w_a$ as remaining
parameters. These mixed changes are uniformly bi-Lipschitz locally
for all such shifts by the bounded time chart argument in
Theorem~\ref{regularprojection}. In particular on a smaller box they
can be used on balls of a fixed small size centred at each point.
Here and below one may cover the compact set of centres and shifts
by finitely many such choices. Write $p_a$ for the shifted output
foot in the limit and use $\tau$ also in the new coordinates.

For vertical variations, meaning $dx=0$, we have almost everywhere
\[
       d_\sigma p_a=(a-\tau)\nabla_\sigma w_a+O(|a-\tau|^2).
\]
The two derivatives are vectors at $p_a$. To verify the formula,
first use the original mixed coordinates on the approximating
graphs. The vertical pair at the frozen time $u_j$ has foot derivative
tending to zero in measure and bounded velocity derivative on
$\{|u_j-a|\le 1\}$, by the uniform mixed derivative bounds and the
hypothesis at $u_j$. The Jacobi equation on the segment to $a$ gives
the displayed formula with $u_j$ and an additional bounded error
tending to zero in measure: subtract $(a-u_j)$ times the terminal
derivative from the terminal position in parallel frames.
The remainder is bounded by the initial position plus a constant
times $|a-u_j|^2$. On boxes where $|\tau-a|<1/2$, discard the set
$|u_j-a|>1$, of vanishing measure. The derivatives at time $a$ are
uniformly bounded and converge weak star to the corresponding
derivatives, since the maps converge uniformly and the connections
converge in coordinates. Replacing the truncated scalar by $a-\tau$
costs $o(1)$ in $L^1$. Testing against bounded functions now gives
the asserted error bound in the limit. The uniform bi-Lipschitz
parameter change preserves the estimate with a fixed constant.
This proof works for each fixed shift on every sufficiently small
box about a centre whose time is $a$.

Fix such a centre and set $a$ equal to its time. On a parameter
ball of radius $C_0 r$ there, for any fixed sufficiently large
$C_0$, we have $|a-\tau|=O(r^\alpha)$. Use an orthonormal frame
$E(p)$ and a smooth sphere chart $s$ so $w_a=E(p_a)s(\sigma)$.
The preceding formula first gives $|d_\sigma p_a|=O(r^\alpha)$.
Consequently
\[
 \nabla_\sigma w_a=E(p_a)Ds(\sigma)+O(r^\alpha).
\]
The matrix $E(p_a)Ds(\sigma)$ differs from the fixed matrix at the
centre by $O(r)$ in local base coordinates. Multiply the coordinate
vector of $p_a$ by a fixed bounded left inverse of that central
matrix, writing the result as $P$. Then
\[
        D_\sigma P=(a-\tau)I+O(r^{2\alpha})
\]
almost everywhere in this ball. The relevant line integral estimates
hold on \emph{every} parallel coordinate segment in the interior:
approximate any given segment by parallel segments of full
one-dimensional validity and use continuity of $P$ and $\tau$.
In particular there is no need to discard an exceptional set of
centres depending on the trial shift.

At fixed $x$ compare points separated along the $j$th coordinate
by at most $r$. For $i\ne j$ append to each point the same short
segment of length $\ell=r^{5/4}$ in direction $i$. The increment
of $P_i$ on such a segment is $\ell$ times the starting value
of $a-\tau$, up to $O(\ell^{1+\alpha}+\ell r^{2\alpha})$.
The difference of the two increments is $O(r^{1+2\alpha})$,
by integration on the two joining edges parallel to $j$.
Dividing by $\ell$ gives a difference of starting values bounded by
\[
         C\big(r^{5\alpha/4}+r^{2\alpha}
                      +r^{1+2\alpha-5/4}\big)=O(r^{9/8}).
\]
Join two nearby points with the same $x$ by at most $d$ such
coordinate steps in the chart based at the first point. Uniform
bi-Lipschitz bounds return this estimate to the original parameters.
Subdividing straight segments there proves exact constancy along
each direction slice of a smaller box.

Thus the common time gives a continuous function of $x$ alone on
an open source patch. Indeed $f$ is a homeomorphism onto its open
image. On compact subpatches $u_j$ converges in source measure to
that function: the inverse chart maps converge uniformly there, and
the $f_j$ have bounded volume distortion from above. The function is
invariant along the limit source flow as long as the trajectory stays
in this patch. To see this, use any short fixed time interval and any
compactly contained open set whose trajectories remain inside.
Invariance of lifted Liouville volume and the $L^1$ bound on $Xu_j$
make the difference of the two endpoint values of $u_j$ tend to zero
in $L^1$. Convergence in measure at both ends follows by the same
volume invariance, uniform convergence of the flows and continuity
of the limiting function. Hence equality holds almost everywhere,
and then everywhere by continuity.

Choose $n$ independent local unit vector fields with values in
this open patch. Starting at an interior base point follow successive
short geodesic segments with these initial fields, taking signed
times $t_1,\ldots,t_n$ and evaluating each field at the new starting
point. The endpoint equals the initial point plus the linear
combination of the initial field values with coefficients $t_i$,
up to $o(|t|)$ by continuity. Since the linear map is invertible,
degree on a small parameter ball gives a neighbourhood of the
starting point in the image. The function is constant throughout
that neighbourhood by the flow equality. This proves the lemma.
\end{proof}

On such an open subbox let $a$ be the common constant.
The differential at the fixed shift $a$ tends to block rotations in
parameter measure, by the Jacobi equation on the short intervals
from $u_j$ to $a$ and convergence in measure of $u_j$.
The open-patch argument of Theorem~\ref{tracegap} now applies with
the target shifted by $a$. More explicitly the product graph
parametrizations after this shift still have bounded derivative
on every fixed finite time interval. Since the limiting source
projection has full rank almost everywhere, parameter volumes of
sets with vanishing projected source volumes tend to zero here
by strong convergence of the projection derivatives on the patch.
Assume now the frozen-rotation property at $u_j$ in ordinary source
measure on every bounded set, as in Lemma~\ref{commonrotation}.
For each fixed time $t$, projected source volume on the transported
patch is the same as on the initial one. On every relatively compact
subbox, $u_j$ on the projected source tends in measure to $a$, and
$u_j\circ\phi^j_t-u_j$ tends to zero in source $L^1$ there by
integrating $Xu_j$ on a fixed larger region. Hence $u_j$ tends to
$a$ also on the transported patch in source measure. By the same
short Jacobi comparison, the fixed-shift differential at $a$
approaches block rotations in ordinary source measure there.
The graph area argument now gives both local distance bounds.
The only change in the cone argument is that every unshifted
corresponding foot lies within $H+|a|$ of the assigned image. This
fixed error still gives a target kernel error tending to zero as the
comparison radius tends to infinity.

\section{A local alternative for the focal times}\label{sec:alternative}

\begin{theorem}\label{localspread}
Let $n=d+1\ge4$ and $k\ge1$. For smooth closed connected manifolds
with equal marked lengths and sectional curvatures on both sides in
$[-k^2,-1]$ use the reversal-normalized marked conjugacy. Put
\[
     \mathcal E(v)=\min(1,\tau_d(v)-\tau_1(v))^2+(D_1(v)-1)^2 .
\]
Suppose every lifted radius-$D$ ball contains a point with
$a(x)\ge\delta>0$. There are $R,c>0$ depending only on
$n,k,D,\delta$ such that
\[
              \int_{SB_X(o,R)}\mathcal E\,d\Lambda\ \ge c
                       \qquad\text{for every lifted source point }o .
\]
Here $d\Lambda$ uses Riemannian base volume and angular probability.
For the same markings, decreasing $c$ if necessary,
\[
        \int_{SM}\log m_{\min}\,d\mu_M\ge c,\qquad
        \int_{SM} m_{\min}\,d\mu_M\ge e^c>1 .
\]
In particular for a nonisometric marking a bound for either quotient
diameter suffices, as at the end of Theorem~\ref{variablestretch}.
\end{theorem}

\begin{proof}
If the local assertion fails, choose pairs satisfying this density hypothesis with local integral below $1/j$
on lifted balls of radius $j$. Use the notation of
Lemma~\ref{commonrotation}. On every fixed ball about the chosen
centres, $q-1$ and $T$ tend to zero in $L^2(d\Lambda)$ since
$q=D_1$, $u=\tau_1$ and $\|T\|\le\min(1,\tau_d-\tau_1)$.
The moving evaluation formulas and uniform bounds in that lemma
are pointwise along almost every orbit. Localize the two integrations
by parts exactly as in Lemma~\ref{liftlocal}. More explicitly,
with the cutoff $\chi$ of that proof, equal to one on the fixed
ball and supported on its unit enlargement,
\[
 \int\chi |I-H|_{\rm HS}^2\,d\Lambda
   =\int\chi\operatorname{tr}(T XH)\,d\Lambda
    -\int(X\chi)\operatorname{tr}(T(I-H))\,d\Lambda+o(1)=o(1).
\]
Thus $P-I$ tends to zero in $L^2$ on each fixed ball as well.
Next
\[
  2\int\chi\operatorname{tr}(Z^2P)\,d\Lambda
    =-\int\operatorname{tr}\big(((X\chi)Z+\chi XZ)(P-I)\big)\,d\Lambda
      +o(1)=o(1).
\]
These bounds use the uniform comparison volumes on every fixed
enlargement. Replacing $P$ by the identity on the left gives
$Z\to0$ locally in $L^2$. Hence the frozen differentials at $u$
approach block rotations in local source measure.

These are all the local inputs of Lemma~\ref{limitcommon} and
Theorem~\ref{holdertime}. Choose a limiting mixed chart with
positive source volume as in Theorem~\ref{tracegap}. The resulting
open ball has full source rank almost everywhere, so the local
convergence to frozen rotations pulls back in measure there by
Theorem~\ref{regularprojection} and positivity of the limiting
source Jacobian. Lemma~\ref{commonconstant} and the ensuing cone
argument contradict the density hypothesis. No quotient smallness is used.

In particular unfolding as in Theorem~\ref{tracegap} gives a uniform
positive lower bound for the Liouville mean of $\mathcal E$.
The first inequality in the proof of Lemma~\ref{commonrotation}
then gives a uniform positive lower bound for the mean of
$\log m_{\min}$ since $\log\cosh(s/2)\ge c_0\min(1,s)^2$ for
$s\ge0$ and $D_1\in[1/k,k]$ almost everywhere.
Jensen's inequality for the exponential gives the last assertion.
For nonisometries a bound on either quotient diameter supplies
the required density as in Theorem~\ref{variablestretch}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}